\documentclass[11pt,a4paper]{article}

\usepackage[margin=26mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[nopatch=footnote]{microtype}
\usepackage{enumitem,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{fancyhdr}
\usepackage[titles]{tocloft}
\definecolor{ink}{HTML}{921354}
\definecolor{edgeteal}{HTML}{008080}
\definecolor{edgepurple}{HTML}{8238A0}
\definecolor{edgeorange}{HTML}{D9600B}
\definecolor{edgemango}{HTML}{FFB622}
\definecolor{edgekhaki}{HTML}{747B32}
\definecolor{edgeindigo}{HTML}{373572}
\newcommand{\paperauthor}{Jan Bok}
\newcommand{\papershorttitle}{The graph covering problem}
\newcommand{\papersubtitle}{Two complexity dichotomies and the role of semi-edges}
\usepackage[pdflang={en-CA},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={\paperauthor},pdftitle={\papershorttitle: \papersubtitle},
  bookmarksnumbered=true,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Cover}{\mathbin{\longrightarrow_{\mathrm{cov}}}}
\newcommand{\ncovers}{\mathbin{\nrightarrow_{\mathrm{cov}}}}
\newcommand{\stronger}{\mathrel{\triangleright}}
\newcommand{\defect}{\operatorname{def}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\bag}[1]{\{\!\{#1\}\!\}}
\newcommand{\nn}{\mathcal N}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PP}{\mathsf P}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\simp}{\mathrm{simp}}
\newcommand{\sfm}{\mathrm{sf}}
\newcommand{\pmany}{\equiv_{\mathrm m}^{\mathrm p}}
\newcommand{\problem}[1]{\textnormal{\textsc{#1}}}
\newcommand{\HC}[1]{\problem{$#1$-Cover}}
\newcommand{\LHC}[1]{\problem{List-$#1$-Cover}}
\DeclareMathOperator{\lcm}{lcm}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries{\papershorttitle:}\par}
  \smallskip
  {\Large\bfseries{\papersubtitle}\par}
  \vspace{15pt}
  {\large{\paperauthor}\par}
  \smallskip
  {\small{Department of Algebra, Faculty of Mathematics and Physics,\\
   Charles University, Prague, Czech Republic}\par}
  \smallskip
  {\small{\href{mailto:jan.bok@matfyz.cuni.cz}{\texttt{jan.bok@matfyz.cuni.cz}}
   \qquad ORCID~\href{https://orcid.org/0000-0002-7973-1361}{0000-0002-7973-1361}}\par}
\end{center}
\begin{abstract}
Our main goal is to classify the complexity of \HC{H} when semi-edges
are allowed in the target $H$ and to determine what changes when they
are also allowed in the input. For every fixed connected undirected
graph $H$, we establish two dichotomies between polynomial time and
NP-completeness. The first extends the classical dichotomy conjecture
to targets with semi-edges while keeping the input free of semi-edges.
The second allows semi-edges in the input as well.

As a by-product, we answer the long-standing classification question
posed by Abello, Fellows and Stillwell in 1991 for connected targets.

In the first dichotomy hardness holds already on simple
graphs. In the second it holds on \emph{semi-simple} graphs, obtained
from simple graphs by adding at most one semi-edge at each vertex.
We also solve the associated meta-question by determining both
outcomes in time polynomial in the size of $H$.

Our two tests on $H$ differ only in the unary constraints at path
endpoints.
We prove both dichotomies and the polynomial bound for the
meta-question directly, without invoking the Bulatov--Zhuk dichotomy
theorem for finite-domain constraint satisfaction problems.

Unless $\PP=\NP$, the Strong Dichotomy Conjecture of Bok, Fiala,
Jedli\v{c}kov\'a, Kratochv\'{\i}l and Rz\k{a}\.zewski fails.
We construct a planar target $H_0$ on 40 vertices for which \HC{H_0}
is NP-complete even on connected semi-simple graphs.
Without input semi-edges, linear equations
over $\F$ suffice, even when loops and parallel edges are allowed.

We also prove the conjecture of Kratochv\'{\i}l and Nedela
on the \emph{stronger} relation.
Let $A$ and $B$ be connected
graphs and suppose that $A$ has no semi-edges. If every simple graph
covering $A$ also covers $B$, then $A$ itself covers $B$.
This decides the relation for such $A$. For each $m$ we
construct a single connected simple cover of $A$ that covers exactly
the same connected graphs of order $m$ as $A$ does. Its size is
polynomial in the size of $A$ and in $m$.

Finally, a consequence for regular targets settles the conjecture of
Bok, Fiala, Jedli\v{c}kov\'a and Kratochv\'{\i}l on trees. Start with
any tree on at least two vertices and add loops and semi-edges to
make it regular of degree at least three. For every graph $H$ obtained
in this way, \HC{H} is NP-complete even on connected simple bipartite
inputs.
\end{abstract}
\begingroup
\small
\setlength{\baselineskip}{15pt}
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\markboth{Acknowledgements}{}
\begingroup
\small
The work presented in this paper began with the author discussing his
initial ideas concerning the “stronger than” relation with ChatGPT.
These discussions led to a resolution of the conjecture of
Kratochv\'{\i}l and Nedela. Subsequent attempts to prove the Strong
Dichotomy Conjecture yielded several intermediate results.

In the course of this work, the author learned through personal
communication with Pavel Klav\'{\i}k, Kamila Klav\'{\i}kov\'a, and
Jan Kratochv\'{\i}l that they had resolved the question of Abello,
Fellows, and Stillwell in its weak form. Combined with the author's
results on the “stronger than” relation, their result would imply
the stronger version of that dichotomy.

Around the same time, the author began to question the validity of the
Strong Dichotomy Conjecture itself, eventually finding a counterexample.
This prompted an investigation, assisted by large language models, into
whether a dichotomy for targets with semi-edges could be established
under the assumption that the dichotomy of Abello, Fellows, and Stillwell
holds. These initial attempts met with limited success.

The author subsequently pursued a direct approach to establishing a
dichotomy for targets with semi-edges, obtaining the dichotomy for
targets without semi-edges as a special case.

The author was aware of the results of Klav\'{\i}k, Klav\'{\i}kov\'a,
and Kratochv\'{\i}l~\cite{KKK2026} and had read a preliminary version
of their manuscript. However, the proof presented in this paper was
developed independently of their proof. At no stage of this project
was any language model given their manuscript or any technical details
of their approach.

The reader is encouraged to consult their forthcoming paper,
\emph{Dichotomy for Complexity of Graph Covering Testing}~\cite{KKK2026},
as well. The present paper takes a different approach, seeking to avoid
reliance on the full CSP dichotomy theorem and focusing on the role of
semi-edges, which constituted the main motivation for this investigation.

\smallskip
\noindent\textbf{Use of artificial intelligence.} The author made
extensive use of OpenAI's ChatGPT~6 Astra and ChatGPT~6.3 Astra
throughout the research process, including the discovery of proofs,
exploration of alternative approaches, preparation of the manuscript,
and verification of mathematical arguments. In the final stages of
preparing the manuscript, the author also used Claude Opus~5.6 to
assist with verification.

\smallskip
\noindent\textbf{Formal verification.} All mathematical results presented
in this manuscript have been formalized and machine-verified in
Lean~4.19.0.

\smallskip
\noindent\textbf{Status of the manuscript.} This is a preliminary
version of the manuscript. Further revisions are planned to improve
its exposition, organization, and consistency. The author takes full
responsibility for the contents of the manuscript and the correctness
of the results presented therein.

\smallskip
\noindent\textbf{Personal thanks.} The author is grateful to
Marek Filakovsk\'y, Pavel Klav\'{\i}k, Kamila Klav\'{\i}kov\'a, and
Jan Kratochv\'{\i}l for valuable discussions.

\smallskip
\noindent\textbf{Funding and support.} The author was supported by the
European Union (ERC, POCOCOP, 101071674).
The views and opinions expressed are, however, those of the author alone
and do not necessarily reflect those of the European Union or the
European Research Council Executive Agency. Neither the European Union
nor the granting authority can be held responsible for them.
\par\endgroup

\newpage

\section{Introduction}\label{sec:intro}

Can we colour the vertices of a simple cubic graph with four colours so
that every closed neighbourhood contains all four? Can we colour
its edges with three colours so that the three edges at each vertex
have distinct colours? Both questions ask for a covering projection.
In the first the target is $K_4$. In the second it is a single vertex
with three semi-edges, one for each colour.

\subsection{The covering problem}

For simple graphs, a covering projection is a homomorphism mapping
the neighbourhood of each vertex bijectively onto the neighbourhood
of its image. With multiple edges, loops and semi-edges, the bijection
is between the incidences at the two vertices. We write $G\Cover H$
if there is a covering projection from $G$ onto $H$. For a fixed finite
connected undirected graph $H$ we consider the following problem.
\begin{center}
\begin{tabular}{@{}ll@{}}
\multicolumn{2}{@{}l}{\bfseries \HC{H}}\\[2pt]
\textit{Input} & A nonempty finite undirected graph $G$.\\
\textit{Question} & Does $G\Cover H$ hold?
\end{tabular}
\end{center}
The input may be disconnected. Unless stated otherwise, both graphs
may have multiple edges, loops and semi-edges.

A loop contributes two to the degree of its vertex and a
semi-edge contributes one. A semi-edge can only map to a semi-edge,
whereas an edge joining two distinct vertices can map to a loop
or a semi-edge. Write $F(s,\ell)$ for the graph on one vertex with
$s$ semi-edges and $\ell$ loops.

The vertex colouring in our first question gives an edge
colouring as in the second. Colour the edges of $K_4$ with three
colours, giving opposite edges
the same colour. Pulling this colouring back along a covering
projection onto $K_4$ gives a proper $3$-edge-colouring. Thus every
graph covering $K_4$ also covers $F(3,0)$. The converse fails even
for $K_{3,3}$. Its edges split into three perfect matchings, but its
six vertices cannot be divided into four fibres of equal size.

Why must the fibres have equal size? For each edge $xy$ of
$H$ with $x\ne y$, the edges above it match the vertices above $x$
bijectively to those above $y$. As $H$ is connected, we can follow
a path between any two vertices to compare their fibres. The same
argument applies within each component of $G$. For a disconnected
target, requiring a locally bijective map to be onto or to have
fibres of equal size leads to different problems~\cite{BFJKS2024}.\footnote{We
return to this distinction in Appendix~\ref{app:disconnected}.}

\paragraph{The fixed target.}
When $G$ and $H$ have the same number of vertices, asking
whether $G\Cover H$ amounts to asking whether they are isomorphic.
With both graphs given as input and no restriction on their orders,
the covering problem is NP-complete, as Bodlaender~\cite{Bodlaender}
proved in his study of processor networks. How much of the difficulty
remains if we fix $H$?

In 1991 Abello, Fellows and Stillwell~\cite[Section~3]{AFS}
observed that \HC{H} is solvable in polynomial time when $H$ consists
of two vertices joined by three parallel edges. Remove one of these
edges and add a loop at each vertex. For the resulting target they
proved NP-completeness~\cite[Theorem~1]{AFS}.
In our notation their classification question~\cite[Section~6]{AFS}
reads as follows.
\begin{center}
\leavevmode{\itshape For which fixed graphs $H$ is \HC{H} solvable in
polynomial time?}
\end{center}
They considered graphs without semi-edges, both as combinatorial
objects and as topological spaces. Their separate question about
\emph{regular covers} concerns symmetries of the projection. Here
we impose no such condition.

In the classical setting, neither $G$ nor $H$ has semi-edges.
The dichotomy conjecture for \HC{H} in this setting predicts that for
each fixed $H$ the problem is either polynomial-time solvable or
NP-complete~\cite[Section~1]{KTT}. A second question concerns the classification
itself. Given $H$, can we determine algorithmically which case applies?

\paragraph{How much does the neighbourhood tell us?}
Suppose for the moment that both graphs are simple.
The degree of a vertex must agree with that of its image. So must
the multiset of degrees of its neighbours. We can repeat this test.
Start with one colour and at each step refine the colour of every
vertex by the multiset of colours of its neighbours. The stable
colour classes form the \emph{degree partition}. A covering projection
preserves the colours at every step.

For simple connected $H$, Kratochv\'{\i}l, Proskurowski and
Telle~\cite{KPTsmall} gave a polynomial-time algorithm when every
class of the degree partition has at most two vertices. They also
classified all simple connected targets on at most six vertices.
At the other extreme, if $G$ and $H$ are regular of the same degree,
the refinement never rules out a single vertex image. For example,
every vertex of $K_{3,3}$ still has all four vertices of $K_4$ as
possible images.

For simple regular targets of valency at least three,
Kratochv\'{\i}l, Proskurowski and Telle~\cite{KPT} proved NP-completeness
for several classes, and Fiala~\cite[Theorem~3]{Fiala} settled the general case.
For a regular target with loops, parallel edges or semi-edges,
even a fixed vertex map can leave many ways of mapping the edges.
In \LHC{H} each vertex and each edge of the input comes with a list
of allowed images. For connected regular $H$ of degree at least
three, this list problem is NP-complete on simple inputs as soon
as $H$ has one vertex incident with no loop, no parallel edges and
at most one semi-edge~\cite[Theorem~1]{BokList}. The lists can force
choices that a reduction for \HC{H} must enforce by the graph alone.

\paragraph{Loops and semi-edges in the target.}
Even if we are interested only in simple graphs, we encounter
multigraphs as soon as we suppress vertices of degree two. Two paths
may have the same ends, and a cycle may contain just one vertex of
degree greater than two. To recover the original problem we need
to remember, among other things, the lengths of the paths.
Kratochv\'{\i}l, Proskurowski and Telle~\cite{KPTcol} used coloured
directed multigraphs for this purpose and classified the two-vertex
case. Kratochv\'{\i}l, Telle and Tesa\v{r}~\cite{KTT} obtained a
dichotomy for undirected three-vertex multigraphs. Neither model
allowed semi-edges.

What happens if we replace a loop by two semi-edges?
Consider a simple cubic input. To cover $F(1,1)$ we need a perfect
matching over the semi-edge. This suffices, since the remaining
cycles can be oriented to cover the loop. Replacing the loop by
two semi-edges gives $F(3,0)$ and we now need three pairwise
edge-disjoint perfect matchings. We have passed from
\problem{Perfect Matching} to
\problem{$3$-Edge-Colouring}, from a polynomial-time
problem~\cite{Edmonds} to an NP-complete one~\cite{Holyer1981},
without changing the vertex map.

With semi-edges allowed, complete classifications are known
for targets on one or two vertices~\cite{BFFJK2025full} and, more
generally, for coloured mixed multigraphs with at most two vertices
in each class of the degree partition~\cite{Degree}. In both
classifications, whenever the problem is on the hard side, the
reduction produces simple graphs even if the target has semi-edges.

A different family arises from trees. Every connected cover
of a finite tree is a copy of the tree. Now make the tree regular
of degree at least three by adding semi-edges. Bok, Fiala,
Jedli\v{c}kov\'a and Kratochv\'{\i}l~\cite[Theorem~1]{Trees} proved
that the covering problem becomes NP-complete even on simple inputs.
They conjectured that for trees of maximum degree at least three
this remains true if we may replace pairs of semi-edges at the
same vertex by loops~\cite[Conjecture~21]{Trees}. For instance, to
make $K_{1,3}$ cubic we can choose independently at each leaf between
one loop and two semi-edges.

\paragraph{Semi-edges in the input.}
What difference can a semi-edge make on the input side? Consider
the two targets of degree two in Figure~\ref{fig:two}. Every cycle
covers the loop. To cover the two semi-edges its edges have to
alternate between them, so its length has to be even. A path with a
semi-edge at either end covers the two semi-edges whatever its length,
and it cannot cover the loop.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[vertex/.style={circle,fill=edgeindigo,inner sep=2pt},
    every path/.style={line width=1.45pt,line cap=round},font=\small]
  \draw[edgemango] (0,0) .. controls +(-.91,1.18) and +(.91,1.18) .. (0,0);
  \node[vertex] at (0,0) {};
  \node[below=4pt] at (0,0) {$F(0,1)$};
  \draw[edgepurple] (2.1,0) -- +(-.51,.79);
  \draw[edgeteal] (2.1,0) -- +(.51,.79);
  \node[vertex] at (2.1,0) {};
  \node[below=4pt] at (2.1,0) {$F(2,0)$};
  \foreach \i in {0,...,3} {
    \draw[edgepurple] (4.3+\i*1.1,.4) -- +(0.55,0);
    \draw[edgeteal] (4.85+\i*1.1,.4) -- +(0.55,0);
    \node[vertex] at (4.85+\i*1.1,.4) {};
  }
  \foreach \i in {1,2,3} \node[vertex] at (4.3+\i*1.1,.4) {};
  \node[below=4pt] at (6.5,0) {A path with terminal semi-edges};
\end{tikzpicture}
\caption{A free end denotes a semi-edge. The two colours show a covering
projection of the path onto $F(2,0)$.}
\label{fig:two}
\end{figure}

Thus every simple graph covering $F(2,0)$ covers $F(0,1)$, although
$F(2,0)$ itself does not. Both problems are easy. Can the presence of
semi-edges in the input change the complexity of \HC{H}?

The \emph{Strong Dichotomy Conjecture} of Bok, Fiala, Jedli\v{c}kov\'a,
Kratochv\'{\i}l and Rz\k{a}\.zewski~\cite[Conjecture~1]{BokList} asserts that for every $H$ one can
either solve \HC{H} in polynomial time on arbitrary inputs or prove
it NP-complete already on simple inputs.

\paragraph{Which targets can simple covers distinguish?}
Although $K_{3,3}$ does not cover $K_4$, some finite graph
covers both. Angluin and Gardiner~\cite{AG} proved this for any two
finite connected simple regular graphs of the same degree. More
generally, Leighton's theorem~\cite{Leighton} gives a finite common
cover whenever two finite connected simple graphs have the same
universal covering tree.

Thus for simple targets we know when the two sets of
simple covers intersect. When is one set contained in the other?
Let $A$ and $B$ be connected graphs, now
allowing loops, parallel edges and semi-edges. If $A$ covers $B$,
then \emph{every} simple cover of $A$ also covers $B$, since covering
projections compose. Does the converse hold?
For simple $A$ we can take $A$ itself as a test graph. For
$A=F(2,0)$ and $B=F(0,1)$ the answer is negative by
Figure~\ref{fig:two}. Kratochv\'{\i}l~\cite[Conjecture~1]{GROW}
conjectured that the answer is always affirmative if $A$ has no
semi-edges, even when it has loops and parallel edges.

\subsection{Our results}

Our main goal is to classify \HC{H} when the target $H$ may have
semi-edges. Our first dichotomy extends the classical conjecture to
such targets while retaining the restriction on the input. Our second
dichotomy allows semi-edges in the input as well. The Strong Dichotomy
Conjecture would require a single classification to work for both input classes.

Following~\cite{BokList}, we call a graph \emph{semi-simple} if it
has no loops or parallel edges and each vertex is incident with at most
one semi-edge.

\begin{theorem}[Two dichotomies]\label{thm:classification}
Let $H$ be a fixed finite connected undirected graph,
possibly with loops, parallel edges and semi-edges.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Either \HC{H} is polynomial-time solvable on input graphs
without semi-edges, or it is \mbox{NP-complete} even on simple input graphs.
\item Either \HC{H} is polynomial-time solvable on arbitrary input
graphs, or it is \mbox{NP-complete} even on semi-simple input graphs.
\end{enumerate}
\end{theorem}

The Strong Dichotomy Conjecture would combine the polynomial-time
alternative of~\textup{(ii)} with the NP-completeness alternative
of~\textup{(i)}.

If $H$ has no semi-edges, the two dichotomies coincide,
since a semi-edge of $G$ can only map to a semi-edge of $H$.
In this setting, our criterion answers the long-standing classification
question of Abello, Fellows and Stillwell~\cite{AFS} for connected targets.
Assuming $\PP\ne\NP$, it identifies exactly the tractable targets.
For simple $H$, part~\textup{(i)} applies directly to the simplicial
problem. Section~\ref{sec:prelim} explains how to apply the same result
to topological covers.

\paragraph{The meta-question.}
Given a connected graph $H$, how hard is it to determine the
outcome of each dichotomy? We show that both outcomes can be determined
in time polynomial in the size of $H$ (Theorem~\ref{thm:meta}).

\paragraph{A counterexample to strong dichotomy.}
For targets with semi-edges, the two classifications may differ.
For the planar graph $H_0$ on 40 vertices shown in
Figure~\ref{fig:target}, we obtain a polynomial-time algorithm in
part~\textup{(i)} of Theorem~\ref{thm:classification} and
NP-completeness in part~\textup{(ii)}.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
{Part} & Polynomial time on & or NP-complete on & Outcome for $H_0$\\
\midrule
{(i)} & Graphs without semi-edges & Simple graphs & Polynomial time\\
(ii) & Arbitrary graphs & Semi-simple graphs & NP-complete\\
\bottomrule
\end{tabular}
\end{center}

In our reduction from \problem{$3$-Colouring}, the three
nonzero pairs of bits represent the three colours. An input
semi-edge allows us to exclude the fourth pair, $00$. Without input
semi-edges we can solve the problem by linear equations over $\F$.
The hardness holds even for connected semi-simple inputs
(Theorem~\ref{thm:separation}). Thus unless $\PP=\NP$,
the Strong Dichotomy Conjecture fails. The two conclusions about $H_0$ are unconditional.

\paragraph{The conjecture on the stronger relation.}
Following~\cite{GROW,KN}, write $A\stronger B$ if every simple graph
covering $A$ also covers $B$. For connected $A$ and $B$ we prove
\[
  A\stronger B\quad\Longleftrightarrow\quad A\Cover B
  \qquad\text{provided that $A$ has no semi-edges.}
\]
This settles a conjecture of Kratochv\'{\i}l~\cite[Conjecture~1]{GROW},
also stated by Kratochv\'{\i}l and Nedela~\cite[Conjecture~2]{KN}.
Filipi, Kratochv\'{\i}l and Nedela~\cite[Corollary~4]{FKN2026}
proved this equivalence for one-vertex targets. Theorem~\ref{thm:simple}
extends it to every connected target $B$, including those with semi-edges.
For each $m$ we construct a single connected simple cover of $A$ that
can replace $A$ in the test $A\Cover B$ for \emph{every} $B$ of order
$m$. Its size is polynomial in the size of $A$ and in $m$.
Figure~\ref{fig:two} shows why the
restriction on $A$ is needed.

This also answers three questions of Filipi, Kratochv\'{\i}l
and Nedela~\cite[Problems~26--28]{FKN2026} when $A$ has no semi-edges.
We can decide $A\stronger B$ by testing $A\Cover B$. In particular,
among graphs without semi-edges, those stronger than $K_4$ are
precisely its covers. This brings us back to the first colouring
question. If $A\ncovers B$, our test
graph witnesses $A\not\stronger B$ and gives a polynomial bound on
the order of a smallest witness. The decidability question remains
open for $A$ with semi-edges.

\paragraph{Regular targets and the conjecture on trees.}
The two targets of order two in~\cite{AFS} fall on
opposite sides of the following classification.
For a connected $r$-regular $H$ with $r\ge3$ and at least two vertices,
the only easy case in the classification is the graph with two
vertices joined by $r$ parallel edges. In every other case we prove
NP-completeness even on simple bipartite inputs
(Corollary~\ref{cor:regular}).

In particular, we prove Conjecture~21 of~\cite{Trees}.
Let $T$ be a tree on at least two vertices and fix
$r\ge\max\{3,\Delta(T)\}$. At each vertex $v$ add $s_v$ semi-edges
and $\ell_v$ loops, where
\[
  s_v+2\ell_v=r-\deg_T(v).
\]
For \emph{every} such choice, the resulting graph $H$ has
at most one edge between any two distinct vertices and so cannot
be the exception above. Theorem~\ref{thm:high} gives NP-completeness
of \HC{H} even on connected simple bipartite inputs. This includes
paths as well as the trees of maximum degree at least three in
the conjecture.

\paragraph{A common criterion.}
The proof of Theorem~\ref{thm:classification} gives a test
on $H$ for each dichotomy.
After the same preliminary reductions, the two tests differ only in
the conditions imposed at the ends of paths. These are unary relations
on target vertices. Theorem~\ref{main} gives a finite test on pairs
of vertices for each of the two resulting systems of constraints.
Neither the direct proof of the two dichotomies nor the
algorithm for the meta-question uses the finite CSP dichotomy of
Bulatov and Zhuk~\cite{Bulatov2017,Zhuk2020}.
We also give two alternative proofs using their theorem.
In Section~\ref{sec:alternate} the variables represent vertex images.
In Appendix~\ref{app:phases} a single variable can describe the image of
an entire path or cycle, and all basic relations are binary and rectangular.

\subsection{How the proofs fit together}

Where can the two tests disagree? As Figure~\ref{fig:strategy}
shows, the preliminary reductions and the tests for large ports
are common to all four input classes. Only for a residual kernel
do we need to distinguish between the two kinds of input.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={align=center,inner sep=5pt,draw=#1,fill=#1!5,line width=.7pt},
  decision/.style={box=edgeindigo,text width=8.05cm},
  exit/.style={box=#1,text width=4.76cm},
  test/.style={box=#1,text width=6.9cm},
  route/.style={-{Stealth[length=2mm]},draw=edgeindigo,line width=.9pt},
  answer/.style={font=\footnotesize,inner sep=2pt,text=edgeindigo}]
  \node[decision] (H) at (0,0) {\textbf{\S\ref{sec:normal}\enspace Reduce the fixed target $H$}\\
    Does a branching vertex remain?};
  \node[exit=edgekhaki] (easy) at (7.95,0) {\textbf{Polynomial time}\\
    Empty or degree-two core};
  \draw[route] (H) -- node[answer,above] {No} (easy);

  \node[decision] (K) at (0,-2.16) {\textbf{\S\ref{sec:high}\enspace Inspect the large ports of $K$}\\
    Does one have distinct neighbours at a state\\
    or at least two semi-edges at a state?};
  \node[exit=edgeorange] (hard) at (7.95,-2.16)
    {\textbf{NP-complete}\\Even on simple inputs\\
    Theorems~\ref{thm:high} and~\ref{r13-typed-bouquet-transfer}};
  \draw[route] (H) -- node[answer,right] {Yes} (K);
  \draw[route] (K) -- node[answer,above] {Yes} (hard);

  \node[box=edgeindigo,text width=14.85cm] (red) at (3.15,-4.32)
    {\textbf{\S\S\ref{sec:lifting}--\ref{sec:equivalence}\enspace Residual kernel}\\
     Extend vertex maps to covers and realize the resulting constraints by graphs.};
  \draw[route] (K.south) -- node[answer,right] {No} (K.south |- red.north);

  \node[test=edgepurple] (sf) at (-.82,-6.26)
    {\textbf{Simple or semi-edge-free}\\$\A_0\quad B_a,\ S_a,\ O_a$};
  \node[test=edgeteal] (all) at (7.12,-6.26)
    {\textbf{Semi-simple or arbitrary}\\$\A_1\quad B_a,\ S_a,\ O_a,\ \boldsymbol{T_a}$};
  \foreach \n in {sf,all} \draw[route] (\n.north |- red.south) -- (\n.north);

  \node[box=edgeindigo,text width=14.85cm] (pairs) at (3.15,-8.25)
    {\textbf{\S\ref{sec:criterion}\enspace Common vertex criterion}\\
    For each $p\ne q$ with $S_a(p,q)$, does some admissible $t$ satisfy
    $t(q,p,p)=t(p,q,p)=t(p,p,q)$?};
  \foreach \n in {sf,all} \draw[route] (\n.south) -- (\n.south |- pairs.north);

  \node[test=edgekhaki] (yes) at (-.82,-10.33)
    {\textbf{Polynomial time}\\Use small projections and forks};
  \node[test=edgeorange] (no) at (7.12,-10.33)
    {\textbf{NP-complete}\\Reduce from \problem{$3$-Colouring}};
  \draw[route] (pairs.south) -- ++(0,-.43) -| node[pos=.34,answer,above] {Yes} (yes.north);
  \draw[route] (pairs.south) -- ++(0,-.43) -| node[pos=.34,answer,above] {No} (no.north);
\end{tikzpicture}
\space
\caption{Proof of Theorem~\ref{thm:classification}. The two outcomes
on the right apply to all four input classes. For a residual kernel
run the last test separately for $\A_0$ and $\A_1$.
Section~\ref{sec:general} transfers the answers back to $H$.}
\label{fig:strategy}
\end{figure}

For a general target we recover vertex classes and replace chains of
degree-two vertices by edges. We call the type of an incidence at
an end of such an edge a \emph{port}. A port is \emph{large}
if it occurs at least three times at a vertex. To prove hardness when a
large port leads to distinct neighbours, we force a whole star in a
partial cover (Sections~\ref{sec:rigidity} and~\ref{sec:wires}).
A second construction deals with certain one-vertex subgraphs.

In the remaining case we ask which vertex maps extend to covers.
For each port $a$, the relation $B_a$ records possible neighbours.
Only a port of multiplicity two can offer a choice of neighbours.
The relation $S_a$ records the pairs that can occur together there.
Two further relations record membership in an odd cycle ($O_a$)
and incidence with a terminal semi-edge ($T_a$).

For each pair of distinct states occurring together in $S_a$ we
ask for a ternary operation preserving the indicated relations and
treating the three positions of an exceptional entry alike.
For $H_0$ there are twelve pairs. All pass the first test and none
passes the second (Proposition~\ref{prop:four-states}).

The direct proof uses the matching and colouring results listed in
Section~\ref{sec:prelim}.

\subsection{Structure of the paper}

Section~\ref{sec:prelim} gives the definitions and the
elementary constructions used throughout. It also relates the
combinatorial and topological questions of Abello, Fellows and
Stillwell. From here one can go directly to any of three proofs
(Figure~\ref{fig:structure}).

\paragraph{Simple covers.}
Section~\ref{sec:simple} constructs the simple test graph
and proves the conjecture on the stronger relation.
The first seven sections of Appendix~\ref{app:consequences} give
witness bounds and extend the construction to search problems,
lists and disconnected targets. Section~\ref{sec:open-stronger} explains
what remains open when the first graph has semi-edges.

\paragraph{The counterexample.}
Section~\ref{sec:target} proves both assertions about $H_0$
without the classification. Only the last step of the reduction,
in Section~\ref{sec:completion}, calls for two later constructions.
The switch in Section~\ref{sec:covertools} completes a partial cover,
and the auxiliary graph in Appendix~\ref{app:smallblock} gives the
explicit size bound. Section~\ref{sec:last-loop} shows what happens
when we replace the last loop of $H_0$ by two semi-edges.

\paragraph{The two dichotomies.}
The proof of Theorem~\ref{thm:classification} is entirely
in the main text. One can go directly
from Section~\ref{sec:prelim} to Section~\ref{sec:normal}, which
reduces the target to a typed kernel. From Section~\ref{sec:simple}
we use only the notation for the four input classes introduced in
Section~\ref{sec:scope}.
Section~\ref{sec:high} deals with large ports and yields the result
on trees. The proof of Theorem~\ref{thm:high} has two parts.
Section~\ref{sec:rigidity} uses the rooted covers of
Section~\ref{sec:covertools} to force a complete star after its centre
has been split. Section~\ref{sec:wires} uses this property in the
hardness reduction.

For the remaining kernels, Section~\ref{sec:lifting} turns
the covering problem into constraints on vertex images.
Sections~\ref{sec:groups}--\ref{sec:assembly} give the reverse
reduction, using the completion theorem of Section~\ref{sec:covertools}.
Section~\ref{sec:criterion} proves the common criterion.
Section~\ref{sec:general} completes the proof and compares the two
classifications. Section~\ref{sec:example} then returns to $H_0$
to show how the tests detect the separation.

Appendix~\ref{app:meta} gives a polynomial-time algorithm
for both tests. For each test we look for a common ternary operation
by solving for successively larger parts of its table.

\paragraph{Alternative proofs and an example.}
Section~\ref{sec:alternate}, which one can skip in the direct
proof, applies the finite CSP dichotomy to vertex images, using
the first argument of Section~\ref{sec:hard}.
Appendix~\ref{app:phases} applies it to phases of paths and cycles.
Appendix~\ref{sec:odd-two-successors} classifies a family of two
cycles joined by a projection and illustrates how eliminating a
phase can destroy rectangularity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  part/.style={draw=#1,fill=#1!4,line width=1pt,align=center,
    text width=4.46cm,minimum height=1.06cm,inner sep=2pt},
  stage/.style={part=edgeindigo,text width=2.11cm,font=\footnotesize},
  use/.style={-{Stealth[length=2.1mm]},draw=#1,line width=1.05pt},
  further/.style={use=edgepurple,dashed},
  heading/.style={font=\small\bfseries,inner sep=0pt}]
  \node[heading] at (5.25,0)
    {Two proofs independent of the classification};
  \node[part=edgeteal] (extras) at (0,-1)
    {\textbf{Appendix \ref{app:certificates}--\ref{app:factors}}\\
     Witnesses and extensions};
  \node[part=edgeteal] (simple) at (5.25,-1)
    {\textbf{\S\ref{sec:simple}}\\The simple test graph};
  \node[part=edgeteal] (open) at (10.5,-1)
    {\textbf{\S\ref{sec:open-stronger}}\\What if $A$ has semi-edges?};
  \draw[use=edgeteal] (simple) -- (extras);
  \draw[use=edgeteal] (simple) -- (open);

  \node[part=edgeteal] (helpers) at (0,-2.46)
    {\textbf{\S\ref{sec:covertools} and Appendix \ref{app:smallblock}}\\
     Switch and auxiliary graph};
  \node[part=edgeteal] (example) at (5.25,-2.46)
    {\textbf{\S\ref{sec:target}}\\The counterexample $H_0$};
  \node[part=edgeteal] (last) at (10.5,-2.46)
    {\textbf{\S\ref{sec:last-loop}}\\Replacing the last loop};
  \draw[use=edgeteal] (helpers) -- (example);
  \draw[use=edgeteal] (example) -- (last);

  \node[heading] at (5.25,-3.85)
    {Direct proof of Theorem~\ref{thm:classification}};
  \node[stage] (kernel) at (-1.3125,-6.5)
    {\textbf{\S\ref{sec:normal}}\\Kernel};
  \node[stage] (ports) at (1.3125,-6.5)
    {\textbf{\S\ref{sec:high}}\\Large ports};
  \node[stage] (states) at (3.9375,-6.5)
    {\textbf{\S\ref{sec:lifting}}\\Constraints};
  \node[stage] (graphs) at (6.5625,-6.5)
    {\textbf{\S\S\ref{sec:groups}--\ref{sec:assembly}}\\Realization};
  \node[stage] (criterion) at (9.1875,-6.5)
    {\textbf{\S\ref{sec:criterion}}\\Criterion};
  \node[stage] (tests) at (11.8125,-6.5)
    {\textbf{\S\ref{sec:general}}\\Both tests};
  \foreach \a/\b in {kernel/ports,ports/states,states/graphs,graphs/criterion,criterion/tests}
    \draw[use=edgeindigo] (\a) -- (\b);

  \node[stage] (hardness) at (1.3125,-4.88)
    {\textbf{\S\ref{sec:wires}}\\Reduction};
  \node[stage] (stars) at (3.9375,-4.88)
    {\textbf{\S\ref{sec:rigidity}}\\Split stars};
  \node[stage,text width=4.49cm] (root) at (7.7525,-4.88)
    {\textbf{\S\ref{sec:covertools}}\\Rooted covers and completion};
  \draw[use=edgeindigo] (root) -- (stars);
  \draw[use=edgeindigo] (stars) -- (hardness);
  \draw[use=edgeindigo] (hardness) -- (ports);
  \draw[use=edgeindigo] (graphs.north |- root.south) -- (graphs.north);

  \node[stage,draw=edgeindigo,fill=edgeindigo!4] (meta) at (11.8125,-4.88)
    {\textbf{Appendix \ref{app:meta}}\\Meta-question};
  \draw[use=edgeindigo,dashed] (tests) -- (meta);

  \node[part=edgepurple] (vertex) at (0,-8.60)
    {\textbf{\S\ref{sec:alternate}}\\CSP on vertex images};
  \node[part=edgepurple] (phases) at (5.25,-8.60)
    {\textbf{Appendix \ref{app:phases}}\\CSP on phases};
  \node[part=edgepurple] (cycles) at (10.5,-8.60)
    {\textbf{Appendix \ref{sec:odd-two-successors}}\\Two cycles and a projection};
  \coordinate (fork) at (6.5625,-7.55);
  \draw[edgepurple,dashed,line width=1.05pt] (graphs) -- (fork)
    (vertex.north |- fork) -- (cycles.north |- fork);
  \foreach \n in {vertex,phases,cycles}
    \draw[further] (\n.north |- fork) -- (\n.north);
\end{tikzpicture}
\space
\caption{Reading the paper after
Section~\ref{sec:prelim}. Arrows point from a result to its use.
The solid arrows in the lower diagram give the direct proof of
Theorem~\ref{thm:classification}. The dashed arrows lead to the
polynomial bound for the meta-question, two alternative proofs
and an example. No appendix is needed for Theorem~\ref{thm:classification}.}
\label{fig:structure}
\end{figure}
\section{Preliminaries}\label{sec:prelim}

\paragraph{Graphs.}
We use the description by darts as in~\cite{BFJKS2024}.
A graph $G$ has a finite nonempty vertex set $V(G)$, a finite set $D(G)$
of darts, a map $o:D(G)\to V(G)$ giving their origins, and an
involution $\alpha$ of $D(G)$. We write $\bar d=\alpha(d)$ and call
$o(\bar d)$ the opposite vertex of $d$. The \emph{star} $A(v)$ is
$o^{-1}(v)$. Its cardinality is the degree of $v$.

The edges (also called links) are the orbits of $\alpha$. We denote
the set of all edges by $E(G)$. A fixed dart forms a \emph{semi-edge}.
An \emph{ordinary edge} consists of two darts. It is a \emph{normal edge}
if their origins differ and a \emph{loop} otherwise. In particular a
loop contributes two to the degree and a semi-edge contributes one.
Parallel copies are distinct. We write $F(s,\ell)$ for the graph on
one vertex with $s$ semi-edges and $\ell$ loops. Two vertices joined by
$r$ normal edges and having no other incidences form the pure $r$-dipole.

A simple graph has only normal edges and has no parallel pair.
The ordinary part of a graph is obtained by deleting its semi-edges.
Recall that a semi-simple graph has at most one semi-edge per
vertex and a simple ordinary part.
A bipartite graph has neither loops nor
semi-edges and all its edges join the two parts. We count a loop
as a cycle of length one and two parallel edges as a cycle of length
two (a digon). The \emph{order} of a path or a cycle counts its
vertices. A path with a semi-edge at each end may consist of a single
vertex with two semi-edges.

\paragraph{Covering projections.}
Let $H$ be connected and nonempty. A \emph{covering projection}
$f:G\Cover H$ consists of maps $f_V$ on vertices and $f_D$ on darts
such that
\[
  o(f_D(d))=f_V(o(d)),\qquad f_D(\bar d)=\overline{f_D(d)},\qquad
  f_D|_{A(v)}:A(v)\longrightarrow A(f_V(v))\ \text{is bijective}.
\]
We denote the induced map on edges by $f_E$. We use \emph{cover}
both for the projection and, when there is no ambiguity, for its
domain. A \emph{partial covering projection} (or \emph{partial cover})
requires injectivity on each star in place of bijectivity.
We allow the empty graph as an auxiliary instance of the partial
cover problem, with the empty map as its solution.
Every semi-edge maps to a semi-edge. A normal edge may also map to
a semi-edge, since its two darts belong to different stars. A loop
cannot do so.

By lifting walks, every component of a nonempty covering graph maps
onto $H$. Each normal edge of $H$ lifts to a matching between the
two vertex fibres, saturating both. Hence the fibres have a common
positive size, the \emph{fold} or degree of the cover. The inverse
image of a loop is a union of cycles spanning its fibre, and that
of a semi-edge consists of normal edges and semi-edges meeting each
vertex of its fibre exactly once. Conversely these descriptions of
all inverse images suffice for vertex and edge maps to define a cover.
For a loop, orient each cycle over it to specify the images of the
two darts. In particular \HC{H} is in $\NP$ by direct verification of
the maps.

\paragraph{Topological covers.}
Consider graphs without semi-edges as spaces, as in~\cite[Section~2]{AFS}.
If $H$ is a circle, exactly the disjoint unions of circles cover it.
Otherwise reject any circle component of $G$ and suppress all vertices
of degree two in both graphs, retaining loops and parallel edges.
A covering map preserves local degree. Hence the preimage of the
remaining vertices consists precisely of the remaining vertices of $G$.
Over each open edge the map is a disjoint union of homeomorphisms,
since an open interval is simply connected. We obtain a combinatorial
cover of the reduced multigraphs, and conversely such a cover extends
along the edges. This proves the reduction to the first test.
For the reverse reduction, inputs with a degree-two vertex cannot cover
the reduced target combinatorially and can be rejected immediately.
All other inputs are already reduced. If a simple representation is
required, subdivide each edge twice, as in~\cite[Lemma~2]{AFS}.
Thus subdivision lengths can be forgotten here. They will matter
for the combinatorial problem in Section~\ref{sec:normal}.

\paragraph{Typed graphs.}
A vertex colour is called a \emph{sort} and a dart colour a \emph{port}.
Each port $a$ has an origin sort and a reverse port $\bar a$, where
$a\mapsto\bar a$ is an involution. Reversing a dart reverses its port.
The orbit $\{a,\bar a\}$ is its \emph{type}. A self-reverse port describes
an undirected type. Two distinct reverse ports distinguish the two
directions, even within a single sort. A typed cover or partial cover
preserves the colours. We test simplicity after forgetting them.

Write $D_i$ for the nonempty set of target vertices of sort $i$ and call
its elements \emph{states}. In an \emph{equitable profile} every vertex
of the origin sort of $a$ has the same positive number $d_a$ of darts
of that port. The profile specifies the sorts, ports, their origins,
reversal and these multiplicities. It does not prescribe the sizes of
the sorts. For a port $a$ from $i$ to $j$,
\[
                     |D_i|d_a=|D_j|d_{\bar a}.
\]
A typed source has the \emph{full profile} if all its counts agree with
the profile of the target. On such a source a partial cover is a cover.

\paragraph{Two elementary constructions.}\label{sec:elementary}
A regular bipartite multigraph decomposes into perfect matchings
by repeated application of Hall's theorem. For an ordinary
$2k$-regular graph, orient Euler tours and split each vertex into its
tail and head copies. A decomposition of the resulting $k$-regular
bipartite multigraph gives $k$ directed cycle factors. This works
also for loops and parallel edges.

The \emph{canonical double} of a graph $K$ has vertices $(x,i)$ and
darts $(d,i)$, with $i\in\{0,1\}$. The origin and reverse of $(d,i)$
are $(o(d),i)$ and $(\bar d,1-i)$. Projection to $K$ is a cover and
the double is bipartite, even over a semi-edge. To obtain a simple
bipartite cover, order the shores and make $N$ copies of each vertex
indexed by $\Z_N$, where $N\ge1$ bounds all parallel multiplicities.
Replace an edge $xy$ by the matching $(x,t)(y,t+s)$ for all $t$,
using distinct shifts $s$ for parallel copies across all types.
For connected $K$ any connected component is a simple bipartite
cover of $K$. In the typed case we always lift the colours.

\paragraph{Complexity conventions.}
We use explicit graphs and polynomial-time many-one reductions. We
write $\pmany$ for equivalence under these reductions. Counts of
records refer to vertices, darts, variables and constraint occurrences.
When giving more precise running times we use indexed records and
words of logarithmic length. Linear output size alone gives no such
time bound. All bounds on inputs to \HC{H} allow constants depending
on $H$. For the meta-question the input size is
$|V(H)|+|D(H)|$, and the polynomial bound in
Theorem~\ref{thm:meta} is uniform in $H$.

\problem{Perfect Matching} is solvable in polynomial time on simple graphs~\cite{Edmonds}.
We use the NP-hardness of \problem{$3$-Colouring} on simple graphs~\cite{GJS}
and of \problem{$k$-Edge-Colouring} on simple $k$-regular graphs for every fixed
$k\ge3$~\cite{Holyer1981,LevenGalil}. Parallel edges in a matching
existence test can be replaced by a single representative.
\section[Simple covers and the stronger relation]{Simple covers and the stronger relation}\label{sec:simple}

For a connected graph $A$, let $\mathcal S(A)$ be the set of simple
graphs covering $A$. Thus $A\stronger B$ means
$\mathcal S(A)\subseteq\mathcal S(B)$. It suffices to consider
connected simple graphs, since each component of a covering graph
covers the target. Composition gives $A\Cover B\Rightarrow A\stronger B$.
If $A$ is simple, the converse follows by testing $A$ itself. What can
take its place when $A$ has loops or multiple edges?

Suppose $A$ has no semi-edges. Kratochv\'{\i}l and
Nedela~\cite[Theorems~3--6]{KN} proved the converse if $A$ is a dipole,
if $A$ is cubic of order at most four, or if $B$ is cubic of order one.

Theorem~\ref{thm:simple} generalizes the result of Filipi,
Kratochv\'{\i}l and Nedela~\cite[Corollary~4]{FKN2026} from one-vertex
targets to \emph{all connected targets $B$}, including those with
semi-edges. For each $m$ we construct one simple cover of $A$ to test
$A\Cover B$ for every such $B$ of order $m$.

\paragraph{Size of the construction.} Define
\[
 \defect(A)=|L(A)|+
 \sum_{\{u,v\}\in\binom{V(A)}{2}}
 \max\{0,\mult_A(u,v)-1\},
\]
where $L(A)$ is the set of loops and $\mult_A(u,v)$ counts normal edges between distinct vertices. For semi-edge-free $A$, the equality $\defect(A)=0$ holds exactly when $A$ is simple.

\begin{theorem}[Simple test graph]\label{thm:simple}
Let $A$ be a connected graph without semi-edges and let $m\ge1$.
There is a connected simple graph $G$ covering $A$ such that for
every connected graph $B$ of order $m$,
\[
 G\Cover B\quad\Longleftrightarrow\quad A\Cover B.
\]
The graph $G$ can be constructed in time polynomial in $|V(A)|$,
$|E(A)|$ and $m$. Consequently, for every connected $B$,
\[
 A\stronger B\quad\Longleftrightarrow\quad A\Cover B.
\]
If $A$ is not simple, put $n=|V(A)|$, $d=\defect(A)$, $\Delta=\Delta(A)$ and
\[
 r=2m\left\lceil\frac{\Delta}{2m}\right\rceil.
\]
Then the construction satisfies
\[
 |V(G)|\le n(1+2rd)\le n\bigl(1+2d(\Delta+2m)\bigr).
\]
For simple $A$, take $G=A$.
\end{theorem}

The graph $G$ contains a copy of the underlying simple graph of $A$.
Each missing edge is represented by two edges from this copy into a
private bipartite graph. We first prove the local statement that
permits us to restore each missing edge. We then construct the bipartite
graph and assemble $G$.

\subsection{The two-edge-cut lemma}
The cut $\delta_Y(S)$ consists of normal edges with exactly one endpoint in $S$. Parallel edges in a cut are counted separately.

\begin{lemma}[Restoring one edge]\label{lem:cut}
Let $B$ be connected and set $m=|V(B)|$. Let $Y$ have no semi-edges.
Suppose $S\subsetneq V(Y)$ satisfies the following conditions.
\begin{enumerate}[label=(\roman*),nosep]
\item The induced graph $Y[S]$ is bipartite.
\item The integer $2m$ divides $|S|$.
\item The cut $\delta_Y(S)$ consists of two edges with outside endpoints $u,v$.
\item Either $u=v$, or an additional edge $d=uv$ is present in $Y-S$.
\end{enumerate}
Let $p,q$ be the two cut darts with origins outside $S$, at $u$ and $v$.
For every cover $f:Y\Cover B$ we have
\[
                        f_D(q)=\overline{f_D(p)}.
\]
Thus we can delete $S$ and pair $p$ with $q$ to restore an edge $uv$,
keeping the images of every surviving vertex and dart. This gives
a cover of $B$. If $u=v$, the new edge and its image are loops.
\end{lemma}

\begin{proof}
For each vertex $b$ and dart $a$ of $B$, put
\[
 n_b=|S\cap f_V^{-1}(b)|,\qquad
 k_a=\bigl|\{s\in\{\bar p,\bar q\}: f_D(s)=a\}\bigr|,
 \qquad t=\frac{|S|}{m}.
\]
Thus $\sum_a k_a=2$ and the mean of the $n_b$ is the even integer $t$.
For every target dart $a$ exactly $n_{o(a)}$ darts in $S$ map to $a$.
Of these, $k_a$ belong to the cut. Reversal pairs the remaining darts
with the corresponding internal darts over $\bar a$. Hence
\begin{equation}\label{eq:balance}
 n_{o(a)}-k_a=n_{o(\bar a)}-k_{\bar a}.
\end{equation}
For a fixed dart $a=\bar a$, the common value in~\eqref{eq:balance}
is even, since $Y$ has no semi-edges.

Let $D$ consist of one dart from each normal edge of $B$.
It follows that
\begin{equation}\label{eq:gradient}
 T:=\sum_{a\in D}|n_{o(a)}-n_{o(\bar a)}|
 =\sum_{a\in D}|k_a-k_{\bar a}|\le 2.
\end{equation}

\paragraph{The fibre counts are constant.}
This is automatic for $m=1$. Suppose otherwise that they are not constant. The normal edges of $B$ connect its vertices. A normal edge $bc$ crosses exactly $|n_b-n_c|$ cuts at integer
thresholds of the counts. Thus
\begin{equation}\label{eq:coarea}
 T=\sum_{j=\min_b n_b+1}^{\max_b n_b}
 \left|\delta_B\bigl(\{b:n_b\ge j\}\bigr)\right|.
\end{equation}
Every cut in the sum is nonempty, so the range of the $n_b$ has width at most two. Width one would put the mean strictly between consecutive integers.

The range thus has width two, $T=2$, and the integer mean is the middle value. Write
\[
 L=\{b:n_b=t-1\},\quad M=\{b:n_b=t\},\quad R=\{b:n_b=t+1\}.
\]
The sets $L,R$ are nonempty. Both level cuts have size one. Let $e$ be the unique edge leaving $L$, and $e'$ the unique edge leaving $R$. Equality in \eqref{eq:gradient} implies that both cut edges of $Y$ map to normal edges of $B$.

\smallskip
\noindent\textbf{Case 1. The edges $e$ and $e'$ are distinct.}
Then $M$ is nonempty, $e$ joins $L$ to $M$, and $e'$ joins $M$ to $R$. An edge joining $L$ to $R$ would exhaust both level cuts and disconnect any nonempty middle level. One boundary edge maps to $e$, the other to $e'$. Equation~\eqref{eq:balance} forces the endpoint inside $S$ to have the larger count. Thus the outside endpoints $u,v$ map, in some order, into $L$ and $M$.

This is impossible if $u=v$. Otherwise the retained edge $d=uv$ must map to a normal edge between $L$ and $M$, necessarily $e$. At the endpoint mapped into $L$, both $d$ and a cut edge would map to the same normal edge. This contradicts local bijectivity.

\smallskip
\noindent\textbf{Case 2. The two cuts share an edge.}
The common edge joins $L$ directly to $R$. Since any edge
connecting a nonempty $M$ to either set would enlarge one of those
cuts, connectivity forces $M=\varnothing$. Write $e=bc$, with $b\in L$ and $c\in R$. This is a bridge. Since $n_c-n_b=2$, equation~\eqref{eq:balance} forces both boundary
edges to map to $e$, with both inside endpoints over $c$ and both
outside endpoints over $b$.

If $u=v$, local bijectivity again fails. Otherwise $f_V(u)=f_V(v)=b$, so the retained edge $d=uv$ maps to a loop or semi-edge $h$ at $b$.

Set $F_b=S\cap f_V^{-1}(b)$ and let $H_h$ be the graph with vertex set $F_b$ and all edges of $Y[S]$ mapped to $h$. Every vertex of $F_b$ has exactly $\rho$ incidences with image $h$, where $\rho=1$ for a semi-edge and $\rho=2$ for a loop. None of these incidences can leave $S$, because both boundary edges map to the normal edge $e\ne h$. Their other endpoints also lie over $b$, because $h$ is incident only with $b$. Hence $H_h$ spans the entire set $F_b$ and is $\rho$-regular.

Let $S=X\sqcup Z$ be a bipartition of $Y[S]$. The graph $H_h$ inherits this bipartition, and degree counting gives
\[
 \rho|F_b\cap X|=|E(H_h)|=\rho|F_b\cap Z|.
\]
Since $\rho>0$, the two parts of $F_b$ have equal size, so $n_b=|F_b|$ is even. This contradicts $n_b=t-1$ with $t$ even. In the loop case this is equivalently the assertion that the spanning preimage consists of even cycles.

We have proved
\begin{equation}\label{eq:constant}
 n_b=t\quad\text{for all }b\in V(B),\qquad t\text{ even}.
\end{equation}

\paragraph{Restoring the edge.}
By~\eqref{eq:constant} and~\eqref{eq:balance}, $k_a=k_{\bar a}$
for every dart $a$. If $a$ is fixed, $t-k_a$ is even, so $k_a$ is
even. The two inside cut darts therefore have mutually reverse images,
including when they map to the same semi-edge. Reversing both darts
gives $f_D(q)=\overline{f_D(p)}$.

Pairing $p$ with $q$ now preserves reversal, and all surviving stars
are unchanged. For $u=v$, injectivity on this star makes the two
images distinct. They form a loop because they have a common origin.
The restored graph is nonempty, and local bijectivity implies
surjectivity onto connected $B$.
\end{proof}

\begin{remark}
Bipartiteness matters in Case~2 when $h$ is a loop. A simple graph
alone may contain odd cycles. The factor two in $2m\mid |S|$ also
matters. Take $B$ to be a vertex with two semi-edges, $Y$ a pair
of vertices joined by two edges and $S$ one of the vertices of $Y$.
Mapping the two edges to different semi-edges gives a cover. Here
$m\mid |S|$, yet restoring a loop would give a graph that cannot
cover $B$.
\end{remark}

\subsection{A simple bipartite auxiliary cover}\label{sec:buffer}
We will use a fresh copy of the same graph $P$ for each edge
we replace. Call these copies \emph{buffers}.

\begin{lemma}\label{lem:buffer}
Let $A$ be a connected non-simple graph without semi-edges and let
$m\ge1$. Put $r=2m\lceil\Delta(A)/(2m)\rceil$. Then $A$ admits a
connected simple bipartite $p$-fold cover $\pi:P\Cover A$ with
$p\in\{r,2r\}$ and $2m\mid |V(P)|$. We can construct $P$ and $\pi$
in time polynomial in $|V(A)|$, $|E(A)|$ and $m$.
\end{lemma}

\begin{proof}
Form the canonical bipartite double cover $A^{\times}$, with vertices $v_0,v_1$ for $v\in V(A)$. A normal edge $uv$ gives edges $u_0v_1,u_1v_0$, and a loop at $v$ gives two parallel edges between $v_0,v_1$. Projection preserves the original dart labels. In particular, the
two edges over a loop have opposite assignments of its two darts at
$v_0$ and $v_1$.

Take a connected component $D$ of $A^{\times}$. The restriction
$D\Cover A$ has degree $\epsilon\in\{1,2\}$. The graph $D$ is
bipartite. Since it projects onto $A$, it contains a parallel bundle
above a loop or a parallel bundle of $A$. Its maximum edge multiplicity
is at most $\Delta(A)$.

By the choice of $r$, $r\ge\Delta(A)$ and $2m\mid r$. Fix the bipartition of $D$. Replace each vertex $v$ by $(v,i)$, $i\in\Z_r$. For a bundle of $k$ edges between a left vertex $u$ and a right vertex $v$, label its edges $0,\ldots,k-1$ and insert
\[
 (u,i)(v,i+j),\qquad i\in\Z_r,\quad j=0,\ldots,k-1.
\]
Map this edge to the bundle edge labelled $j$.

The resulting graph $P$ is simple and bipartite, and its natural projection to $D$ is an $r$-fold cover. Distinct shifts give distinct neighbours since $k\le r$. The shift-zero edges connect each layer, and a shift-one edge from a
parallel bundle connects successive layers. Thus $P$ is connected. Therefore
\begin{equation}\label{eq:buffer}
 \pi:P\Cover A\text{ is a }p\text{-fold cover},\qquad
 p=\epsilon r\le2r,\qquad 2m\mid|V(P)|.
\end{equation}
Each vertex and edge of $D$ has $r$ lifts in $P$. Since
$r<\Delta(A)+2m$, listing these lifts and their images takes polynomial
time.\qedhere
\end{proof}

\subsection{Replacing all defects at once}
\begin{proof}[Proof of Theorem~\ref{thm:simple}]
If $A$ is simple, take $G=A$. Otherwise construct $P$ as in
Lemma~\ref{lem:buffer}.
Retain one normal edge from each parallel bundle of $A$. Let $F$ consist of all other normal edges and all loops. Thus $|F|=d=\defect(A)$. The retained edges form the connected underlying simple graph of $A$ (a single core vertex if $|V(A)|=1$).

For each $e\in F$, take a fresh disjoint copy $P_e$ of $P$. Write
the two darts of $e$ as $a_1,a_2$ with origins $u,v$, respectively.
Choose an edge $e'=x_ey_e$ of $P_e$ with darts $a'_1,a'_2$ over
$a_1,a_2$, respectively. Replace the two reversal pairs by
\[
  \{a_1,a_2\},\ \{a'_1,a'_2\}
     \quad\longmapsto\quad
  \{a_1,a'_2\},\ \{a'_1,a_2\}.
\]
Name the origins of $a'_1,a'_2$ as $x_e,y_e$, respectively. Then $e,e'$
are replaced by $uy_e,vx_e$. The same rule works for
a loop, where $u=v$. Perform all these switches to obtain $G$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.88,vertex/.style={circle,fill=edgeindigo,inner sep=2pt},every node/.style={font=\small}]
\begin{scope}[xshift=-3.7cm]
\node at (0,1.95) {Before a switch};
\node[vertex,label=left:$u$] (u) at (-1.25,.85) {};
\node[vertex,label=left:$v$] (v) at (-1.25,-.85) {};
\node[vertex,label=right:$x_e$] (x) at (1.25,.85) {};
\node[vertex,label=right:$y_e$] (y) at (1.25,-.85) {};
\draw[draw=edgeindigo,line width=1pt] (u) -- node[right] {$d_0$} (v);
\draw[draw=edgepurple,line width=1.45pt] (u) to[bend right=40] node[left] {$e$} (v);
\draw[draw=edgepurple,line width=1.45pt] (x) -- node[left] {$e'$} (y);
\draw[edgekhaki,densely dashed,rounded corners,thick] (.55,-1.35) rectangle (2.1,1.35);
\node[edgekhaki!76!black] at (1.3,-1.65) {$P_e$};
\end{scope}
\begin{scope}[xshift=3.7cm]
\node at (0,1.95) {After a switch};
\node[vertex,label=left:$u$] (u2) at (-1.25,.85) {};
\node[vertex,label=left:$v$] (v2) at (-1.25,-.85) {};
\node[vertex,label=right:$x_e$] (x2) at (1.25,.85) {};
\node[vertex,label=right:$y_e$] (y2) at (1.25,-.85) {};
\draw[draw=edgeindigo,line width=1pt] (u2) -- node[left] {$d_0$} (v2);
\draw[edgeteal,line width=1.45pt] (u2) -- (y2);
\draw[edgeteal,line width=1.45pt,preaction={draw=white,line width=4pt}] (v2) -- (x2);
\draw[edgekhaki,densely dashed,rounded corners,thick] (.55,-1.35) rectangle (2.1,1.35);
\node[edgekhaki!76!black] at (1.3,-1.65) {$P_e-e'$};
\end{scope}
\end{tikzpicture}
\caption{Switching a redundant normal edge $e$ with a lift $e'$.
The core edge $d_0$ stays in place. The two new edges cross without
meeting at a vertex.}\label{fig:switch}
\end{figure}

\paragraph{Simplicity and connectedness.}
The core has no loops and at most one edge between any pair of vertices. Each buffer is simple. Different buffers are disjoint, and every cross edge has one core and one buffer endpoint. In the loop case the two buffer endpoints are distinct. Thus no new loop or parallel pair arises, so $G$ is simple.

The core is connected. Deleting one edge from connected $P_e$ leaves at most two components, each containing an endpoint of that edge. The cross edges attach every such component to the core. Hence $G$ is connected.

\paragraph{The projection onto $A$.}
Use the identity on the original vertices and darts of $A$ and the
projection $\pi$ on the vertices and darts of every buffer. Each new
reversal pair projects to $\{a_1,a_2\}$, and the switch changes
no star. This gives a cover $c:G\Cover A$. Every fibre has $1+dp$
vertices.

\paragraph{Decoding a cover of $B$.}
Suppose $f:G\Cover B$. For each $e\in F$, set $S_e=V(P_e)$. Its induced graph $P_e-e'$ is bipartite, its order is divisible by $2m$, and exactly two edges leave it. If $e$ is a loop, the outside endpoints coincide. If $e=uv$ is normal, the permanently retained core edge of its bundle joins $u,v$. Lemma~\ref{lem:cut} therefore applies to every buffer. In particular, $f_D(a_1)$ and $f_D(a_2)$ are mutually reverse
as required by the \emph{original} reversal on $A$.

Restrict $f$ to the vertices and darts of $A$. On each retained edge
reversal was already preserved, and we have just checked it on every
restored edge. The stars at core vertices are unchanged even when
several switches meet the same vertex. This proves $A\Cover B$.

The converse follows by composition with $G\Cover A$. Finally,
\[
 |V(G)|=n+d|V(P)|=n(1+dp)\le n(1+2rd).
\]
Since $r<\Delta+2m$, this is the asserted polynomial bound. Writing
$M_A=|E(A)|$, we also have $|E(G)|=(1+dp)M_A$. With indexed vertices
and explicit edges the construction takes $O((1+dr)(n+M_A))$ record
operations once $m$ is known. One can group edges by their endpoint
indices by two counting sorts, construct $P$ once and record a lift of
each edge while constructing it. Copying and switching then take time
linear in the output size. The construction uses no other data about $B$.

If $A\stronger B$, the constructed simple graph $G\Cover A$ covers $B$, and decoding gives $A\Cover B$. The opposite implication is immediate by composition.
\end{proof}

\subsection{Consequences and scope}\label{sec:scope}
A connected simple graph that covers $A$ but fails to cover $B$
is an \emph{$(A,B)$-snark}~\cite{FKN2026}.
\begin{corollary}\label{cor:snark}
If $A,B$ are connected, $A$ has no semi-edges and $A\ncovers B$,
there is an $(A,B)$-snark within the polynomial bound of
Theorem~\ref{thm:simple}. Its cover of $A$ has odd degree.
\end{corollary}

\begin{corollary}\label{cor:connected-simple}
For fixed connected $B$, the restriction of \HC{B} to connected semi-edge-free input graphs admits a polynomial many-one reduction to the restriction to connected simple input graphs.
\end{corollary}

Both conclusions follow directly from the construction. The cover
degree is one when $A$ is simple and $1+dp$ otherwise, with
$p=\epsilon r$ even.

If $A$ has several components and no semi-edges, we can make the
replacement separately in each component. This gives
\[
  \Cov_{\simp}(H)\pmany\Cov_{\sfm}(H)
\]
for every connected $H$. Here $\Cov$ denotes the covering problem,
with subscripts $\simp$, $\sfm$, $\le1$ and $\rm all$ for simple,
semi-edge-free, semi-simple and arbitrary inputs, respectively.
If $H$ has no semi-edges, we may
reject every input containing one. Thus any difference between the two
classifications requires semi-edges in the target as well as a change
in the permitted inputs.

The construction provides more information than the decision reduction.
For example, for connected $A$ without semi-edges there is a simple
cover $U_A$, independent even of the order of the connected graph $B$,
such that
\[
 A\Cover B \quad\Longleftrightarrow\quad
 |V(B)|\mid |V(A)|\ \text{ and }\ U_A\Cover B.
\]
We give the proof and the consequences for lists and solutions in
Appendix~\ref{app:consequences}. The example in Figure~\ref{fig:two}
shows why we cannot extend the test graph construction to arbitrary
$A$ while retaining the projection onto $A$.
\section[A counterexample to strong dichotomy]{A counterexample to the Strong Dichotomy Conjecture}\label{sec:target}

We now exploit the distinction between the two graphs of
Figure~\ref{fig:two}. In this section we give a direct proof of
the following theorem. In Section~\ref{sec:example} we will see how
the general test detects the same distinction.

\begin{theorem}\label{thm:separation}
There is a connected, uncoloured, planar graph $H_0$ with $40$ vertices,
$53$ edges between distinct vertices, one loop and eight semi-edges
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item \HC{H_0} is in $\PP$ on graphs without semi-edges.
\item \HC{H_0} is $\NP$-complete on arbitrary graphs. Hardness holds
even for connected sources with a simple ordinary part and at most
one semi-edge per vertex.
\end{enumerate}
\end{theorem}

In particular the conjecture would imply $\PP=\NP$. Its first alternative
would put an $\NP$-complete problem in $\PP$ by (ii), and its second
would do so by (i). Neither part of the theorem assumes $\PP\ne\NP$.

\subsection{Three colours from two bits}

Use the four elements of $X=\F^2$ as states. We abbreviate $(0,1)$ to
$01$, and similarly for the other elements. The three nonzero states
will be our colours. Since
\[
                 x_i\ne x_j\quad\Longleftrightarrow\quad
                 x_i+x_j\ne00,
\]
it suffices to represent sums of two vectors and to rule out the zero
vector. We want all the equations to be affine when the input contains
no semi-edges.

Put a loop at $00$ and two semi-edges at each of $01,10,11$. Call
these incidences type $s$. In the input a cycle of this type must have
a common image, and forces $00$ if it is odd. A path with a semi-edge
at each end forces a nonzero state. Thus a single path can represent
a colour, with one vertex available for each occurrence of that colour.

For addition we use the involution $h(a,b)=(a,a+b)$. It remains to
make bits of different pairs agree. To this end we introduce a second
set of states $Y=\F^3$. Its three projections
\[
 P(a,b,c)=(a,b),\qquad Q(a,b,c)=(b,c),\qquad R(a,b,c)=(a,c)
\]
allow us to identify one coordinate of one pair with one coordinate
of another. We next realize the two sorts, three projections and the
involution in an uncoloured graph.
\subsection{The target graph}

For every $y\in Y$ add the three paths
\[
 P(y)-y,\qquad Q(y)-U_y-y,\qquad R(y)-V_y-W_y-y
\]
with distinct new internal vertices. For each $x\in X$ add a new
neighbour $Z_x$. Add the edge $Z_{10}Z_{11}$ and one semi-edge at
each of $Z_{00},Z_{01}$. Finally place a loop at $00$ and two semi-edges
at each of $01,10,11$. This defines $H_0$.

\begin{figure}[!ht]
\centering
\resizebox{.99\linewidth}{!}{\colorlet{hzeroOne}{edgeteal}
\colorlet{hzeroTwo}{edgepurple}
\colorlet{hzeroThree}{edgeorange}
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={font=\small},
  line cap=round,
  p12/.style={draw=hzeroOne,line width=1.32pt},
  p23/.style={draw=hzeroTwo,line width=1.26pt},
  p13/.style={draw=hzeroThree,line width=1.26pt},
  shear/.style={draw=edgekhaki,line width=1.46pt},
  terminal/.style={draw=edgemango,line width=1.54pt},
  smallvertex/.style={circle,fill=edgeindigo,inner sep=0pt,minimum size=4pt},
  xvertex/.style={circle,fill=edgeindigo,text=white,inner sep=0pt,minimum size=17.5pt},
  yvertex/.style={circle,fill=white,draw=edgeindigo,line width=.9pt,inner sep=0pt,minimum size=20pt},
  vertexlabel/.style={font=\footnotesize,inner sep=0pt}]

\draw[p12] (-5.00000,0.00000) .. controls (-6.06667,0.00000) and (-7.13333,0.00000) .. (-8.20000,0.00000);
\draw[p23] (-5.00000,0.00000) .. controls (-5.53333,-0.57500) and (-6.06667,-0.86250) .. (-6.60000,-0.86250);
\draw[p23] (-6.60000,-0.86250) .. controls (-7.13333,-0.86250) and (-7.66667,-0.57500) .. (-8.20000,0.00000);
\draw[p13] (-5.00000,0.00000) .. controls (-5.35200,0.37950) and (-5.70400,0.63376) .. (-6.05600,0.76279);
\draw[p13] (-6.05600,0.76279) .. controls (-6.41867,0.89573) and (-6.78133,0.89573) .. (-7.14400,0.76279);
\draw[p13] (-7.14400,0.76279) .. controls (-7.49600,0.63376) and (-7.84800,0.37950) .. (-8.20000,0.00000);
\draw[p12] (-5.00000,0.00000) .. controls (-4.20000,0.80000) and (-3.40000,1.60000) .. (-2.60000,2.40000);
\draw[p23] (0.00000,4.50000) .. controls (-0.33908,4.03331) and (-0.72529,3.62496) .. (-1.15862,3.27496);
\draw[p23] (-1.15862,3.27496) .. controls (-1.59196,2.92496) and (-2.07242,2.63331) .. (-2.60000,2.40000);
\draw[p13] (0.00000,4.50000) .. controls (-0.34821,4.34602) and (-0.67588,4.16662) .. (-0.98303,3.96180);
\draw[p13] (-0.98303,3.96180) .. controls (-1.29949,3.75078) and (-1.59416,3.51278) .. (-1.86703,3.24780);
\draw[p13] (-1.86703,3.24780) .. controls (-2.13188,2.99062) and (-2.37621,2.70802) .. (-2.60000,2.40000);
\draw[p12] (0.00000,4.50000) .. controls (-0.55000,3.00000) and (-1.10000,1.50000) .. (-1.65000,0.00000);
\draw[p23] (0.00000,-4.50000) .. controls (-0.27500,-3.75000) and (-0.55000,-3.00000) .. (-0.82500,-2.25000);
\draw[p23] (-0.82500,-2.25000) .. controls (-1.10000,-1.50000) and (-1.37500,-0.75000) .. (-1.65000,0.00000);
\draw[p13] (-5.00000,0.00000) .. controls (-4.63150,0.00000) and (-4.26300,0.00000) .. (-3.89450,0.00000);
\draw[p13] (-3.89450,0.00000) .. controls (-3.51483,0.00000) and (-3.13517,0.00000) .. (-2.75550,0.00000);
\draw[p13] (-2.75550,0.00000) .. controls (-2.38700,0.00000) and (-2.01850,0.00000) .. (-1.65000,0.00000);
\draw[p12] (0.00000,4.50000) .. controls (0.86667,3.80000) and (1.73333,3.10000) .. (2.60000,2.40000);
\draw[p23] (5.00000,0.00000) .. controls (4.60000,0.40000) and (4.20000,0.80000) .. (3.80000,1.20000);
\draw[p23] (3.80000,1.20000) .. controls (3.40000,1.60000) and (3.00000,2.00000) .. (2.60000,2.40000);
\draw[p13] (0.00000,4.50000) .. controls (0.42078,4.43587) and (0.79708,4.31667) .. (1.12890,4.14241);
\draw[p13] (1.12890,4.14241) .. controls (1.47078,3.96286) and (1.76545,3.72486) .. (2.01290,3.42841);
\draw[p13] (2.01290,3.42841) .. controls (2.25308,3.14067) and (2.44878,2.79787) .. (2.60000,2.40000);
\draw[p12] (0.00000,-4.50000) .. controls (-0.86667,-3.80000) and (-1.73333,-3.10000) .. (-2.60000,-2.40000);
\draw[p23] (-5.00000,0.00000) .. controls (-4.60000,-0.40000) and (-4.20000,-0.80000) .. (-3.80000,-1.20000);
\draw[p23] (-3.80000,-1.20000) .. controls (-3.40000,-1.60000) and (-3.00000,-2.00000) .. (-2.60000,-2.40000);
\draw[p13] (0.00000,-4.50000) .. controls (-0.42078,-4.43587) and (-0.79708,-4.31667) .. (-1.12890,-4.14241);
\draw[p13] (-1.12890,-4.14241) .. controls (-1.47078,-3.96286) and (-1.76545,-3.72486) .. (-2.01290,-3.42841);
\draw[p13] (-2.01290,-3.42841) .. controls (-2.25308,-3.14067) and (-2.44878,-2.79787) .. (-2.60000,-2.40000);
\draw[p12] (0.00000,-4.50000) .. controls (0.55000,-3.00000) and (1.10000,-1.50000) .. (1.65000,0.00000);
\draw[p23] (0.00000,4.50000) .. controls (0.27500,3.75000) and (0.55000,3.00000) .. (0.82500,2.25000);
\draw[p23] (0.82500,2.25000) .. controls (1.10000,1.50000) and (1.37500,0.75000) .. (1.65000,0.00000);
\draw[p13] (5.00000,0.00000) .. controls (4.63150,0.00000) and (4.26300,0.00000) .. (3.89450,0.00000);
\draw[p13] (3.89450,0.00000) .. controls (3.51483,0.00000) and (3.13517,0.00000) .. (2.75550,0.00000);
\draw[p13] (2.75550,0.00000) .. controls (2.38700,0.00000) and (2.01850,0.00000) .. (1.65000,0.00000);
\draw[p12] (5.00000,0.00000) .. controls (4.20000,-0.80000) and (3.40000,-1.60000) .. (2.60000,-2.40000);
\draw[p23] (0.00000,-4.50000) .. controls (0.33908,-4.03331) and (0.72529,-3.62496) .. (1.15862,-3.27496);
\draw[p23] (1.15862,-3.27496) .. controls (1.59196,-2.92496) and (2.07242,-2.63331) .. (2.60000,-2.40000);
\draw[p13] (0.00000,-4.50000) .. controls (0.34821,-4.34602) and (0.67588,-4.16662) .. (0.98303,-3.96180);
\draw[p13] (0.98303,-3.96180) .. controls (1.29949,-3.75078) and (1.59416,-3.51278) .. (1.86703,-3.24780);
\draw[p13] (1.86703,-3.24780) .. controls (2.13188,-2.99062) and (2.37621,-2.70802) .. (2.60000,-2.40000);
\draw[p12] (5.00000,0.00000) .. controls (6.06667,0.00000) and (7.13333,0.00000) .. (8.20000,0.00000);
\draw[p23] (5.00000,0.00000) .. controls (5.53333,0.57500) and (6.06667,0.86250) .. (6.60000,0.86250);
\draw[p23] (6.60000,0.86250) .. controls (7.13333,0.86250) and (7.66667,0.57500) .. (8.20000,0.00000);
\draw[p13] (5.00000,0.00000) .. controls (5.35200,-0.37950) and (5.70400,-0.63376) .. (6.05600,-0.76279);
\draw[p13] (6.05600,-0.76279) .. controls (6.41867,-0.89573) and (6.78133,-0.89573) .. (7.14400,-0.76279);
\draw[p13] (7.14400,-0.76279) .. controls (7.49600,-0.63376) and (7.84800,-0.37950) .. (8.20000,0.00000);
\draw[shear] (-5.00000,0.00000) .. controls (-5.21667,-0.56667) and (-5.43333,-1.13333) .. (-5.65000,-1.70000);
\draw[shear] (0.00000,4.50000) .. controls (0.00000,5.03333) and (0.00000,5.56667) .. (0.00000,6.10000);
\draw[shear] (0.00000,-4.50000) .. controls (0.91621,-4.57949) and (1.70655,-4.51913) .. (2.37102,-4.31891);
\draw[shear] (2.37102,-4.31891) .. controls (3.41518,-4.00427) and (4.14851,-3.34427) .. (4.57102,-2.33891);
\draw[shear] (4.57102,-2.33891) .. controls (4.83988,-1.69913) and (4.98288,-0.91949) .. (5.00000,0.00000);
\draw[terminal] (-5.00000,0.00000) .. controls (-5.70000,1.25000) and (-4.30000,1.25000) .. (-5.00000,0.00000);
\draw[terminal] (0.00000,4.50000) -- (0.45000,5.27942);
\draw[terminal] (0.00000,4.50000) -- (-0.45000,5.27942);
\draw[terminal] (0.00000,-4.50000) -- (-0.45000,-5.27942);
\draw[terminal] (0.00000,-4.50000) -- (-0.00000,-5.40000);
\draw[terminal] (5.00000,0.00000) -- (5.38036,0.81568);
\draw[terminal] (5.00000,0.00000) -- (5.00000,0.90000);
\draw[shear] (-5.65000,-1.70000) -- (-5.93000,-2.42000);
\draw[shear] (0.00000,6.10000) -- (0.00000,6.88000);
\node[xvertex] (X00) at (-5.00000,0.00000) {$00$};
\node[xvertex] (X01) at (0.00000,4.50000) {$01$};
\node[xvertex] (X11) at (5.00000,0.00000) {$11$};
\node[xvertex] (X10) at (0.00000,-4.50000) {$10$};
\node[yvertex] (Y000) at (-8.20000,0.00000) {$000$};
\node[yvertex] (Y001) at (-2.60000,2.40000) {$001$};
\node[yvertex] (Y010) at (-1.65000,0.00000) {$010$};
\node[yvertex] (Y011) at (2.60000,2.40000) {$011$};
\node[yvertex] (Y100) at (-2.60000,-2.40000) {$100$};
\node[yvertex] (Y101) at (1.65000,0.00000) {$101$};
\node[yvertex] (Y110) at (2.60000,-2.40000) {$110$};
\node[yvertex] (Y111) at (8.20000,0.00000) {$111$};
\node[smallvertex] (U000) at (-6.60000,-0.86250) {};
\node[smallvertex] (V000) at (-6.05600,0.76279) {};
\node[smallvertex] (W000) at (-7.14400,0.76279) {};
\node[smallvertex] (U001) at (-1.15862,3.27496) {};
\node[smallvertex] (V001) at (-0.98303,3.96180) {};
\node[smallvertex] (W001) at (-1.86703,3.24780) {};
\node[smallvertex] (U010) at (-0.82500,-2.25000) {};
\node[smallvertex] (V010) at (-3.89450,0.00000) {};
\node[smallvertex] (W010) at (-2.75550,0.00000) {};
\node[smallvertex] (U011) at (3.80000,1.20000) {};
\node[smallvertex] (V011) at (1.12890,4.14241) {};
\node[smallvertex] (W011) at (2.01290,3.42841) {};
\node[smallvertex] (U100) at (-3.80000,-1.20000) {};
\node[smallvertex] (V100) at (-1.12890,-4.14241) {};
\node[smallvertex] (W100) at (-2.01290,-3.42841) {};
\node[smallvertex] (U101) at (0.82500,2.25000) {};
\node[smallvertex] (V101) at (3.89450,0.00000) {};
\node[smallvertex] (W101) at (2.75550,0.00000) {};
\node[smallvertex] (U110) at (1.15862,-3.27496) {};
\node[smallvertex] (V110) at (0.98303,-3.96180) {};
\node[smallvertex] (W110) at (1.86703,-3.24780) {};
\node[smallvertex] (U111) at (6.60000,0.86250) {};
\node[smallvertex] (V111) at (6.05600,-0.76279) {};
\node[smallvertex] (W111) at (7.14400,-0.76279) {};
\node[smallvertex] (Z00) at (-5.65000,-1.70000) {};
\node[smallvertex] (Z01) at (0.00000,6.10000) {};
\node[smallvertex] (Z10) at (2.37102,-4.31891) {};
\node[smallvertex] (Z11) at (4.57102,-2.33891) {};
\node[vertexlabel] at (-6.60000,-1.25750) {$U_{000}$};
\node[vertexlabel] at (-6.05600,1.15779) {$V_{000}$};
\node[vertexlabel] at (-7.14400,1.15779) {$W_{000}$};
\node[vertexlabel] at (-1.26962,2.60896) {$U_{001}$};
\node[vertexlabel] at (-1.53803,4.14680) {$V_{001}$};
\node[vertexlabel] at (-2.20003,3.65480) {$W_{001}$};
\node[vertexlabel] at (-0.22500,-2.25000) {$U_{010}$};
\node[vertexlabel] at (-3.89450,0.39500) {$V_{010}$};
\node[vertexlabel] at (-2.75550,0.39500) {$W_{010}$};
\node[vertexlabel] at (4.13300,1.60700) {$U_{011}$};
\node[vertexlabel] at (1.43490,4.50741) {$V_{011}$};
\node[vertexlabel] at (2.38290,3.83541) {$W_{011}$};
\node[vertexlabel] at (-4.13300,-1.60700) {$U_{100}$};
\node[vertexlabel] at (-1.43490,-4.50741) {$V_{100}$};
\node[vertexlabel] at (-2.38290,-3.83541) {$W_{100}$};
\node[vertexlabel] at (1.42500,2.25000) {$U_{101}$};
\node[vertexlabel] at (3.89450,0.39500) {$V_{101}$};
\node[vertexlabel] at (2.75550,0.39500) {$W_{101}$};
\node[vertexlabel] at (1.26962,-2.60896) {$U_{110}$};
\node[vertexlabel] at (1.53803,-4.14680) {$V_{110}$};
\node[vertexlabel] at (2.20003,-3.65480) {$W_{110}$};
\node[vertexlabel] at (6.60000,1.25750) {$U_{111}$};
\node[vertexlabel] at (6.05600,-1.15779) {$V_{111}$};
\node[vertexlabel] at (7.14400,-1.15779) {$W_{111}$};
\node[vertexlabel] at (-6.15000,-1.75000) {$Z_{00}$};
\node[vertexlabel] at (0.50000,6.10000) {$Z_{01}$};
\node[vertexlabel] at (2.75102,-4.61891) {$Z_{10}$};
\node[vertexlabel] at (4.95102,-2.63891) {$Z_{11}$};

\node[anchor=west,font=\small] at (3.15,6.55) {\textbf{Paths for} $y=(a,b,c)$};
\draw[p12] (3.30,5.88) -- (4.15,5.88);
\node[anchor=west,font=\small] at (4.40,5.88) {$P\quad (a,b)-y$};
\draw[p23] (3.30,5.25) -- (4.15,5.25);
\node[anchor=west,font=\small] at (4.40,5.25) {$Q\quad (b,c)-U_y-y$};
\draw[p13] (3.30,4.62) -- (4.15,4.62);
\node[anchor=west,font=\small] at (4.40,4.62) {$R\quad (a,c)-V_y-W_y-y$};

\end{tikzpicture}
}
\caption{A plane drawing of $H_0$. The vertices of $X$ are indigo
with white labels, those of $Y$ are white. The paths representing
$P,Q,R$ have lengths one (teal), two (purple) and three (orange).
Khaki edges meet the $Z$-vertices. The loop and the six semi-edges
at vertices of $X$ are mango yellow. All free ends denote semi-edges.}
\label{fig:target}
\end{figure}

The three families of paths contribute $8(1+2+3)=48$ ordinary edges.
The $Z$ vertices contribute five more. The four pairs are connected
through the paths at $001,010,011$, and every other vertex reaches
one of them. Figure~\ref{fig:target} gives a planar embedding.

\paragraph{Recovering the six classes.}

We must recognize the path families in an \emph{uncoloured} input.
Starting with a common colour, retain each old colour and append the
multiset of the colours at the opposite ends of its darts. A fixed
dart contributes the colour of its own vertex. A cover preserves each
round, by induction using the local bijections. The following table
gives the stable classes of $H_0$ and their profiles.
\begin{center}
\begin{tabular}{@{}crrl@{}}
\toprule
Class & Size & Degree & Multiset of opposite classes\\
\midrule
$X$ &4&9& $2X+2Y+2U+2V+Z$\\
$Y$ &8&3& $X+U+W$\\
$U$ &8&2& $X+Y$\\
$V$ &8&2& $X+W$\\
$W$ &8&2& $V+Y$\\
$Z$ &4&2& $X+Z$\\
\bottomrule
\end{tabular}
\end{center}
Degree distinguishes $X$ and $Y$. The next round isolates $U$ and $W$
among the degree-two vertices. The third round separates $V$ from $Z$.
The table shows that no further split occurs. Apply these rounds to the
source using the same signatures. Reject any unknown signature or
incorrect profile. Conversely, if we construct a graph with the indicated
classes and counts, forgetting the classes is safe. The same three rounds
recover them, even if a semi-edge has been replaced by an ordinary edge
within its class.

\subsection{An equivalent two-class problem}\label{sec:kernel}

Suppress the degree-two vertices. Name the three types between $X$ and $Y$
by $P,Q,R$ according to the paths of respective lengths $1,2,3$ above.
Figure~\ref{fig:projections} shows the three paths at $y=101$.
Call the direct $X$--$X$ type $s$. The remaining type, $h$, follows
the edge from $X$ to $Z$. Two $Z$ vertices joined to each other give
a full path of length three. A $Z$ vertex with a semi-edge gives an
excursion from $X$ ending in that semi-edge. Replace the former by
an ordinary $h$-edge and the latter by an $h$-semi-edge.
All these decompositions are forced by the table.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
  state/.style={circle,draw=edgeindigo,minimum size=8mm,inner sep=1pt},
  point/.style={circle,fill=edgeindigo,inner sep=0pt,minimum size=4pt}]
\foreach \k in {0,1}{
  \begin{scope}[xshift=\k*7.9cm]
    \node[state] (y) at (0,0) {$101$};
    \foreach \i/\bits/\h/\col/\name in {1/10/1.35/edgeteal/P,2/01/0/edgepurple/Q,3/11/-1.35/edgeorange/R}{
      \node[state,fill=edgeindigo,text=white] (x\i) at (4.1,\h) {$\bits$};
      \draw[\col,line width=1.8pt] (y) -- (x\i);
      \ifnum\k=1
        \path (y) -- node[midway,above=1pt,sloped] {$\name$} (x\i);
      \fi
    }
    \ifnum\k=0
      \node[point,label=above:$U_{101}$] at ($(y)!.55!(x2)$) {};
      \node[point,label=below:$W_{101}$] at ($(y)!.36!(x3)$) {};
      \node[point,label=below:$V_{101}$] at ($(y)!.70!(x3)$) {};
    \fi
  \end{scope}
}
\draw[-{Stealth},edgeindigo,thick] (5,0) -- node[above=2pt] {suppress} (7,0);
\end{tikzpicture}
\space
\caption{The three paths at $101$ in $H_0$ become edges
of types $P,Q,R$ in $K$. Their other endpoints are $P(101)=10$,
$Q(101)=01$ and $R(101)=11$.}
\label{fig:projections}
\end{figure}

In the resulting typed target $K$, an $X$-vertex has two darts of each
type $P,Q,R,s$ and one of type $h$. A $Y$-vertex has one dart of each
type $P,Q,R$. The opposite state of the $h$-dart at $(a,b)$ is
\[
                     h(a,b)=(a,a+b).
\]
Its fixed states $00,01$ have $h$-semi-edges. Its other orbit is the
edge $10$--$11$. A typed cover preserves classes and types.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.0cm,y=1cm,
  state/.style={draw=edgeindigo,fill=edgeindigo!5,rounded corners=2pt,minimum width=11mm,minimum height=6mm,font=\small},
  doubleport/.style={draw=edgemango,line width=1.6pt,line cap=round},
  unitport/.style={draw=edgekhaki,line width=1.48pt,line cap=round}]
\foreach \x/\bits in {0/00,2.4/01,4.8/10,7.2/11}{
  \node[state] (x\bits) at (\x,0) {$\bits$};
}
\draw[doubleport] (x00.115) .. controls +(-1,1.32) and +(1,1.32) .. (x00.65);
\foreach \p in {01,10,11}{
  \draw[doubleport] (x\p.115) -- ++(-.45,.81);
  \draw[doubleport] (x\p.65) -- ++(.45,.81);
}
\foreach \p in {00,01}{
  \draw[unitport] (x\p.south) -- ++(0,-.7);
}
\draw[unitport] (x10.south) .. controls +(0,-1.02) and +(0,-1.02) .. (x11.south);
\node[anchor=east,text=edgemango!54!black,font=\small] at (-1.0,.74) {Double port $s$};
\node[anchor=east,text=edgekhaki!80!black,font=\small] at (-1.0,-.83) {Unit port $h$};
\end{tikzpicture}
\space
\caption{The two types within $X$ after suppression. The upper
incidences distinguish zero from the other three states. The lower
ones realize the involution $h$.}
\label{fig:ports}
\end{figure}

\begin{lemma}\label{lem:suppress}
For every source $G$ passing the profile test, $G\Cover H_0$ holds
exactly when the suppression of $G$ admits a typed cover of $K$.
Conversely, an arbitrary graph with the full typed profile can be
expanded to an uncoloured input with this equivalence. Suppression
and expansion both preserve the absence of semi-edges.
\end{lemma}
\begin{proof}
A cover respects the six classes and therefore the three projection
paths. On a $Z$--$Z$ edge, the image can be the edge
$Z_{10}Z_{11}$ or a semi-edge at $Z_{00}$ or $Z_{01}$. In the latter
case both $Z$ vertices have the same image and the source path
returns to its initial $X$-state. This is precisely an ordinary
$h$-edge mapping to an $h$-semi-edge. A terminal semi-edge at a source
$Z$ must itself have a fixed image. Hence suppression preserves the
covering conditions.

For expansion use fresh internal vertices on every path. Expand an
$h$-semi-edge to one edge to a fresh $Z$ with a terminal semi-edge.
Expand an ordinary $h$-edge to the full length-three path, even if it
will cover a semi-edge. The preceding cases prescribe its internal
images and cover both darts at each internal vertex. The other paths
extend uniquely from their type and $Y$-image, and $s$ stays unchanged.
The resulting profile is the one in the table, so intrinsic recovery
of the types proves the converse after erasing all labels.
\end{proof}

\subsection{An affine algorithm without source semi-edges}\label{sec:easy}

Give each source vertex of class $X$ a pair of unknown bits, and each
one of class $Y$ a triple. We refer to the assigned pair or triple
as its \emph{state}. We first record the exact local conditions.

\paragraph{Projection types.}
An edge of type $D\in\{P,Q,R\}$ from a triple $y$ to a pair $x$
requires $D(y)=x$. At $x$ the two incident $D$-edges must use
the two distinct members of $D^{-1}(x)$. Thus their omitted coordinates
must add to $1$. For example, the two triples $(a,b,c),(a',b',c')$
at $(i,j)$ in type $P$ satisfy
\[
              a=a'=i,\qquad b=b'=j,\qquad c+c'=1 .
\]
These equations are sufficient since there is just one edge of each
projection type at a given target triple.

\paragraph{Type $h$.}
An ordinary edge between states $x$ and $x'$ requires $x'=h(x)$.
The orientation is immaterial as $h^2$ is the identity.
An $h$-semi-edge at $(a,b)$ requires $a=0$. Each of these conditions
is sufficient because the $h$-dart is unique.

\paragraph{Type $s$.}
All vertices of a component have the same state $x$ since the target
type stays at its origin. Every component is a cycle, possibly a loop
or a digon, or a path with one terminal semi-edge at each end. The
one-vertex path has two semi-edges.
Figure~\ref{fig:s-components} illustrates the three cases of
Lemma~\ref{lem:S}.

\begin{lemma}\label{lem:S}
The possible common states of an $s$-component are exactly
\[
\begin{array}{ll}
 \F^2                         &\text{for an even cycle},\\
 \{00\}                       &\text{for an odd cycle},\\
 \F^2\setminus\{00\}           &\text{for a path with two terminal semi-edges}.
\end{array}
\]
\end{lemma}
\begin{proof}
At $00$ a cycle of any length covers the loop by cyclic orientation.
A terminal semi-edge cannot cover this loop. At every other state the
two target semi-edges must alternate along the component. This is
possible on even cycles and on paths of every length, including their
terminal semi-edges.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,
  vertex/.style={circle,fill=edgeindigo,inner sep=0pt,minimum size=4pt},
  component/.style={draw=edgemango,line width=1.6pt,line cap=round},
  state/.style={circle,fill=edgeindigo,text=white,minimum size=8mm,inner sep=1pt}]
\node[text=edgeindigo] at (3.4,.93) {Source $s$-component};
\node[text=edgeindigo] at (10.55,.93) {Possible common states};
\draw[edgeindigo!30] (0,.58) -- (13.55,.58);
\node[anchor=west] at (0,0) {Even cycle};
\node[anchor=west] at (0,-1.15) {Odd cycle};
\node[anchor=west] at (0,-2.3) {Path with semi-edges};
\begin{scope}[xshift=5.65cm]
  \draw[component] (-.9,.34) rectangle (.9,-.34);
  \draw[component] (-.9,-1.49) -- (.9,-1.49) -- (0,-.81) -- cycle;
  \draw[component] (-1.45,-2.3) -- (1.45,-2.3);
  \foreach \p in {(-.9,.34),(.9,.34),(-.9,-.34),(.9,-.34),
                  (-.9,-1.49),(.9,-1.49),(0,-.81),
                  (-.9,-2.3),(0,-2.3),(.9,-2.3)}
    \node[vertex] at \p {};
\end{scope}
\foreach \x/\bits in {8.3/00,9.8/01,11.3/10,12.8/11}{
  \node[state] at (\x,0) {$\bits$};
  \ifnum\bits=00
    \node[state] at (\x,-1.15) {$\bits$};
    \node[text=edgeindigo] at (\x,-2.3) {$\times$};
  \else
    \node[text=edgeindigo] at (\x,-1.15) {$\times$};
    \node[state] at (\x,-2.3) {$\bits$};
  \fi
}
\end{tikzpicture}
\space
\caption{Possible common states of an $s$-component.
A cross marks an excluded state. In Figure~\ref{fig:ports}, $00$ has
a loop and each of the other three states has two semi-edges.}
\label{fig:s-components}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:separation}\textup{(i)}]
Without source semi-edges only the cycle cases occur. Equate states
along each $s$-edge and set both bits to zero on every odd cycle.
Together with the projection and $h$ equations this is an affine system
of linear size over $\F$. Every cover gives a solution. Conversely
the choices above assign the actual darts independently on disjoint
types and together give a bijection on each star.
Lemma~\ref{lem:suppress} extends this to a cover of $H_0$.
Gaussian elimination decides consistency in polynomial time.
\end{proof}

\subsection{Encoding a proper $3$-colouring}\label{sec:logic}

The only non-affine condition in the preceding description is
$x\ne00$. We show how to use it both for the three colours and for
the difference of the colours at the ends of an edge.

Recall that a partial cover need only be injective on each star.
We first construct a graph $D$ with a partial cover to $K$
exactly when a given graph is $3$-colourable. In
Section~\ref{sec:completion} we fill its missing incidences without
knowing a colouring.

\paragraph{Pairs and coordinate equalities.}

Represent a free pair of bits by an even $s$-cycle of length at least
four. Represent a nonzero pair by an $s$-path on at least two vertices
with a semi-edge at each end. Use as many vertices as needed, taking
a fresh vertex for every external attachment. Call these vertices
\emph{occurrences} of the pair. All $s$-darts at an occurrence are
present. Lemma~\ref{lem:S} therefore applies even to a partial cover.

To compare one coordinate of $x$ with one coordinate of $y$, join
a fresh $Y$-vertex to separate occurrences of the two pairs. The
two projection types select the coordinates to be compared.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Type at $x$ & Type at $y$ & Common bit of $(a,b,c)$ & Condition\\
\midrule
$P$ & $R$ & $a$ & $x_1=y_1$\\
$P$ & $Q$ & $b$ & $x_2=y_1$\\
$Q$ & $R$ & $c$ & $x_2=y_2$\\
$Q$ & $P$ & $b$ & $x_1=y_2$\\
\bottomrule
\end{tabular}
\end{center}
In every row the two projections together specify the three bits,
with exactly one bit specified twice. Hence the displayed equality is
necessary and sufficient. The two darts at $Y$ have distinct types.
Each occurrence uses just one projection dart, so there is no further
injectivity condition there.

\paragraph{Adding bits and testing inequality.}

Given two available bits $u,v$, take two fresh free pairs $w,w'$.
Use the table twice to impose $w_1=u$ and $w_2=v$. Add one $h$-edge
between unused occurrences of $w$ and $w'$. Thus
\[
           w=(u,v)\quad\Longrightarrow\quad
           w'=h(w)=(u,u+v).
\]
Another comparison makes $w'_2$ equal to the requested output bit.
Conversely any choice of input bits and their correct sum extends
over this construction, including when $u=0$ and the ordinary
$h$-edge maps to a semi-edge.

\begin{lemma}\label{lem:partial}
Given a nonempty connected simple graph $F$, one can construct in
linear time a connected typed graph $D$ such that
\[
 F\text{ is $3$-colourable}
 \quad\Longleftrightarrow\quad
 D\text{ admits a partial cover to }K .
\]
Its ordinary part is simple and each vertex has at most one semi-edge.
Each $X$-vertex uses its two $s$-darts and at most one additional
dart. Each $Y$-vertex uses two distinct projection types.
\end{lemma}
\begin{proof}
For each $i\in V(F)$ take a nonzero pair $x_i$.
For every edge $ij$ take another nonzero pair $z_{ij}$ and use two
independent additions as in Figure~\ref{fig:add} to require
\[
                         z_{ij}=x_i+x_j .
\]
Over $\F^2$ this sum is nonzero exactly when $x_i\ne x_j$.
A partial cover therefore assigns a proper colouring by $01,10,11$.
Given such a colouring, assign the sums and the auxiliary pairs,
then the triples witnessing the coordinate equalities. The saturated
$s$-components have the required maps by Lemma~\ref{lem:S}.
Every other attachment uses a fresh occurrence, so these assignments
give an actual partial cover.

The construction uses a constant number of attachments per edge of
$F$. Choose each component just long enough for the attachments,
subject to the stated minima and parity. Distinct attachments have
distinct occurrences even if the same pair is used twice. This
proves the degree and simplicity assertions. Each edge construction
connects its two vertex components and includes all its auxiliary
components. Thus $D$ is connected.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
   pair/.style={draw=edgeindigo,fill=edgemango!12,rounded corners=2pt,inner sep=5pt,minimum width=14mm},
   bit/.style={circle,draw=edgepurple,fill=edgepurple!6,inner sep=0pt,minimum size=4.5mm,
               font=\footnotesize},
   every label/.style={font=\small},thick]
 \node[pair] (i) at (0,0.78) {$x_i$};
 \node[pair] (j) at (0,-0.78) {$x_j$};
 \node[bit] (u) at (2.12,0.78) {$Y$};
 \node[bit] (v) at (2.12,-0.78) {$Y$};
 \node[pair,fill=edgeindigo!5] (w) at (4.42,0) {$w=(u,v)$};
 \node[pair,fill=edgeindigo!5] (t) at (8.65,0) {$w'=(u,u+v)$};
 \node[bit] (y) at (11.1,0) {$Y$};
 \node[pair] (z) at (13.05,0) {$z_{ij}$};
 \draw[draw=edgeindigo,line width=1pt] (i) -- node[above,font=\small] {$x_{i,r}$} (u) -- node[above,font=\small] {$w_1$} (w);
 \draw[draw=edgeindigo,line width=1pt] (j) -- node[below,font=\small] {$x_{j,r}$} (v) -- node[below,font=\small] {$w_2$} (w);
 \draw[draw=edgekhaki,line width=1.45pt] (w) -- node[above] {$h$} (t);
 \draw[draw=edgeindigo,line width=1pt] (t) -- node[above,font=\small] {$w'_2$} (y) -- node[above,font=\small] {$z_{ij,r}$} (z);
\end{tikzpicture}
\caption{One coordinate $r\in\{1,2\}$ of the inequality test.
Each box represents a whole $s$-component. Each circle compares
the indicated coordinates via the two projections from the table.
The middle edge adds $u=x_{i,r}$ and $v=x_{j,r}$. The second
coordinate test uses fresh middle boxes and comparison vertices.}
\label{fig:add}
\end{figure}

\subsection{Completing the reduction}\label{sec:completion}
The graph $D$ already contains all the conditions on colours. Completing
it separately for each colouring would defeat the purpose of the
reduction. We need one completion which works for every partial cover.
Theorem~\ref{thm:typed-partial-completion} below gives this for any connected
equitable target. Here an explicit choice of auxiliary graph
also gives the following bound.

\begin{lemma}\label{lem:completion}
From $D$ in Lemma~\ref{lem:partial} one can construct a connected
full-profile typed graph $C$ containing $D$, of order at most
$2016|V(D)|$, such that $C\Cover K$ exactly when $D$ has a partial
cover to $K$. Its ordinary part is simple and every vertex has at
most one semi-edge.
\end{lemma}

\begin{proof}
Use a private copy of the graph $L$ of Appendix~\ref{app:smallblock}
at each vertex of $D$, identifying the vertex with a root of the
correct sort. The switch in the proof of
Theorem~\ref{thm:typed-partial-completion} uses only the prescribed
darts at that root. At an $X$-vertex we prescribe both $s$-darts and
at most one other dart. At a $Y$-vertex we prescribe two different
projection types. Lemma~\ref{lem:star} supplies exactly these choices.
Thus the switch preserves the whole copy of $D$ and every
partial cover extends. Conversely, restriction to $D$ gives a partial
cover. The construction is semi-simple. Keep the component containing
$D$, which is connected. Each block has 2016 vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:separation}\textup{(ii)}]
\problem{$3$-Colouring} is $\NP$-complete~\cite{GJS}. We may start with
connected nonempty simple graphs. Join distinct components in a tree
by single edges and permute the three colours separately in each
component to satisfy the added edges.
Apply Lemmas~\ref{lem:partial} and~\ref{lem:completion} and expand
as in Lemma~\ref{lem:suppress}. All semi-edges created in the reduction
have type $s$. The expansion replaces ordinary edges by paths with
fresh internal vertices. It preserves connectivity and simplicity
of the ordinary part, and introduces no new semi-edges.
The uncoloured result covers $H_0$ exactly when the starting graph
is $3$-colourable. The reduction has linear size and time.
Vertex and dart maps are polynomial certificates.
\end{proof}

\paragraph{Size of the construction.}
For a connected $F$ with $m\ge1$ edges the partial graph can be taken
to have exactly $28m$ vertices. The pair $x_i$ needs two occurrences
per incident edge, giving $4m$ in total. For each edge, $z_{ij}$ uses
two more. The two additions use four free pairs on four-cycles and
six comparison vertices. This gives $4+2+16+6=28$ vertices per edge.
Thus completion uses at most $28\cdot2016m$ vertices before expansion.
The full profile gives twice as many $Y$-vertices as $X$-vertices.
Each $Y$ accounts for one $U$, one $V$ and one $W$ in the expansion,
and each $X$ accounts for one $Z$. The expansion factor is therefore
$10/3$, giving at most $188\,160m$ vertices in the final graph.
The single-vertex instance of \problem{$3$-Colouring} uses one two-vertex
$s$-path before completion and gives at most $13\,440$ vertices
after expansion.
\section[From graphs to typed kernels]{From graphs to typed kernels}\label{sec:normal}

In the example, the lengths of three paths allowed us to recover
three different projections from the uncoloured graph. To see which
information can be recovered in general, we use the degree partition
of a graph~\cite{Degree}. Start with all vertices in one class, and
repeatedly split classes according to the multiset of classes seen
by their darts. This gives the coarsest equitable partition. Indeed,
an equitable partition refines every partition obtained in this
procedure, by induction on the rounds. The stable partition is itself
equitable.

Kratochv\'{\i}l, Proskurowski and Telle~\cite{KPTcol} introduced
reductions to coloured directed multigraphs of minimum degree at
least three. Here we also have to track semi-edges in both directions
of the reduction. We use the original classes at the ends of each dart to assign its
first port. After deleting trees and suppressing vertices of degree
two we keep these port names. Two new edges between the same pair of
classes may therefore have different types.

\begin{lemma}[Reduction to branching vertices]\label{lem:normal}
For every fixed connected $H$ we can either solve \HC{H} in
polynomial time or construct a connected equitable typed target $K$
of minimum degree at least three with
\[
 \Cov_{\sfm}(H)\pmany\Cov_{\sfm}(K),\qquad
 \Cov_{\rm all}(H)\pmany\Cov_{\rm all}(K).
\]
On the right the covering projections must respect the sorts and
ports. Both transformations have linear output size for fixed $H$.
\end{lemma}
\begin{proof}
\emph{Refine.} Start with a common colour. At each round retain the old
colour and append the multiset of colours of $o(\bar a)$ over all darts
$a$ at the vertex. The stable classes of $H$ are our sorts. A port is
the ordered pair of the two sorts of a dart. A cover preserves every
round by star bijectivity. Run enough rounds on $G$ to separate the
target classes, reject every source signature absent from the target,
and check the full profile. These checks use only the two graphs.
Conversely, on any graph with this intended profile, induction on the
rounds recovers the intended classes after all labels are forgotten.
There is no extra flag for loops or semi-edges.

\emph{Prune.} Repeatedly delete entire sorts of current degree at most
one, retaining all surviving port names. The profile synchronizes
these deletions in source and target. If a nonempty core remains, each
deleted vertex has a single ordinary edge to a later sort. Otherwise
it would be isolated, have just a semi-edge, or belong to an isolated
pair in a connected remainder. Thus the deleted vertices form rooted
trees determined by the counts of children in each sort. A core cover
extends by matching children of each sort bijectively at each mapped
parent, in reverse deletion order. The same prescription restores trees
to any full-profile core input.

An empty core means an ordinary tree with at most one semi-edge.
Indeed, an ordinary cycle or the path joining two semi-edges survives.
The inverse image of the tree edges consists of copies of the tree,
by unique path lifting. The distinguished roots above a possible
semi-edge are paired by ordinary edges or carry single semi-edges.
There are at most two tree copies per connected source component,
giving a finite test. If the nonempty core has degree two throughout,
try the image of one dart in each source component. Reversal and exchange
of the two darts at each vertex propagate all images. Check consistency.
This includes loops, two parallel edges, and paths with terminal
semi-edges.

\emph{Suppress.} Now keep only vertices of degree at least three,
called branches, and their darts. Define the new reverse of a branch
dart by crossing it, switching to the other dart at every degree-two
vertex and continuing until a branch is reached. The terminal incoming
dart is the new reverse. Crossing a semi-edge reverses the walk along
the same excursion. Reading the walk backwards shows that this is an
involution. Its fixed darts are exactly the excursions ending at a
semi-edge, including a semi-edge at a branch itself.

The initial port determines this entire sequence of ports and the
terminal port. At an internal vertex the arriving port determines which
of its two incidences remains, including when they have the same port.
In the connected target every such walk terminates. Indeed, the
degree-two pieces are paths between branches or paths from a branch
to a terminal semi-edge. A closed degree-two component would be
separate. The same argument on port sequences forces termination in
any source passing the profile test, since every internal starting
port also occurs in the target. Keep the original branch port names
and use the induced terminal-port involution as their new reversal.
This is $K$. For each retained port we store its entire walk as a
word in the old ports. The word for the reverse port is obtained by
reading backwards and reversing each letter.

A cover commutes with this walk, hence induces a kernel cover.
Conversely, expand each ordinary source kernel edge along its full
port sequence with fresh internal vertices. If its target image is a
semi-edge, the sequence has length $2r+1$ for an excursion with $r$
internal vertices. The two halves traverse the same target path in
opposite directions and the central ordinary edge covers the terminal
semi-edge. For a source kernel semi-edge use just the first half and
the terminal semi-edge. If a source kernel semi-edge has a port with
no target fixed dart, reject, since reversal cannot be preserved.
The expansion thus uses only the stored words and the source reversal,
without having to find a cover. On surviving inputs it inverts
suppression up to isomorphism and extends any kernel cover by the same
deterministic walk. Each internal star is covered
bijectively. The constructed graph has the full inherited profile,
so tree restoration and colour recovery complete the reverse reduction.
All replacements have bounded size. At any rejection one may output
a fixed negative instance, for example a graph of excessive degree.
\end{proof}

\paragraph{Example.}
For $H_0$ the degree partition has the six classes listed in
Section~\ref{sec:target}. No trees are deleted. The classes $U,V,W,Z$
disappear under suppression and the remaining kernel has twelve
vertices. The three types from $Y$ to $X$ have multiplicities $(1,2)$.
The excursions through $Z$ give type $h$, whereas $s$ comes from
the direct incidences within $X$. This is precisely the graph of
Lemma~\ref{lem:suppress}.

Suppression can create loops or multiple edges even in a simple
input. A new semi-edge, on the other hand, can arise only from an
old semi-edge. We will use the reductions with this distinction in
mind when we return to the four input classes.
\section[Large ports]{Large ports}\label{sec:high}
Let $K$ be a connected equitable typed target of minimum degree at
least three. A port $a$ is a \emph{unit port} if $d_a=1$,
a \emph{double port} if $d_a=2$ and a \emph{large port} if $d_a\ge3$.

A port $a$ is \emph{deterministic} if, at each state $x$ of its
sort, all darts of port $a$ at $x$ lead to the same neighbour.
Several darts may lead to that neighbour. A port is
\emph{nondeterministic} if it leads to two distinct neighbours at
some state. A type is \emph{balanced} if its
two multiplicities agree.

Theorems~\ref{thm:high} and~\ref{r13-typed-bouquet-transfer}
give two hardness tests for large ports. We defer the proof of
Theorem~\ref{thm:high} to Sections~\ref{sec:rigidity} and~\ref{sec:wires}.
Section~\ref{sec:residual} describes the kernels that remain when
neither test applies.

\subsection{A port with two distinct neighbours}

\begin{theorem}[Nondeterministic large port]
\label{thm:high}
Let $K$ be a fixed finite connected typed graph with an equitable
profile and minimum total degree at least three. Suppose that at some
vertex a large port leads to two or more distinct
vertices. Then typed \HC{K} is NP-complete
even on connected simple bipartite sources with the full profile.
\end{theorem}

The point of the theorem is that a \emph{single} such port suffices.
Here is the idea of the reduction. Use three incidences at a time.
If each triple of variables has to use the same nonconstant multiset of
three images, a rainbow colouring suffices. Conversely, one of the
images occurs just once, and selecting it gives an exact-one assignment.
We need to enforce the same multiset in every triple without prescribing
individual images.

A tempting way to repeat a variable is to split a vertex into leaves
and distribute the leaves among several constraints. A partial cover
can, however, send the leaves to different vertices, or use one
incidence twice when the leaves are merged. Section~\ref{sec:rigidity}
constructs a rooted cover in which every partial cover of the split
restores the full star. Section~\ref{sec:wires} uses it to repeat an
ordered pair of vertex images and to force the common multiset. The
canonical double allows the construction to work for either direction
of a type and also for a self-reverse port.

For regular graphs we obtain the following extension of the results
for simple graphs~\cite{KPT,Fiala} and trees with added semi-edges~\cite{Trees}.

\begin{corollary}[Regular targets]\label{cor:regular}
For connected regular $H$ of degree $r\ge3$ with at least two
vertices, \HC{H} is polynomial-time solvable for the pure $r$-dipole and
$\NP$-complete even on simple bipartite sources otherwise.
\end{corollary}
\begin{proof}
There is one stable sort and one port. If the port is deterministic,
connectedness forces $H$ to be the pure $r$-dipole. Its covers are precisely the ordinary $r$-regular
bipartite graphs by one-factorization. Otherwise Theorem~\ref{thm:high}
applies directly. A single sort and port impose no extra requirement.
\end{proof}
In particular, making a tree on at least two vertices $r$-regular
by adding semi-edges gives a target on the hard side for every
$r\ge3$. The one-vertex case is covered by the next lemma.

\subsection{One-vertex components and fibre counting}\label{sec:bouquet}
In this subsection we assume that every
large port is deterministic. If the two
multiplicities of a type are $q>p$ with $q\ge3$, all $q$ darts at
one end would have to enter a single port of capacity $p$. Hence
the only unbalanced possibility is $(2,1)$ up to reversal.

A deterministic port of a balanced type induces a bijection
between the state sets, since the darts from one state exhaust the
reverse port at its neighbour. For a self-reverse port this bijection
is an involution. Consider the subgraph on its sort formed by the
edges of this type. The two-element orbits give pure dipoles, while
the fixed points give \emph{one-vertex components} of the form $F(s,\ell)$.
We first recall a sufficient condition for \HC{F(s,\ell)} to be
NP-complete and then show how one such component can force hardness
for the whole target.

A perfect semi-matching consists of whole
edges using exactly one dart per vertex. It can use semi-edges but
cannot use a loop. For an ordinary $r$-regular source and $r=s+2\ell$,
\[
 S\Cover F(s,\ell)
 \quad\Longleftrightarrow\quad
 S\text{ has }s\text{ pairwise edge-disjoint perfect matchings}.
\]
The forward implication takes the inverse images of the semi-edges.
For the converse, two-factorize the remainder as in
Section~\ref{sec:prelim} and orient each cycle to cover a loop.

\begin{lemma}[One vertex]
\label{lem:one-hard}
For $s\ge2$ and $r=s+2\ell\ge3$, \HC{F(s,\ell)} is
$\NP$-complete on simple graphs.
\end{lemma}
\begin{proof}
We give the degree-padding argument of
Bok et al.~\cite[Theorems~13--14]{BFFJK2025full}. Put $k=\max(3,s)$ and
start from \problem{$k$-Edge-Colouring} on simple $k$-regular graphs,
which is $\NP$-complete~\cite{Holyer1981,LevenGalil}. On such a graph $s$
disjoint perfect matchings suffice, since when $s=2$ the remaining
edges form the third matching. If $r=k$, we are done.

For $r>k$ we need a simple graph of even order, regular of degree
$r$ except for one vertex $x$ of degree $r-2$, with $r-2$ disjoint
perfect matchings. Use the one-factorization of $K_{2r+2}$ obtained
by adjoining $\infty$ to $\mathbb Z_{2r+1}$. In factor $i$ pair
$\infty$ with $i$ and pair $i+j$ with $i-j$ for $1\le j\le r$.
Choose distinct $x,y,z$ and take $r$ factors including those of
$xy,xz$ but omitting the factor of $yz$. Replace $xy,xz$ by $yz$.
The other $r-2$ factors survive.

Take two copies of the input. At each pair of corresponding vertices
attach $r-k$ private copies of this graph, joining both vertices to
$x$ in each copy. The result is simple and $r$-regular. A perfect
matching crosses an even-order block an even number of times and
can use at most one exit at $x$, hence none. The desired $s$ matchings
therefore restrict to each original copy. Conversely they extend
inside every block since $s\le r-2$. Indeed, for $s=2$ we have
$r\ge4$, and for $s\ge3$ the positive difference $r-s$ is even.
\end{proof}

\begin{theorem}[Hardness from a one-vertex component]\label{r13-typed-bouquet-transfer}
Let $K$ be connected with an equitable profile. If a deterministic
self-reverse port $\rho$ has degree $r\ge3$ and at least two semi-edges
at some state, then typed \HC{K} is
$\NP$-complete even on simple full-profile inputs.
\end{theorem}
\begin{proof}
\leavevmode{The subgraph formed by the $\rho$-edges consists of pure dipoles
and one-vertex components. Let $s_*$ be the largest number of semi-edges
in a one-vertex component. Call a fixed state \emph{maximal} if its
component has $s_*$ semi-edges and \emph{lower} otherwise.
Write $R=F(s_*,(r-s_*)/2)$.} Reduce from \HC{R}
on simple inputs by Lemma~\ref{lem:one-hard}.

\emph{The counting argument.} First allow arbitrary outputs. For
an $r$-regular input $S$ on $n$ vertices, take $n$ copies of $K$.
Choose a maximal state and replace the $n$ copies of its
one-vertex component by $S$, keeping every other incidence. A cover of $S$ to $R$ extends
by projection. Conversely, any cover has fold $n$. Each copy of
a lower state maps to a lower state, since the loops and semi-edges
at port $\rho$ exhaust that port and must retain their kinds. These vertices already
exhaust the fibres over all lower states. Thus each component of $S$
covers $R$ or a dipole. A graph covering the dipole is regular
bipartite, hence also covers $R$ by one-factorization.

\emph{Simple replacements.} We only need to keep the lower states
occupied. Put $N=2r+1$. For every $0\le s<s_*$ of the same parity
as $r$ construct a simple $r$-regular graph $P_s$ on two sides of
$N$ vertices each. On each side take the first $r$ near-perfect
matchings $M_0,\ldots,M_{r-1}$ obtained by deleting $\infty$ from
the factorization above, with $M_a$ missing $a$. Join the two copies
of $a$ across the sides for $0\le a<s$, completing $s$ disjoint
perfect matchings.

On each side separately, for $a=s,s+2,\ldots,r-2$, close
$M_a\cup M_{a+1}$ by the edge $\{a,a+1\}$. This edge belongs to the
unused $M_{a+r+1}$, so simplicity is preserved. Each union before
closure is a Hamilton path. Indeed a cycle in it would be invariant
under the two reflections about $a$ and $a+1$, hence under translation
by two, transitive on $\mathbb Z_N$. This is impossible since the
two endpoints have degree one. At least one pair is closed on each
side, since $r-s\ge2$.

Every perfect matching must cross the cut since each side is odd. Hence for $s>0$ this connected graph has exactly
$s$ as the maximum number of disjoint perfect matchings. For $s=0$
each of the two odd components has none. Thus every component covers
$F(s,(r-s)/2)$ and none covers $R$ or a dipole.

Take a fixed simple bipartite cover $L\Cover K$ of fold $m$ from
Section~\ref{sec:prelim}. Use $2Nn$ disjoint copies of $L$.
Remove all $\rho$-edges over one-vertex components. For each
$y\in V(L)$ above such a component, place on the copies of $y$
\[
 \begin{cases}
 n\text{ disjoint copies of }P_s &\text{over a lower state with count }s,\\
 2N\text{ disjoint copies of }S &\text{over a maximal state}.
 \end{cases}
\]
The old edges stay within layers and the new edges cross layers.
The result is simple and has the full profile. A cover of $S$ to
$R$ again extends by projection on the retained edges.

Conversely each inserted component covers one component of the
target port, since all its $\rho$-stars are full. The lower
replacements can only map to lower states. There are $2Nnm$
vertices per lower state in the construction, exactly the fold of
any cover. Thus all lower fibres are full, and every component of
$S$ covers $R$ by the counting argument. Incorrect degrees or empty
inputs can be handled by using $P_{r\bmod 2}$ in place of $S$ as
a fixed negative seed. The construction has linear size for fixed $K$.
\end{proof}

\subsection{Rigidity of full stars by cyclic switches}
\label{sec:rigidity}

For Theorem~\ref{thm:high} we need a rooted common
cover with two properties. First, every compatible bijection at
the root must extend to a cover. Theorem~\ref{thm:flexible-cover}
gives this property, and its proof in Section~\ref{sec:covertools}
uses only Section~\ref{sec:prelim}. Second, if we split the root
into leaves, merging them again must turn every partial cover
of the split graph into a cover of the original graph.

Fix a finite nonempty family $\mathcal J$ of finite connected
multigraphs with a common equitable profile of vertex colours and edge
types. Each edge has two ends of opposite bipartition bits, determined
by their colours. Thus there are no loops or semi-edges in this
subsection. Write $A,B$ for two colours joined by a selected type
$\rho$, of degrees $q$ at $A$ and $p$ at $B$. Throughout this subsection
\[
 q\ge3,\qquad 1\le p\le q,\qquad d_B\ge3,\qquad \delta(J)\ge2,
\]
where $d_C$ denotes the full degree of colour $C$ and the last
inequality holds for each $J\in\mathcal J$. We also write $C$ for
the set of vertices of that colour in the graph under consideration.
We allow parallel edge copies and arbitrary other types.
The construction works for both $p<q$ and $p=q$.

We will force a whole root star by first controlling just two edges at
an $A$-root. One cyclic switching construction then transfers rigidity
to the full star at $B$, and a second application of the same
construction transfers it back to $A$.

\subsubsection{Cuts and fibre counts}

Write $M:u$ for the \emph{split} of a rooted cover $(M,u)$. Replace
$u$ by a separate leaf of its colour at each incident edge, keeping
the edge type. To \emph{open} two edges at $u$, keep $u$ and replace
each chosen edge $uv$ by $uv'$ and $u'v$, with fresh leaves $u',v'$
of the colours of $u,v$ and both edges of the original type.
The split removes one vertex and creates $\deg(u)$ leaves. The
opening keeps all original vertices and creates four leaves.
In both cases we call the remaining original vertices \emph{full}.
A partial cover is locally bijective there.

\begin{definition}\phantomsection\label{rig:good}
A partial cover of a split is \emph{incidence-good} if the leaves
have a common image $x$ and their edges use every individual dart at
$x$ exactly once. Equivalently, merging the leaves restores a genuine
cover. A split is incidence-good if this holds for every partial
cover to any family member.
\end{definition}

Call a rooted common cover \emph{flexible} if it realizes every
compatible full root-star bijection to every permitted root image in
every member of $\mathcal J$.

\begin{lemma}[Components of a split]\label{rig:split-connectivity}
Suppose $(M,u)$ is connected and flexible with incidence-good split.
If a family member has two states of the root colour, the split is
connected. In any case all leaves of a given port lie in one
split component.
\end{lemma}
\begin{proof}
Every component contains a leaf. If two root images are possible in
one member, on distinct components we could use projections with
distinct root images, violating goodness. Now suppose leaves of one
port lie in different components. On just one component switch from a
genuine projection to one with the same root image exchanging the two
corresponding root darts and fixing all others. The exchanged darts
are distinct even for parallel edges. One now occurs twice among the
leaf edges, a contradiction.
\end{proof}

Fix a member $J$ and a partial cover. Write $h_x$ for the number of
full vertices over $x$. For each individual edge $e=xy$ let $b_e(x,y)$
count edges over $e$ from a full vertex over $x$ to a leaf over $y$.
The full-to-full edges over $e$ number both $h_x-b_e(x,y)$ and
$h_y-b_e(y,x)$. Consequently
\begin{equation}\label{rig:variation-eq}
 h_x-h_y=b_e(x,y)-b_e(y,x),\qquad
 \sum_{e=xy}|h_x-h_y|\le \#\{\text{leaves}\}.
\end{equation}
Connectedness bounds every pairwise difference by this sum.
If $M$ covers $J$ with fold $m$, a split removes just one vertex
from the original colour totals. In particular, if
$h=m\mathbf1-e_x$ with $e_x$ the unit vector at a state $x$ of the
root colour, each target edge incident with $x$ requires a leaf
over $x$ by \eqref{rig:variation-eq}. These $d_{\mathrm{col}(x)}$
leaves exhaust the boundary, proving incidence-goodness.

\subsubsection{A two-edge opening at a large port}

We first build a flexible $A$-rooted cover so that after opening any
two selected root edges every partial cover has constant full-vertex
fibres. Auxiliary source labels used to achieve this property impose
no restrictions on candidate maps.

\begin{lemma}[Two-edge opening]\label{rig:two-star}
There is a connected simple flexible common cover rooted at $A$ with
the following property. Open any two selected root edges. For every partial
cover into $J\in\mathcal J$, all $h_x$ equal the unsplit fold, and both
new leaves of colour $A$ have the image of the root.
The auxiliary structures enforcing this property persist under
further covers.
\end{lemma}
\begin{proof}
In each case below we take a lift of one family member, retain a
connected component, and use the flexible common-cover theorem
(Theorem~\ref{thm:flexible-cover}) with this component as reference.
Thus the resulting graph covers every family member and retains the
indicated structure. For a candidate partial cover fix its target $J$,
write $m$ for the actual unsplit fold over $J$ and set $z=h-m\mathbf1$.
The sum of $z$ on each colour is zero since all original vertices
remain. On selected edge copies $e=xy$, $x\in B$, $y\in A$, we have
\begin{equation}\label{rig:star-gradient}
 z_x-z_y=P(e)-Q(e).
\end{equation}
Here $Q(e)=b_e(y,x)$ counts the uses of $e$ at the root and
$P(e)=b_e(x,y)$ its uses at the two opposite original endpoints.
Both multisets have size two. Local bijectivity at the root makes
the members of $Q$ distinct, and they share their $A$-endpoint.
All nonselected gradients vanish by \eqref{rig:variation-eq}.
It suffices to show $z=0$, since then $P=Q$ and both $A$-leaves
must map to that shared endpoint.

\paragraph{Case $p\ge2$.}
Give the source $B$-vertices $q$ possible labels and its $A$-vertices
$p$ possible labels so that each selected star sees every opposite
label once. Indeed, use sheets $(i,j)\in\mathbb Z_q\times\mathbb Z_p$,
labelling the $B$-side by $i$ and the $A$-side by $j$. Number selected
edges at each endpoint independently, from zero. For $e=xy$ as above
join sheet $(i,j)$ at $x$ to sheet $(i+n_y(e),j+n_x(e))$ at $y$,
where $n_v(e)$ is the local number. Copy the other edges sheetwise.
At fixed $x$ the neighbour labels are $j+n_x(e)$, and at fixed $y$
they are $i-n_y(e)$ for sheet $(i,j)$ there. Both lists run through
all opposite labels. This property pulls back under every further cover.

Let $W$ be the selected multiplicity matrix of $J$ with rows $B$ and
columns $A$. An $A$-label different from the root's has intact stars
partitioning the original $B$-vertices by their unique neighbour of
this label. Counting their images gives $h_B=Wu'$ for the integral
vector of image counts of these labelled centres. Subtract the same
count for a genuine unsplit projection. Likewise one $B$-label
avoids both cut edges since $q\ge3$. Hence
\begin{equation}\label{rig:lattice-x}
 z_B=Wu,\qquad z_A=W^{\mathsf T}v,\qquad
 u\in\mathbb Z^A,\quad v\in\mathbb Z^B .
\end{equation}

We first exclude a particular cut, then show that every nonzero $z$
would give such a cut. For $\epsilon\in\{-1,1\}$ give every selected
edge copy $xy$ the signed flow from $B$ to $A$
\[
             (p u_y-\epsilon)(q v_x-\epsilon).
\]
Give every other edge zero flow. The divergence vanishes at every
vertex with $z=\epsilon$. Indeed, by \eqref{rig:lattice-x} the first
factors sum to $p(z_x-\epsilon)$ at $x$, and the second factors to
$q(z_y-\epsilon)$ at $y$. Suppose a set of constant value $\epsilon$
has a boundary consisting of $r=1$ or $2$ selected edges all meeting
the same $A$-vertex $y$. All boundary edges have the same orientation
relative to the set, whether $y$ lies inside or outside. Summing
divergences over the set gives
\[
     0=(p u_y-\epsilon)
         \left(q\sum_{xy\ \mathrm{crossing}}v_x-\epsilon r\right).
\]
Neither integral factor vanishes since $p\ge2$ and $0<r<q$.

If $z$ is nonzero, its minimum is negative and its maximum positive.
Let $n$ be the number of negative gradients in
\eqref{rig:star-gradient}. They are all $-1$, meet a common $A$-vertex
and cross a single level cut. The signed sum is $|P|-|Q|=0$,
so connectedness forces $n\ge1$. Counting each edge once for every
integer level it crosses, and writing $\delta_J(S)$ for the edges
with exactly one end in $S$, gives
\[
 \sum_{t=\min z}^{\max z-1}\bigl|\delta_J(\{z\le t\})\bigr|
 =\sum_{e=xy}|z_x-z_y|=2n\le4.
\]
All these cuts are nonempty. There are at least
two and at most three, since one of them contains all $n$ negative
edges and the others share at most $n\le2$ positive units.
For two cuts both extreme values are units. Either one boundary is
a singleton, or the two cuts each have size two and one consists of
the two negative edges. For three cuts, the sizes are $2,1,1$ in
some order, with the negative edges forming the double cut. At least
one extreme value is then a unit. Thus in either case some extreme
level set has constant value $1$ or $-1$ and the forbidden boundary,
contradicting the zero-flow argument.

\paragraph{Case $p=1$.}
The first flow factor can now vanish. We enforce divisibility of
the $B$-fibre counts instead. Delete all selected edges in a family
member. Every remaining component meeting $B$
contains a cycle. Otherwise such a tree $T$ has all leaves of colour
$A$, since $B$ retains at least two incidences and other colours lose none.
The colour counts in this tree satisfy $|B\cap T|=q|A\cap T|$.
Indeed, along any path of positive colour adjacencies in the remaining
profile, double counting gives the same ratios of class sizes in $T$
as globally, where the deleted type gives $|B|=q|A|$.
Yet in simultaneous rounds of deleting all vertices of degree at
most one in $T$, each colour disappears in a single round since
deleting whole colours preserves equitability.
Round sizes cannot increase in a tree, since each newly deleted vertex
lost a distinct leaf in the preceding round. Hence $|B\cap T|$ is
at most the initial number of leaves, a contradiction.

Choose a prime $\ell>4$ larger than every member's order. On a reference
member take an $\ell$-sheet cyclic lift. In each remaining component
meeting $B$ choose a spanning tree and shift the sheet by one along
one oriented edge outside the tree. All other shifts are zero,
including on the selected edges. Each such component lifts connectedly, since its
fundamental cycle generates the sheet group. Its lifted order is
divisible by $\ell$, and so is the order of every component above it in
a further cover. The opening leaves all nonselected edges intact.
On the original vertices, each component of the nonselected graph
meeting $B$ therefore covers
a target component of order less than $\ell$. As $\ell$ is prime,
it divides the fold. Each $B$-fibre size is a sum of such folds.
Any two differ by at most four by \eqref{rig:variation-eq}, hence
all are equal to their mean $m$. At each $y\in A$ a selected edge
outside $Q$ exists, giving $h_y\le m$ by \eqref{rig:star-gradient}.
The unchanged $A$-total forces equality. Every nonselected component
meets $A$ or $B$ by connectedness, so $z=0$ everywhere.
\end{proof}

\subsubsection{Controlling the other colours}

Write $(C,D)$ for either ordering of $A,B$. The next step will
split a $C$-root and force all $D$-fibres to have the same size.
To recover the entire root star we must prevent the deficit of one
vertex in $C$ from spreading to other colours.

An \emph{outside component} is a component of the graph induced by
all colours other than $C,D$. Call it $C$-only if it meets $C$ by
an edge but has no edge to $D$. For a $C$-only
component $T$ with $r$ boundary incidences put
\[
  g(T)=
  \begin{cases}
    r & \text{if $T$ is a tree},\\
    2 & \text{otherwise}.
  \end{cases}
\]
In a tree $r\ge2$ since $2|V(T)|\le 2|E(T)|+r$. For each occurring
value $g$ give the vertices of colour $C$ an auxiliary coordinate in
$\mathbb Z_g$. Require that the $C$-ends of the boundary incidences of
each such $T$ with $g(T)=g$ occur equally often at every coordinate
value, counting multiplicity. We call this $C$-balance.

Both balances can be imposed by a single finite lift of any reference
graph. Use the product of the coordinate groups as sheets,
with separate coordinates for the two colours. For a
tree, use zero internal shifts and shift its boundary edges towards
$C$ by $0,\ldots,r-1$ in the indicated coordinate. For a cyclic
component shift one oriented non-tree edge by one in the indicated
binary coordinate. With the other coordinates fixed,
its connected double lift sees every boundary
incidence once in each sheet. All unspecified shifts are zero.
The prescriptions are disjoint. Balance survives taking connected
components and all further covers. Indeed, every outside component
above $T$ covers it with a constant fold, multiplying all boundary
counts by that fold. Connected finite covers of trees are copies,
and covers of cyclic components are cyclic, so $g(T)$ is unchanged.
This also shows that we can install both balances on the reference
in Lemma~\ref{rig:two-star} before applying rooted flexibility.
In separate graphs use the same coordinate names, adding unused
coordinates arbitrarily if necessary.

\begin{lemma}[A single deficit]\label{rig:unique-deficit-criterion}
Split a $C$-root of a $C$-balanced common cover. If in a partial cover
the fibre counts on $D$ are congruent modulo some integer greater
than $d_C$, then that partial cover is incidence-good.
\end{lemma}
\begin{proof}
Let $m$ be the unsplit fold. By \eqref{rig:variation-eq} all $D$-counts
are equal and hence $m$. Every $x\in C$ has a selected neighbour in
$D$, so $h_x\le m$ since all leaves have colour $C$. The $C$-total
leaves exactly one state $x_*$ with $h_{x_*}=m-1$, all others having $m$.

On each target outside component $T$ the count $h_T$ is constant.
If it touches $D$ this count is $m$. Otherwise $h_T\ge h_x$ at every
neighbour $x\in C$, so $h_T<m$ requires that all its boundary edges
return to $x_*$ and $h_T=m-1$. Suppose this occurs. Write $r$ for the
boundary size of $T$ and $g=g(T)$. Choose a value in $\mathbb Z_g$
different from the split root's. Let $u$ count full vertices over
$x_*$ with that value.

The outside components mapped to $T$ cover it, since no internal
incidence was split. They are $C$-only and have the same $g$.
Their folds sum to $h_T$, so $C$-balance gives exactly $rh_T/g$
boundary incidences at the chosen value. All those ends are full,
and each vertex counted by $u$ uses all $r$ target edges to $T$.
Thus $rh_T/g=ru$, giving $g\mid h_T$.
The same count in a genuine unsplit projection gives $g\mid m$,
excluding $m-1$.

All outside counts are therefore at least $m$, so their unchanged
total makes them all $m$. The single deficit at $x_*$ proves the
claim by \eqref{rig:variation-eq}.
\end{proof}

\subsubsection{One switching construction in both directions}

To obtain the congruence in Lemma~\ref{rig:unique-deficit-criterion},
we take many copies of a reference graph. Each inserted block will
force two consecutive copies of a vertex to have the same image
while contributing equally to every fibre.

\begin{lemma}[Cyclic transfer]\label{rig:cyclic-transfer}
Assume we have a $C$-balanced flexible common cover with a $D$-root.
At that root choose two incidences such that opening them forces
constant full-vertex fibres and both new $D$-leaves to map to the
root image. Then a connected simple flexible common cover with
incidence-good full $C$-split exists, provided the given cover is
simple. If the two incidences join $D$ to $C$ and the given cover
is also $D$-balanced, the result can be made $D$-balanced.
\end{lemma}
\begin{proof}
Choose a connected simple flexible reference $F$ rooted at $C$,
carrying both balances by the preceding lift and
Theorem~\ref{thm:flexible-cover}. Choose $t>d_C$ and take $t$
copies of $F$, indexed by $\mathbb Z_t$. At each $y\in D(F)$
choose two distinct incident edges $yx^+,yx^-$ matching the two
chosen root incidences in type and endpoint colours. The notation
$x^\pm$ is local to $y$. For each pair $(y,i)$ with $i\in\mathbb Z_t$ take a fresh
copy of the given cover, with root $c$ and chosen edges $cw^+,cw^-$.
Make the two switches
\[
\begin{array}{rcl}
(y_i x_i^+,\,c w^+)&\longmapsto&(y_i w^+,\,c x_i^+),\\
(y_{i+1}x_{i+1}^-,\,c w^-)&\longmapsto&
       (y_{i+1} w^-,\,c x_{i+1}^-).
\end{array}
\]
Each row retains its own type. Each chosen reference edge is used
once, as no edge has both ends in $D$. All profiles and bits survive.
The two copies indexed by $i,i+1$ are distinct, and all inserted
blocks are disjoint, so the graph stays simple.

Use the same projection of $F$ to a given member on every copy. In each
inserted block prescribe $c$ to have the image of $y$ and the two
chosen darts to have the images of the corresponding reference darts.
They are distinct even when their types agree. Flexibility extends
this prescription, so the switches give a genuine cover. At a fixed
copy of the reference $C$-root, each replaced incidence inherits
exactly its old target dart. This realizes every full star bijection
at that copy.

Now split this $C$-root. In any partial cover $f$, restriction to each
inserted block with the four new external ends regarded as leaves gives
the prescribed two-edge opening. Even if a switched edge was incident
with the split reference root, its new leaf already serves as the
external end and no original vertex of the block was split.
Thus the block's original vertices contribute a constant fibre vector
and the switch forces $f(y_i)=f(c)=f(y_{i+1})$.
Write $\theta(y)$ for the common image of the $t$ copies of $y$ and
$b$ for the sum of the inserted blocks' folds over the chosen member.
For every target state $x$ of colour $D$ we obtain
\[
        h_x=b+t\,|\{y\in D(F):\theta(y)=x\}|.
\]
Thus the required congruence holds.

The switches touch only edges incident with $D$. Outside components
retain their internal edges and the colours of their boundary ends.
In particular all $C$-only boundaries are unchanged, so $C$-balance
survives by retaining the original coordinates. For switches between
$C$ and $D$ both balances survive. Lemma~\ref{rig:unique-deficit-criterion}
now gives incidence-goodness. Retain the component containing the root.
Any partial cover of its split extends over discarded components by
genuine projections to the same member. Thus the result retains
goodness as well as flexibility and the asserted balance.
\end{proof}

\begin{lemma}[Uniform full stars at both ends]\label{r13-full-unequal-stars}
Under the hypotheses of Section~\ref{sec:rigidity} there exist connected simple
bipartite common covers rooted respectively at $A$ and $B$, retaining
the full ambient profile. Each realizes every compatible full
root-star bijection into every member of $\mathcal J$, and every
partial cover of its full split into any member is incidence-good.
\end{lemma}
\begin{proof}
Use Lemma~\ref{rig:two-star} with both balances installed. Transfer
from $A$ to $B$ along two selected incidences by
Lemma~\ref{rig:cyclic-transfer}. The result retains $A$-balance.

Open any two edges at the resulting $B$-root. In a partial cover of
this opening, remove the root with its two pendant edges and replace
it on each untouched edge by a separate leaf with the root image.
This gives a partial cover of the full split. At least one untouched
edge exists since $d_B\ge3$, so incidence-goodness pins all leaves
to the original root image. Merging them gives a genuine cover with
the same original vertex images as the opening. Thus its full-vertex
fibres are constant and both new $B$-leaves have the required image.
Apply Lemma~\ref{rig:cyclic-transfer} once more from $B$ to $A$.
The two edges in this application may have different types, which
also handles $p=1$.
\end{proof}
\subsection{Hardness from a single nondeterministic large port}\label{sec:wires}
We complete the proof of Theorem~\ref{thm:high}.
First we describe a promise problem
on triples. We then use the rooted covers of Section~\ref{sec:rigidity}
to require the same pair of images in many places. A final step chooses
the three incidences that will represent a triple.

\subsubsection{A direct colouring reduction}\label{sec:gap}

A \emph{rainbow} $3$-colouring gives the three variables of each
triple distinct colours. A Boolean \emph{exact-one} assignment makes
exactly one variable true in each triple. The reduction below will force the same multiset of three
neighbour images at every triple, without fixing the images in advance.
A rainbow colouring realizes any such multiset by substituting its
entries for the colours. Conversely, if the multiset is nonconstant,
some entry occurs exactly once. Marking that entry gives an exact-one
assignment.

\begin{lemma}[Rainbow versus exact-one]\label{lem:gap}
It is $\NP$-hard to distinguish a system of triples admitting a
rainbow $3$-colouring from one admitting no Boolean exact-one
assignment. The incidence graph can be connected, with a designated
variable $z$.
\end{lemma}
\begin{proof}
Start with a nonempty connected instance of \problem{$3$-Colouring}.
The problem remains NP-hard under this restriction~\cite{GJS}. Join the components of any
nonempty instance along a tree, permuting the colours of each new
component so that its joining edge is properly coloured. For each vertex $v$
introduce a triple $(v_0,v_1,v_2)$. For each edge $uv$ add
\[
                  (u_i,v_i,w_{uv,i})\qquad(i\in\mathbb Z_3)
\]
with fresh third variables. Given a proper colouring $c$, colour
$v_i$ by $c(v)+i$ modulo three and use the missing colour on each
fresh variable. Conversely, an exact-one assignment selects exactly
one index at each vertex. Adjacent vertices cannot select the same
index, giving a proper colouring. The incidence graph is connected,
any variable may serve as $z$, and the construction is linear.
\end{proof}

\subsubsection{Repeating one ordered pair}

Let $\mathcal J$ be a finite nonempty family of connected targets
sharing a connected equitable profile of minimum degree at least three.
Each sort carries a bit and all edges join opposite bits.
Orient a type $\rho$ from sort $A$ to sort $B$ so its degrees
satisfy $q\ge p\ge1$ and $q\ge3$. Assume that in at least one member
an $A$-vertex has two distinct $\rho$-neighbours.
Take the connected simple flexible rooted common covers $M_A,M_B$
from Lemma~\ref{r13-full-unequal-stars}. Their full root splits are good
against every member.

\begin{lemma}[Simultaneous edge substitution]
\label{wire:endpoint-wire}
In a simple bipartite full-profile graph take $t\ge1$ distinct
edges $u_iv_i$ of type $\rho$, ordered from $A$ to $B$. Then
one can replace them by a connected wire of size $O(t)$,
preserving full profiles, simplicity and the prescribed bipartition.
For every $J\in\mathcal J$ the following hold.
\begin{enumerate}
\item In any cover of the resulting graph all pairs of vertex images
$(f(u_i),f(v_i))$ agree. Restoring the old edges preserves every
old vertex's typed neighbour multiset under $f$.
\item Any cover before substitution mapping the $t$ edges to the
same individual target edge extends across the substitution.
\end{enumerate}
Both assertions hold simultaneously for disjoint groups of edges,
even when the groups share vertices.
\end{lemma}
\begin{proof}
\emph{Construction.}
For $i\in\mathbb Z_t$ take fresh copies of $M_A,M_B$ with roots
$a_i,b_i$. Reserve corresponding root edges $a_i s_i,b_i r_i$
of type $\rho$. Delete them and add $r_i s_i$ of that type.
On the $A$-side shift just one further $\rho$-edge cyclically,
replacing $a_i c_i$ by $a_{i+1}c_i$ at the same position in every
copy. On the $B$-side similarly shift any one unreserved root edge,
keeping its type. Each root has at least one unshifted edge left.
For the external connections replace
\[
                 u_i v_i \quad\text{by}\quad u_i b_i,\ a_i v_i .
\]
Each root regains its missing $\rho$-incidence. All new edges
respect the bits. Root neighbours were distinct, so shifting one
position creates no parallel edge. The external edges use separate
fresh roots even when old edges share an endpoint.

Some member has at least two states of colour $B$, witnessed by
the two distinct neighbours at $A$. By Lemma~\ref{rig:split-connectivity}
the $B$-split is therefore connected and the selected leaves of
the $A$-split lie in one component.
On each side the shifted position and an unshifted one thus give
a path between successive roots, using another selected position
on the $A$-side since $q\ge3$. The reserved neighbours lie in those
same components, which are joined by $r_i s_i$. Any other split
component is attached by an unshifted edge. Thus the wire itself
is connected, and it links all endpoints of the old group.

\emph{Reading the wire.}
To read a split inside the wire, detach its old root incidences
as distinct leaves and use the images of their current endpoints.
All nonsplit vertices of the block retain their full stars.
Goodness on the $A$-side identifies the images of
$a_i,a_{i+1},r_i$, and on the $B$-side those of $b_i,b_{i+1},s_i$.
Call the common images $x$ and $y$, respectively.
Write $\nn_\rho(x)$ for the multiset of $\rho$-neighbours of $x$
and $[y]$ for one occurrence of $y$. Each $A$-split has one
reserved position leading to $y$. The cyclic shift redistributes
the other positions among the $a_i$. Counting across all $t$ roots
avoids any assumption about which parallel copy was reserved. We get
\[
       t\nn_\rho(x)=\bigl(t\nn_\rho(x)-t[y]\bigr)
                      +\sum_{i\in\mathbb Z_t}[f(v_i)] .
\]
Thus each $v_i$ maps to $y$. The same count gives $f(u_i)=x$.
This proves the first assertion with arbitrary parallel multiplicities.

\emph{Extending a cover.}
If the old edges all map to one edge $e=xy$, use the
same projection in every copy on each side, prescribing the
reserved root edge to map to $e$ by flexibility. The cyclic shifts
respect individual edge images. Give $r_i s_i$ and both replacement
edges image $e$. All star bijections are preserved. Each group
uses a private wire, and the argument at an old vertex preserves
each replaced incidence separately.
\end{proof}

\subsubsection{One round of calibration}

We must handle a cover to any family member without knowing which
source star will map to a star with two distinct neighbours. We therefore include a
reference graph and test triples at every possible position.
Restoring the reference edges will force its image to contain the
entire chosen target.

\begin{lemma}[Simultaneous calibration]
\label{r13-full-family-calibration}
Suppose every $J\in\mathcal J$ has a nondeterministic large port.
The witnessing port may depend on $J$.
Deciding whether a connected simple bipartite full-profile source
covers some member of $\mathcal J$ is NP-complete.
\end{lemma}
\begin{proof}
{Orient every type with a large port}
from its higher-degree side, breaking ties arbitrarily.
For unequal degrees every star on the higher-degree side has
at least two distinct neighbours, since one neighbour can receive at
most $p<q$ edges. For equal degrees, if the port on one side
is deterministic, then every component of the type consists of two
vertices joined by $q$ edges. Hence the choice in ties loses no witness.
Keep the types whose port on the chosen side is nondeterministic
in at least one member. Each retained type admits the wire
above, and every member has a witness among them.

Take a fixed connected simple reference cover $R\Cover J_0$ for
one $J_0\in\mathcal J$, for instance one of the rooted common covers.
Let $X$ be an instance of Lemma~\ref{lem:gap} with connected
incidence graph and distinguished variable $z$.

For each retained type $\rho$ and each reference vertex $v$ of its
first sort, choose one edge $e_*$ of its selected star. For every
three-element subset $T$ of this star containing $e_*$ make a
separate copy of $X$ as follows.
\begin{enumerate}
\item For each constraint take a fresh copy of $M_A$ for this type.
Use three selected root edges for its variable occurrences.
Match the other selected root edges bijectively to the reference
edges at $v$ outside $T$ of this type.
\item Group together all occurrence edges of each variable within
this copy of $X$. Merge the group for $z$ with $e_*$.
Merge each matched edge with its reference edge.
\end{enumerate}
Take the equivalence classes generated by these instructions over
all copies and use one wire per class in a single simultaneous
substitution. Each occurrence group meets at most one reference
edge, and each matched edge belongs to a single match. Hence every
class has one oriented type and contains at most one reference edge.
The construction has linear size for
fixed $\mathcal J$. It preserves connectedness within every initial
block because each replaced edge has a path through its wire.
The variable groups connect the clause blocks by incidence
connectedness, and the group of $z$ attaches each copy to $R$.

\emph{Completeness.} Given a rainbow assignment, fix the reference projection.
In each copy of $X$ biject its colours to the three reference edges
of $T$, sending the colour of $z$ to $e_*$. Each clause uses all
three edges once. Together with the matched positions this prescribes
the full selected star at the image of $v$. Complete the other
ports arbitrarily and use root flexibility. Every group now maps to
a single individual target edge, so Lemma~\ref{wire:endpoint-wire}
gives a cover to $J_0$.

\emph{Soundness.} Given a cover to some $J$, restore all groups at once.
We only use the vertex images on the restored graph.
At every old vertex the typed neighbour multiplicities are correct.
In particular the vertex image of $R$ is nonempty and closed under
taking neighbours, hence all of $J$. Choose $v$ and a retained
type $\rho$ so that the image of $v$ has two distinct $\rho$-neighbours.
Some tested triple $T$ has nonconstant neighbour
images, since the triples cover the star and share $e_*$.
In the corresponding copy of $X$, equality of first endpoints
propagates from $v$ through $z$ and the incidence graph to every
clause root. Equality of second endpoints gives one value per variable.
Cancelling the matched positions leaves precisely the neighbour
multiset of $T$ in every clause. A nonconstant triple has a value
of multiplicity one. Mark exactly that value to obtain an exact-one
assignment. Lemma~\ref{lem:gap} gives hardness, and a cover is a
polynomial certificate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
In the canonical double of $K$ give $(x,i)$ the sort of $x$ refined
by $i\in\{0,1\}$. The reverse of $(a,i)$ is $(\bar a,1-i)$, even
for a semi-edge. The ordered pair of original ports from bit zero
to bit one is the edge type, so directed roles remain distinct.
Choose a connected component of the doubled profile and let
$\mathcal J$ consist of all actual connected components above it.
Every positive profile entry forces the corresponding neighbouring
sort, so these components share that entire profile.
Each projects onto the connected $K$, preserving all port degrees.
In particular, each contains a lift of the star with two
distinct neighbours, possibly at a different bit. Orient the selected
type from the side with larger port multiplicity, choosing
the side of the given nondeterministic port in a tie.
A strictly larger multiplicity forces two different neighbours
by the capacity at the other end.

Apply Lemma~\ref{r13-full-family-calibration} and forget just the
bit refinement on its source. A cover to any member projects to
$K$. Conversely, let $f$ be a typed cover to $K$ and $i(v)$ the
constructed bit of a source vertex $v$. Lift $v$ to $(f(v),i(v))$
and a dart $a$ at $v$ to $(f(a),i(v))$. Adjacent vertices have
opposite bits, so the lift respects reversal even over a semi-edge.
It preserves the ordered port pairs and the prescribed refined
sorts. Connectedness puts its image in one member of $\mathcal J$.
This proves the reduction.
\end{proof}

\subsection{The remaining kernels}\label{sec:residual}
We return to the kernel $K$ of Section~\ref{sec:normal}.
Suppose that neither Theorem~\ref{thm:high} nor
Theorem~\ref{r13-typed-bouquet-transfer} applies.
We call a connected equitable typed target of minimum degree at
least three a \emph{residual kernel} if the following conditions hold.

\begin{enumerate}
\item Every type has multiplicities $(1,1)$, $(2,1)$, $(2,2)$ or $(k,k)$
with $k\ge3$, up to reversal.
\item Large ports are deterministic. A large self-reverse port has at most
one semi-edge at each state.
\end{enumerate}

The preceding arguments show that this is exactly what remains after
the two hardness tests have failed. A type of multiplicities $(2,1)$
is a projection from its \emph{child sort} (unit port) to its
\emph{parent sort} (double port). Each parent has two distinct children
and each child has a unique parent. A large port now forces the opposite
state, although the choice of a particular dart can still matter. Only
a double port can give a choice between different neighbours.
\section[Extending vertex mappings]{When does a vertex mapping extend to a cover?}\label{sec:lifting}

Fix a residual kernel $K$ and a source with the full profile. Suppose
we have chosen the image of every vertex, respecting the sorts.
We ask which conditions are needed to complete the map on darts.
We begin with the information visible at one port.

\paragraph{Relations on states.}
Let $\nn_a(x)$ be the multiset of opposite states at port $a$ of $x$.
Use the binary relations
\begin{align*}
 B_a(x,y)&\iff y\in\nn_a(x),\\
 S_a(y,z)&\iff \exists x\quad\nn_a(x)=\bag{y,z}
                   &&(d_a=2).
\end{align*}

The relation $B_a$ records possible neighbours. The second relation
$S_a$ records which two neighbours can occur together, without specifying
the centre. The following observation is useful when the two neighbours
have the same image.

\begin{lemma}[Reconstructing a double port]\label{star}
For every port with $d_a=2$,
\begin{equation}\label{reconstruct}
 \nn_a(x)=\bag{y,z}\quad\Longleftrightarrow\quad
 B_a(x,y)\ \land\ B_a(x,z)\ \land\ S_a(y,z).
\end{equation}
\end{lemma}
\begin{proof}
Only the reverse implication needs proof. If $y\ne z$, both darts have
been accounted for. If $y=z$, choose $x'$ witnessing $S_a(y,y)$.
The two reversed darts at $y$ exhaust its port $\bar a$, since
$d_{\bar a}\le2$. Thus $x'$ is the only possible opposite state there.
The atom $B_a(x,y)$ forces $x=x'$.
\end{proof}

\subsection{Paths and cycles of a double type}

At a type of multiplicities $(2,1)$ a parent and its two children
determine the required darts. For a type of multiplicities $(2,2)$,
the choice at one vertex can propagate along the entire component.

For each $a=\bar a$ with $d_a=2$, retain only this port on its sort to
obtain $K[a]$. Its components are cycles or paths with a semi-edge at
each end. Loops and digons count as cycles of lengths one and two.
A state with two semi-edges is a one-vertex path. Put
\begin{align*}
 O_a &=\{x:x\text{ is on an odd cycle of } K[a]\},\\
 T_a &=\{x:x\text{ is incident with a semi-edge of }K[a]\}.
\end{align*}

For a $(2,2)$ type split each vertex into its separate port occurrences
$(v,a)$, putting the two darts of $a$ at the same split vertex. Retain
the reversals. In particular $a\ne\bar a$ gives two sides even when both
ports occur at one physical vertex. In source and target the split
components are cycles or paths with terminal semi-edges. A path requires
$a=\bar a$. Let $\sigma$ exchange the two darts at each split target
vertex and let $W=\sigma\alpha$.

Orient a source component of order $L$. In order, let $(v_r,a_r)$ be
its split vertices and $x_r$ the prescribed states of $v_r$,
$0\le r<L$. For a cycle use cyclic indices. For a path set
$x_{-1}=x_0$ and $x_L=x_{L-1}$, since a fixed dart sees its own state.
The local equations are
\begin{equation}\label{local}
 \nn_{a_r}(x_r)=\bag{x_{r-1},x_{r+1}}\qquad(0\le r<L).
\end{equation}

\begin{lemma}[One endpoint suffices]\label{path}
On a path, the prescribed states lift to compatible bijections on its
ports if and only if \eqref{local} holds and $x_0\in T_a$.
The condition can be imposed at either end.
\end{lemma}
\begin{proof}
Necessity follows because a fixed dart must have a fixed image. For
sufficiency choose a fixed incoming dart $f$ at $x_0$ and set $d=\sigma f$.
Use $W^r d$ for the outgoing dart and $\sigma W^r d$ for the incoming one
at position $r$. They are distinct, and $\sigma W=\alpha$ proves
compatibility on every internal edge. At each step the incoming dart
uses one occurrence of $x_{r-1}$ in \eqref{local}. Removing it leaves
$x_{r+1}$, proving the prescribed origins by induction.

In particular the last outgoing dart has its own origin as opposite
state. If it were not fixed, it would be half of a loop. A loop exhausts
both darts of its split vertex and forms a component by itself.
Yet the walk stays in the component containing the fixed dart $f$.
This contradiction proves that the last outgoing dart is fixed.
For $L=1$ the same argument gives two distinct fixed darts at one state.
Reversing the path interchanges the roles of the ends.
\end{proof}

\paragraph{A length check.}
If only the initial state is prescribed, a path of order $L$ can start
there exactly when this state is terminal in a target path of order
$n$ dividing $L$. Starting with a fixed incoming dart forces traversal
towards the other end. A fixed outgoing dart occurs at positions
$n-1,2n-1,3n-1,\ldots$, counting from zero. For $n=1$ the two fixed
darts alternate. When the entire list of states is given, the last
equation of \eqref{local} already enforces this length restriction
once the first endpoint belongs to $T_a$.

\begin{lemma}[Cycle closure]\label{lift}
On a cycle, the states lift if and only if \eqref{local} holds and,
when $L$ is odd, $x_0\in O_{a_0}$. An odd cycle can occur only when
$a_0=\bar a_0$.
\end{lemma}
\begin{proof}
A cycle of order $n$ in the split target gives two $W$-orbits of length
$n$, one per direction. A path of order $n$ gives one orbit of length
$2n$, since traversal reflects at each terminal semi-edge.
Figure~\ref{fig:period} illustrates the case $n=3$.
A lift must return to its initial dart after $L$ steps. This proves
necessity, including the case of a loop.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
  state/.style={circle,draw=edgeindigo,minimum size=7mm,inner sep=1pt,fill=white},
  wire/.style={line width=1.8pt}]
\foreach \y in {.85,-.85}{
  \draw[wire,edgeteal] (0,\y) -- (1.7,\y);
  \draw[wire,edgepurple] (1.7,\y) -- (3.4,\y);
}
\draw[wire,edgemango] (0,.85) -- (0,-.85);
\draw[wire,edgeorange] (3.4,.85) -- (3.4,-.85);
\foreach \i in {0,1,2}{
  \node[state] at (1.7*\i,.85) {$\i$};
  \node[state] at (1.7*\i,-.85) {$\i$};
}
\draw[-{Stealth},edgeindigo,thick] (4.4,0) -- node[above=2pt] {cover} (6.2,0);
\begin{scope}[xshift=8cm]
  \draw[wire,edgemango] (-1.1,0) -- (0,0);
  \draw[wire,edgeteal] (0,0) -- (1.7,0);
  \draw[wire,edgepurple] (1.7,0) -- (3.4,0);
  \draw[wire,edgeorange] (3.4,0) -- (4.5,0);
  \foreach \i in {0,1,2} \node[state] at (1.7*\i,0) {$\i$};
\end{scope}
\end{tikzpicture}
\space
\caption{Reading $C_6$ clockwise from the upper left
gives $0,1,2,2,1,0$. Each vertical edge maps to a terminal semi-edge
of the path, reversing the direction of travel.}
\label{fig:period}
\end{figure}

Choose an initial outgoing dart $d$ at $x_0$ of port $a_0$ with opposite
state $x_1$. As in Lemma~\ref{path}, \eqref{local} propagates the walk
with the prescribed states. Continuing cyclically one step beyond the
last position shows that $W^L d$ has the same port, origin and opposite
state as $d$. If these data determine a unique dart we are done.

Otherwise both darts at the initial split vertex lead to the same split
vertex. If this is a different vertex, their two reverses exhaust it.
The component is a digon, and the prescribed walk alternates its two
vertices, so $L$ is even. If it is the same vertex, its two darts form
a loop or two semi-edges. A loop has period one. Two semi-edges have
period two and the odd-cycle condition excludes an odd $L$ there.
In all cases $W^L d=d$, which closes the lift.
\end{proof}

\subsection{Periods and terminal states}

The preceding tests have a numerical interpretation which will also
be useful for composing solutions. By an operation preserving a relation
we mean a family of operations, one per sort, taking any three tuples of
that relation to another such tuple by coordinatewise application.

\paragraph{An equivalent period condition.}
For a $(2,2)$ port write $\lambda_a(x)$ for the $W$-period of either dart
at $x$. Their periods agree since $\sigma W\sigma=W^{-1}$.
For a family preserving every $B_a,S_a$, preservation of all the $O_a$
is equivalent to the following divisibility condition at every $(2,2)$
port and every triple of states of its sort.
\begin{equation}\label{div}
 \lambda_a(t(x,y,z))\mid
 \lcm\bigl(\lambda_a(x),\lambda_a(y),\lambda_a(z)\bigr).
\end{equation}
Indeed, an odd least common multiple forces an odd output period, giving
preservation of $O_a$. For the converse fix the
input triple and take $L$ equal to the lcm. Each input starts a closed
dart walk of length $L$ with the same initial port. Apply $t$ to their
successive states. Formula~\eqref{reconstruct} gives \eqref{local} on the
output, and $O_a$ is preserved if $L$ is odd. Lemma~\ref{lift} closes
the walk, proving \eqref{div}.

The entire extra condition for arbitrary sources is $t(T_a^3)\subseteq T_a$
for each self-reverse double port. In the same numerical tables,
\[
 T_a(x)\quad\Longleftrightarrow\quad B_a(x,x)\ \land\ \lambda_a(x)>1.
\]
Indeed, a nonfixed self-neighbour dart is half of a loop and a loop
is exactly a period-one state. This identity concerns membership in the
finite tables. No use of negation in a constraint instance is needed.

\paragraph{When the odd-cycle test is redundant.}
In the proof of Lemma~\ref{lift} the only possible failure of closure
after \eqref{local} is an odd cycle sent constantly to a state with
two semi-edges. If $K[a]$ has no such state, preservation of $O_a$
already follows from $B_a,S_a$, by the same lcm argument. If
$K[a]$ has no loop, then $T_a(x)$ is just $B_a(x,x)$.

\subsection{The state problems}\label{sec:states}

Let $\A_0$ have all $B_a,S_a,O_a$, and let $\A_1$ add all $T_a$.
Both have only the sorts $D_i$. Include an empty unary relation on a
fixed sort in each language for explicit rejection.

An instance of $\CSP(\A_b)$ is a finite list of sorted variables and
a conjunction of atoms of these relations on variables of the indicated
sorts. Repetition of variables is allowed. A solution assigns a state
to each variable and satisfies every atom. An empty conjunction is
satisfiable.

Using the notation of Section~\ref{sec:scope} for the four input
classes, we shall prove the following two equivalences.

\begin{lemma}[Two reductions]\label{eq}
For every residual $K$,
\begin{align*}
 \Cov_{\simp}(K)&\pmany\Cov_{\sfm}(K)\pmany\CSP(\A_0),\\
 \Cov_{\le1}(K)&\pmany\Cov_{\rm all}(K)\pmany\CSP(\A_1).
\end{align*}
For fixed $K$ the reductions in both directions have linear output size.
\end{lemma}

\subsection{From graphs to states}\label{sec:forward}

Reject an empty graph or incorrect profile. Introduce a variable at each
vertex of its prescribed sort. Impose $B_a$ on the endpoints of every
edge in port order, using the same variable twice for a semi-edge.
At every port of multiplicity two impose $S_a$ on the two opposite
vertices, with repetitions allowed. For each split $(2,2)$ component
impose $O_a$ at one vertex of an odd cycle, nothing further on an even
cycle, and $T_a$ at one endpoint of a path. Thus $b=0$ uses no $T_a$.

\paragraph{Large ports.}
Recall the perfect semi-matchings of Section~\ref{sec:bouquet}.
For a large self-reverse port of even multiplicity reject any source
semi-edge of that port. In odd multiplicity force every source semi-edge
of the port into a perfect semi-matching. Reject two such semi-edges at one vertex,
delete all vertices incident with them for this test, then require a
perfect matching on the remaining vertices of its sort using ordinary nonloop edges
of that port. This is a polynomial-time test~\cite{Edmonds}.

To see necessity for odd degree, consider a cover. The support
involution splits the states into fixed points and pairs. At a fixed
point the target has exactly one semi-edge, since the other darts come
in loops and there is at most one semi-edge. Its inverse image covers
each vertex of this fibre once and contains every source semi-edge
there. For an interchanged pair take the inverse image of any single
edge joining the pair. The union gives the required semi-matching.
In even degree there is no target semi-edge.

Conversely, fix a state assignment satisfying the atoms. For distinct
reverse ports use separate tail and head copies of each vertex.
Over each pair of corresponding states, support forces a regular
bipartite bundle of degree $k$, even when the states coincide. For
a large self-reverse port, the same holds over two interchanged states.
In either case decompose the bundle into perfect matchings and use
one per individual target edge. At a fixed point of a self-reverse
port the chosen semi-matching, when needed, restricts to that fibre
because no edge leaves it. Map it to the unique semi-edge and remove
it. In both parities the remainder is ordinary and even-regular.
Oriented two-factors supply the loops. The two factorizations are
recalled in Section~\ref{sec:prelim}.

\paragraph{Unit and double ports.}
On a $(1,1)$ type support forces the dart images. In particular a
self-reverse unit port at a fixed state has a semi-edge. On a $(2,1)$
type the two children are distinct and Lemma~\ref{star} enforces precisely
those children. For $(2,2)$ types use Lemmas~\ref{star}--\ref{lift}.
All choices use disjoint ports and agree on the physical vertex states.
Conversely a cover meets every requirement. An explicit contradiction
is represented by the empty unary relation.
This proves the forward reductions.

In particular, once the matching checks have succeeded, every
solution of this instance gives a vertex map which extends to a cover.
There is just one variable per vertex, and the number of atoms is
linear in the size of the input. We still have to prove that arbitrary
conjunctions of these atoms can be realized by graphs.
\section[From constraints back to graphs]{From constraints back to graphs}\label{sec:equivalence}

A variable can occur in arbitrarily many atoms. In a covering instance,
however, the number of available incidences of each type at a vertex is
fixed. We already encountered both difficulties of the reverse reduction
in Section~\ref{sec:logic}. There we represented a colour by a whole
path, and filled the missing incidences without knowing the colour.
For a general kernel we first deal with the missing incidences.

\subsection{Flexible root stars and completion}\label{sec:covertools}
Leighton's theorem gives a finite common cover of two finite connected
graphs with the same universal cover~\cite{Leighton}. See also Neumann's
coloured version~\cite{Neumann}. Here we need one graph with a
distinguished vertex at which we can prescribe the images of
individual darts. We give the construction, using the simple
bipartite covers of Section~\ref{sec:prelim}. In the next two proofs
a bar denotes reversal and $\alpha$ denotes a port.

\begin{theorem}[Flexible rooted common covers]\label{thm:flexible-cover}
Let $\mathcal J$ be a finite nonempty family of connected typed graphs
with the same equitable profile. For each sort $i$ there is a connected
simple bipartite graph $M$ rooted at a vertex $u$ of sort $i$ such
that every port-preserving bijection of $A_M(u)$ to a star of sort
$i$ in any member extends to a cover. One may require $M$ also to
cover any prescribed connected reference graph of this profile.
The property persists under further rooted covers.
\end{theorem}
\begin{proof}
Take a connected simple bipartite cover $R$ of the reference graph,
using any member as reference if none is prescribed. Write $n_j$ for
the size of sort $j$ in $R$, and set
\[
 S_j=\prod_{\alpha\text{ at }j}d_\alpha!,\qquad
 L=\lcm_j(n_jS_j).
\]
Fix $J\in\mathcal J$. For every pair $v\in R$, $x\in J$ of sort $j$
and every compatible star bijection $\sigma$ take $L/(n_jS_j)$
vertices labelled $(v,x,\sigma)$. Give each one a dart labelled
$(a,\sigma(a))$ for every $a\in A_R(v)$. A fixed compatible label
$(a,b)$ of port $\alpha$ occurs $L/(n_jd_\alpha)$ times, since
$S_j/d_\alpha$ bijections send $a$ to $b$. Its reverse
$(\bar a,\bar b)$ has the same multiplicity by incidence balance in
$R$, and is distinct since $R$ is ordinary. Pair the two sets
bijectively. Both projections are covers. Projection to $R$ ensures
simplicity and bipartiteness.

Fix $v_0$ of sort $i$ in $R$. For each choice of $J,x,\sigma$ above
$v_0$ take a copy rooted at such a vertex. Take their fibre product
over $R$, retaining the component through the tuple of roots.
Explicitly, a vertex is a tuple above one reference vertex, and each
reference dart lifts uniquely in every coordinate. Thus all projections
are covers. Use the projection to $R$ to identify the new root star
with $A_R(v_0)$. Any requested star bijection now occurs in one
coordinate, so its projection realizes the request. The same argument
by composition works for any further rooted cover.
\end{proof}

\begin{theorem}[Uniform completion]\label{thm:typed-partial-completion}
For a fixed connected equitable typed target $K$, every typed graph
$Q$ within the port capacities has a linear-size full-profile
completion $C(Q)$ containing $Q$ such that
\[
 C(Q)\Cover K\quad\Longleftrightarrow\quad
 Q\text{ admits a partial cover to }K.
\]
Every partial cover extends to this same completion. Whole ports
already saturated in $Q$ acquire no new incidences. A simple $Q$
has a simple completion. If the ordinary part of $Q$ is simple
and each vertex has at most one semi-edge, the completion has these
properties as well.
\end{theorem}
\begin{proof}
For nonempty $Q$ place a private flexible rooted cover at each vertex,
identifying the vertex with the root. Inject its darts into compatible
root darts, in an arbitrary fixed order. For each dart $a$ of $Q$
denote the chosen dart by $r_a$ and its old reverse by $s_a$. These
two lists are disjoint and have no repetitions, since each block has
one root and is loopless. Replace reversal on them by
\[
            r_a\longleftrightarrow r_{\bar a},
       \qquad s_a\longleftrightarrow s_{\bar a}.
\]
The first list gives a copy of $Q$. This one rule covers ordinary
edges, loops and fixed darts. No star or port count changes.

Given a partial cover with dart map $f$, prescribe $r_a\mapsto f(a)$,
complete to star bijections and extend by flexibility on every block.
The old image of $s_a$ is $\overline{f(a)}$, so both new pairings
respect reversal. The converse is restriction.

Suppose the ordinary part of $Q$ is simple. Every new ordinary edge
joins different blocks. At one root all the chosen edges have distinct
nonroot auxiliary endpoints by simplicity of the private block. Thus no
ordinary loop or parallel pair is created. Each fixed dart of $Q$ yields
one fixed dart at its root and one at its own auxiliary endpoint. This
preserves the bound of one per vertex when it holds, and creates none
when $Q$ is simple.
For empty $Q$ use a fixed connected simple cover of $K$ obtained from
the canonical double. Block sizes depend only on $K$.
\end{proof}

\subsection{Choosing how to represent each state}\label{sec:groups}
The reverse reduction will use the same choice for both problems.
We reserve whole types and partition their ports locally at each
sort into groups of total degree two. Each group consists of one
degree-two port or two degree-one ports. Several groups may occur at
the same sort. The two darts of a group determine how to continue
a traversal through a vertex.

\begin{theorem}[Choice of representations]\label{thm:residual-presentation}
One can reserve every balanced degree-two type, possibly together
with further types, and group their ports as above. Each sort then
uses one of the following representations.
\begin{enumerate}
\item At a sort with groups, choose one primary group.
\item Otherwise, if a large port is present, choose one for copying.
\item At each remaining sort $i$ choose an unreserved type as a
helper $i\to j$, either a cross-sort $(1,1)$ type or a projection
from parent to child. The chosen arrows are acyclic and lead to
sorts of the first two kinds. Each arrow points towards the sort
from which we recover the state at $i$.
\end{enumerate}
\end{theorem}
\begin{proof}
Reserve every balanced degree-two type, giving each of its ports
its own group, including separate incoming and outgoing groups for
a directed self-type. Mark every sort having a group or a large port.
On the sorts draw cross-sort $(1,1)$ types in both directions and
projections from parent to child. Strong components are exactly the
components of the undirected graph of cross-sort $(1,1)$ types,
since every projection doubles the state-set size.

Consider a sink component containing no marked sort. A projection
parent port there would give an outgoing arrow to a larger state set.
Thus all ports there have degree one. Form the connected multigraph
on these sorts with one edge
for each type having two distinct unit ports there, allowing loops.
If it contains a cycle, reserve the cycle and pair its two incident
ports at each visited sort. This works also for a loop or a digon.
Otherwise the multigraph is a tree on $m$ sorts. At least
$3m-2(m-1)=m+2$ ports remain outside the tree, each a self-reverse
unit port or the child port of a projection. Choose two of them and
the unique tree path between their sorts, possibly of length zero.
Reserve the corresponding types and pair the ports along this path,
including the chosen ends. For each chosen projection its parent
port alone forms a group at the parent sort, even if both chosen
projections have the same parent sort.

The choices for distinct sinks cannot reuse a type, as a projection
has only one child sort. Mark every sort newly carrying a group.
Every sort can reach a sink and hence a mark. At each unmarked sort take the first
edge on a shortest path to the marks. It is unreserved since both
ends of any reserved type are marked. Distance strictly decreases,
so the choices are acyclic and no type is chosen in both directions.
\end{proof}

A helper $i\to j$ supplies a surjective map $h:D_j\to D_i$. For a
unit type this is the inverse of the bijection in the arrow direction.
For a projection it is the map from child to parent. A type is a
\emph{nonhelper} if no arrow uses it.

\subsection{Reading a state repeatedly}\label{sec:tags}
Split a vertex using reserved ports into one vertex for each of its
groups. Each split vertex has two darts. On the reserved target darts
let $\tau$ exchange the two darts of each such vertex and put
$V=\tau\alpha$. The next port is determined by the current one. At a
group with one double port, exchange keeps that port, and at a group of
unit ports it interchanges them. In particular $V$ restricts to $W$
on each $(2,2)$ type. Set $M=\operatorname{ord}(V)$, taking $M=1$
when no darts are reserved.

A \emph{tag} specifies a cycle or a path with terminal semi-edges, the
first outgoing port $a$, and the order $\ell$ modulo $M$. Its domain is
the set of possible initial target darts, called phases. Empty domains
are detected by enumeration.

\begin{lemma}[Repeated readings]\label{lem:readings}
The phases of a tag are exactly the darts $d$ of port $a$ satisfying
\[
\begin{array}{ll}
 V^\ell d=d &\text{for a cycle},\\
 \alpha\tau d=\tau d,\quad
 \alpha V^{\ell-1}d=V^{\ell-1}d &\text{for a path}.
\end{array}
\]
The state read at offset $r$ is $e_r(d)=o(V^rd)$, with $r$ taken
modulo $M$. For a nonempty tag, any list of $q$ requested readings
can be placed on one traversal of order $O_K(q+1)$ at distinct
vertices at pairwise distance at least three, also at distance at least
three from the endpoints of a path.
\end{lemma}
\begin{proof}
At position $r$ the outgoing dart has image $V^rd$ and the incoming
one has image $\tau V^rd$. This is forced by the saturated group and
respects all internal reversals since $\tau V^{r+1}d=\alpha V^rd$.
The remaining requirements are exactly the displayed tests. Increasing
the order by a multiple of $M$ preserves the domain. All phases
give the same sequence of sorts and ports because reversal and
exchange act deterministically on ports. The states may differ.

Take a fresh vertex for every position. Place request $j$, of residue
$0\le r_j<M$, at $3jM+r_j$ for $1\le j\le q$. Choose the least order
in the required residue class greater than $3(q+1)M+1$. Consecutive
positions differ by at least $2M+1$, and the unused space at both ends
gives the claimed distances, including across the closing edge.
Even a request for $e_0$ on a path leaves both terminals untouched.
\end{proof}

\paragraph{Copying.}
At a copying sort use an ordinary path on $2q-1$ vertices for $q\ge1$
readings. Number its vertices from zero, using the chosen large port at
each even vertex and its reverse at each odd vertex on the path edges.
Every two steps apply a bijection and its inverse. Any initial state is
possible, all even positions read that state, and each has at least one
free incidence at the chosen port. We justify simultaneous dart choices
below when attaching test edges.

\subsection{Comparing readings}\label{sec:compare}
Use one variable for the phase of each traversal and one for the
initial state of each copying path. A \emph{standard expression} at a
sort is defined recursively as follows.
\begin{itemize}
\item At a sort with groups, use a reading in its primary group.
\item At a copying sort, use the identity on the copying variable.
\item At a sort with helper $i\to j$, apply $h$ to a standard expression
at $j$.
\end{itemize}
Each sort has a surjective standard expression on a fresh variable.
For any group, a cycle of order $M$ starting at a port of that group
allows every dart of the port, so $e_0$ is surjective. Copying is
surjective and so are all helper maps. The same cycle construction
also gives a surjective reading in any secondary group.

We use three kinds of elementary constraints. An \emph{endpoint test}
asks for $B_a$ on two standard expressions at an unreserved nonhelper
type. A \emph{sibling test} at any unreserved projection asks that two
standard child expressions be different children of the same parent.
This includes projections chosen as helpers. A \emph{group equality}
compares a primary and a secondary reading at the same sort.

\begin{lemma}[Equality of representations]\label{compare}
Equality of two standard expressions on the same sort can be imposed
with two elementary constraints and one fresh variable. No path tag
is needed for the fresh variable.
\end{lemma}
\begin{proof}
Let the two expressions take values in $D_i$. If an unreserved
nonhelper type at $i$ gives a bijection, compare both expressions
with the same value at the other end. At the parent of an unreserved
nonhelper projection we can similarly use a common child. At the
child of any unreserved projection we can use a common sibling.
In each case a common witness exists precisely for equal values,
and we represent it by a surjective standard expression on a new
variable. At a sort with at least two groups both given expressions
are primary evaluations. Compare them with a common surjective
evaluation of one secondary group.

If none of these cases applies, the sort has no large port. It has
at most one group, and if it has one it has no outgoing helper.
Otherwise the outgoing helper uses at most two incidences.
Thus at most two incidences have been accounted for. Since the degree
is at least three, there is an incoming helper $j\to i$ of
multiplicities $(1,1)$. Indeed an incoming projection would allow
a sibling test. Compose both expressions with the corresponding
bijection $D_i\to D_j$. We now have standard expressions at $j$,
and equality is preserved and reflected. Repeating this step follows
helper arrows backwards, so we eventually reach one of the preceding
cases.
\end{proof}

It follows that any reading can be equated to a state represented by
a standard expression. A secondary reading is compared directly to
the primary reading by a group equality. A primary reading is itself
standard, so Lemma~\ref{compare} applies.

\subsection{Realizing the atoms}\label{sec:atoms}
Give each state variable its own surjective standard expression.
In every item below use a fresh traversal when one is requested and
equate its designated readings to the corresponding state expressions.
Orders specify tags, so the actual traversals can be lengthened as in
Lemma~\ref{lem:readings}.
\begin{itemize}
\item For $B_a$ on a reserved type, use $e_0,e_1$ of a fresh length-$M$
cycle beginning at $a$, since $o\tau=o$. On an unreserved nonhelper
type use the endpoint test. For a helper $h$ impose $x=h(y)$ by equality
of standard expressions, reversing arguments if necessary.
\item For $S_a$ at a reserved double port use $e_{-1},e_1$ of such a cycle.
They read the opposite states of the two darts since $V^{-1}=\alpha\tau$.
Both orders occur. For an unreserved double port use the sibling test
at a projection, including a helper projection.
\item For $O_a$ take $e_0$ on a cycle of length the largest odd divisor
of $M$. A period divides this length exactly when it is odd.
\item For $T_a$ take $e_0$ on a path of order $M$ beginning at $a$.
The first path condition says $f=\tau d$ is fixed. Then
\[
           V^{M-1}d=V^{-1}d=\alpha\tau d=f,
\]
so the other terminal condition holds automatically. Conversely any
fixed dart $f$ there permits $d=\tau f$. This realizes exactly $T_a$.
\end{itemize}
Empty tags mean rejection. Once the states are given, witnesses for
distinct atoms are independent. Reading the representatives recovers
the same state constraints in the opposite direction.
In particular $T_a$ is the only atom requiring a path tag.

\subsection{Assembling and completing the graph}\label{sec:assembly}
\begin{proof}[Conclusion of the proof of Lemma~\ref{eq}]
Discard unused variables and reject any empty tag or empty atom.
For each remaining variable use one traversal or copying path,
allocating a distinct vertex to every argument position, including
repetitions. For a composed expression attach a fresh path back
along its helper chain. The far end has the represented state.
An occurrence with no helper path represents its state directly.

{Realize} a group equality by identifying its two occurrence vertices.
Their groups use disjoint ports, and neither occurrence is used
again. The identifications form a matching, so even on one traversal
the two groups at the merged vertex remain distinct.
Realize an endpoint test by a single edge. Realize a sibling
test by joining the two arguments to a fresh parent with no helper
path of its own. Call the resulting partial graph $Q$.

The ordinary part of $Q$ is simple. Before the attachments, each
traversal is long enough to be simple and each copying path is simple.
A group identification merges two nonadjacent vertices with disjoint
neighbourhoods. Their neighbours are not occurrences, by the spacing
in Lemma~\ref{lem:readings}. The exposed ends used for other tests are
distinct and used only once. Even on a copying path, two occurrences
are never adjacent. All helper paths use fresh vertices beyond their
starting points, and each sibling centre is new. Thus attaching edges
creates neither loops nor parallel edges. Only path tags introduce
semi-edges, one at each of their two unused, distinct ends.

Every traversal uses only its group at each occurrence. Other
attachments there use unreserved ports. Consecutive helpers have
different types by acyclicity. The exposed end of a helper path
cannot reuse its helper port for an endpoint test, since that
type was omitted. Nor can a sibling test reuse it, since a
projection helper leaves a parent and the sibling arguments are
children. Thus all unit capacities hold, and at a unit type the
endpoint states determine compatible darts. On a projection, a partial
parent has one child or the two different children prescribed by
a sibling test. These give genuine partial dart assignments.

Consider a type with a large port. Since $K$ is residual, the type has
multiplicities $(k,k)$ for some $k\ge3$. The added test edges form a matching on their
occurrences, and a copying path uses at most two other incidences.
For each supporting bundle of parallel edges reserve two distinct
copies to alternate along copying paths and one more for test
edges. This also works for a directed loop bundle, with the two
ports kept distinct. In a one-vertex component of a self-reverse
port, reserve one loop for copying paths, orienting each path consistently. Use any
remaining loop or semi-edge for the matching, orienting its edges
arbitrarily in the loop case. Such a choice exists since $k\ge3$
and there is at most one semi-edge in the component.
Consequently every satisfying assignment supplies a genuine partial
cover of $Q$.

Conversely any partial cover reads off a legal phase on each
traversal, even after identifications, since the two darts of
each individual group remain saturated. Copying paths force common
states, helper paths evaluate the prescribed compositions, and the
three constructions enforce exactly the required tests. Uniform
completion (Theorem~\ref{thm:typed-partial-completion}) therefore
turns $Q$ into an equivalent full instance.
The completion preserves a simple ordinary part and the bound of one
semi-edge per vertex, as proved in Section~\ref{sec:covertools}.
For $b=0$ no path tag was used, so the completed graph is simple.

Use a single isolated vertex of any sort for rejection in the
reverse direction and a fixed simple cover of $K$ for a
constraint-free instance (Section~\ref{sec:covertools}). The
matching tests take polynomial time. All path periods and helper
depths are fixed, and the construction uses a linear number of
occurrences and constant completion overhead per vertex.
The inclusions of the two restricted classes into their respective larger
classes finish the chains of reductions. An input outside its stipulated
class may always be sent to a fixed negative instance.
\end{proof}

\subsection{An alternative using the finite CSP dichotomy}\label{sec:alternate}
There is already a short way to conclude that the two problems of
Lemma~\ref{eq} have effective dichotomies. We include it to distinguish
what follows from a general result on CSPs from what the specific
structure of a covering projection gives us.

Use the disjoint union of the $D_i$ as a single domain. Add the binary
relations $\Delta_i=\{(x,x):x\in D_i\}$ and write a unary relation $U$
as $\{(x,x):x\in U\}$. Denote this binary template by $\mathbb B_b$.
It contains the $B_a,S_a$ with their indicated sorts and the empty
relation for rejection. From a sorted instance, impose $\Delta_i(v,v)$
at each variable of sort $i$ and repeat the argument of a unary atom.
In the reverse direction we may identify equal variables and reject
inconsistent sorts. Unused variables can be discarded.

One can even express $\Delta_i(x,y)$ locally, as in the formalization.
Choose a port $a$ of sort $i$. If $d_{\bar a}\ne2$, require a common
neighbour via $B_a$, since $\bar a$ is deterministic. If $d_{\bar a}=2$, introduce
two fresh variables $z,w$ and impose
$\nn_{\bar a}(z)=\bag{w,x}=\bag{w,y}$ by Lemma~\ref{star}.
Cancelling one occurrence of $w$ forces $x=y$. Conversely, for $x=y$
of sort $i$, any $a$-dart at $x$ supplies $z$ and the other dart
of port $\bar a$ at $z$ supplies $w$.

Adding the diagonals preserves the four-ary polymorphisms.
For any port $a$ of sort $i$, the first projection of
$B_a$ is all of $D_i$. Hence an operation preserving $B_a$ preserves
$D_i$, and therefore $\Delta_i$. Preserving a unary set is equivalent
to preserving its diagonal.

\begin{corollary}[Alternative state test]\label{cor:state-siggers}
For each of the two regimes in Lemma~\ref{eq}, the finite CSP
dichotomy gives polynomial time if $\mathbb B_b$ has an idempotent
polymorphism $s_{\rm Sig}$ satisfying
\[
 s_{\rm Sig}(x,y,x,z)=s_{\rm Sig}(y,x,z,y)
 \qquad\text{for all }x,y,z,
\]
and NP-completeness otherwise.
\end{corollary}
\begin{proof}
A polymorphism preserves every relation coordinatewise. Every
endomorphism of $\mathbb B_b$ preserves the sorts by the $\Delta_i$.
It is an automorphism by the neighbour argument at the beginning of
Section~\ref{sec:hard}, which uses only $B_a,S_a$ and connectedness.
Thus this template is a core. Apply the finite CSP dichotomy of
Bulatov and Zhuk~\cite{Bulatov2017,Zhuk2020} and Lemma~\ref{eq}.
We use the four-ary form of the Siggers condition given by Kearnes,
Markovi\'c and McKenzie~\cite[Theorem~2.2]{KearnesMarkovicMcKenzie2014}.
The original condition of Siggers~\cite{Siggers2010} uses a six-ary
operation. All the tables to be searched are finite.
\end{proof}
\section{A common vertex criterion}\label{sec:criterion}

We now prove a criterion on the vertex classes directly, without using
Corollary~\ref{cor:state-siggers} or the general CSP dichotomy.

Which pairs of states should an algorithm be able to distinguish?
Consider two assignments satisfying the $B_a$-constraints on a tree,
and suppose that they agree at the root. Visit the vertices with parents
before children. At the first vertex where the assignments disagree,
the two different values must be neighbours of the same parent state
at the same port. Only a double port admits such a choice. These are
exactly the pairs on which we will test an operation.
Figure~\ref{fig:first-difference} gives an example using the three
projections of Section~\ref{sec:target}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,
  state/.style={circle,draw=edgeindigo,minimum size=8mm,inner sep=1pt},
  pair/.style={state,fill=edgeindigo,text=white}]
\foreach \k/\bits/\q/\r in {0/100/00/10,1/101/01/11}{
  \begin{scope}[xshift=\k*7.4cm]
    \node[pair] (a) at (0,0) {$10$};
    \node[state,draw=edgemango,fill=edgemango!12,line width=1.3pt,minimum size=10mm]
      (b) at (2.45,0) {$\bits$};
    \node[pair] (c) at (4.9,1.05) {$\q$};
    \node[pair] (d) at (4.9,-1.05) {$\r$};
    \draw[edgeteal,line width=1.8pt] (a) -- node[above=2pt,text=black] {$P$} (b);
    \draw[edgepurple,line width=1.8pt] (b) -- node[above=1pt,sloped,text=black] {$Q$} (c);
    \draw[edgeorange,line width=1.8pt] (b) -- node[below=1pt,sloped,text=black] {$R$} (d);
    \node[above=3pt,text=edgeindigo] at (a.north) {root};
    \node[below=3pt,align=center,text=edgeindigo] at (b.south) {first\\difference};
  \end{scope}
}
\draw[edgeindigo!30] (6.15,1.4) -- (6.15,-1.4);
\end{tikzpicture}
\space
\caption{Two assignments on the same rooted tree.
Both give the root the value $10$. Its child can take either value
$100$ or $101$ since $P(100)=P(101)=10$. Thus $S_P(100,101)$ holds.}
\label{fig:first-difference}
\end{figure}

A family $t=(t_i:D_i^3\to D_i)_i$ is \emph{admissible} for $\A_b$ if
$t_i(x,x,x)=x$ for every state and applying it coordinatewise to any
three tuples of each relation gives a tuple of that relation. We omit the
sort index when it is determined by the arguments. For a unary relation
$U$ preservation means $t(U^3)\subseteq U$.

A pair $\{p,q\}$ is \emph{tested} if $p\ne q$ and $S_a(p,q)$ for some $a$.
It \emph{passes} for $b$ if some admissible family for $\A_b$ satisfies
\begin{equation}\label{row}
             t(q,p,p)=t(p,q,p)=t(p,p,q).
\end{equation}
The order of $p,q$ is immaterial, as proved in Section~\ref{sec:hard}.

\begin{theorem}[Common vertex criterion]\label{main}
Fix a residual kernel $K$. Use $b=0$ for simple sources and for
semi-edge-free sources, and $b=1$ for arbitrary and semi-simple sources.
For each class, typed \HC{K} is in $\mathsf P$ if every
tested pair passes for $b$, and $\NP$-complete otherwise.
\end{theorem}

The witnesses may initially depend on the pair. For each pair we can
search all maps from the sorted third power to $\A_b$ preserving its
relations, fixing the diagonal and satisfying \eqref{row}. This power has
$\sum_i |D_i|^3$ elements. Each relation of the power is obtained
by taking the original relation in all three coordinates at once.
This gives a finite search. Appendix~\ref{app:meta} shows
how to decide in polynomial time whether all pairs pass and, if so,
to find one family witnessing this for all pairs.

\subsection{A failing pair and a common operation}\label{sec:hard}

Fix $b$ and abbreviate $\A_b$ by $\A$. We now work solely with this
sorted structure. An endomorphism is a sort-preserving map of the states
to themselves which preserves all relations.

\paragraph{Removing constants.}
Every endomorphism $h$ of $\A$ is onto. Suppose $h(x)=x'$. At a unit
or large port the unique neighbour of $x'$ is the image of the unique
neighbour of $x$ by preservation of $B_a$. For a double port write
$\nn_a(x)=\bag{y,z}$. By
Lemma~\ref{star},
\[
                \nn_a(x')=\bag{h(y),h(z)}.
\]
Thus the image is closed under every neighbour. Connectedness of $K$
gives surjectivity. Since the structure is finite, $h$ is an automorphism,
including on the unary relations.

It follows that constants can be removed. Add a variable $c_x$ for every
state $x$, and all the true atoms of $\A$ on this copy. Replace every
constant by its variable. A solution on the copy induces an automorphism.
Applying its inverse everywhere restores the constants. The identity
extends any solution with constants.

\paragraph{The restriction to a pair.}
Fix $\nn_a(x)=\bag{p,q}$ with $p\ne q$. For each of three inputs
independently, put $p,q$ in either order after $x$ in \eqref{reconstruct}.
Apply an admissible $t$ to the three triples. The first coordinate stays
$x$, so the other two outputs are again $p,q$ in some order. Thus $t$
closes on $\{p,q\}$ and is self-dual there. In particular \eqref{row}
does not depend on the ordering of the pair.
Here self-duality means that interchanging $p$ and $q$ in all inputs
interchanges them in the output.

Write $p=0,q=1$ on this pair. By idempotence and self-duality the three
values in \eqref{row} determine the entire restriction. The two constant
rows give majority and minority, and the three rows with one $1$ are
the projections. A row with two $1$'s can be permuted to $011$.
The resulting operation $g$ on the pair returns $y$ when $y=z$ and
$1-x$ otherwise. Hence $g(g(x,y,z),y,z)$ is majority. These compositions
and all argument permutations preserve admissibility.
Majority returns the repeated value, and minority is addition modulo two.

\begin{proposition}[A failing pair]\label{prop:fail}
If some pair fails, $\CSP(\A)$ is $\NP$-complete.
\end{proposition}
\begin{proof}
Form the sorted third power of $\A$, with one variable for each triple of
states of the same sort. Impose all its true atoms and pin every diagonal
triple to its common entry. Solutions are precisely the admissible families.
If a pair fails, the possible values of the three variables in \eqref{row}
are exactly $100,010,001$. The classification of rows above excludes all other rows
and the projections realize these three. Thus the formula defines Boolean
exact-one on this pair.
Each use of this formula has fresh auxiliary variables. Only the three
distinguished entries are shared with other uses.

For each vertex of a graph make one exact-one triple. For every edge and
each of the three positions impose exact-one on the two corresponding
entries and a fresh third variable. A vertex chooses the position of its
unique $1$. An edge rules out a common choice, and every proper colouring
extends by filling the third entries. This reduces
\problem{$3$-Colouring}~\cite{GJS} to our problem after removing constants.
The power has fixed size, and a state assignment can be verified in
polynomial time.
\end{proof}

\paragraph{Unary facts in the power.}
For each unary set $U$ of the chosen language, impose $U$ at the variable
indexed by $(x,y,z)$ exactly when all three entries belong to $U$.
Likewise impose $U(c_x)$ in the pinning copy for every $x\in U$.
For $b=1$ both steps include $T_a$. They do not impose any condition
on a mixed triple with only one or two terminal entries through this
particular predicate. The projections remain available in either case.

\begin{lemma}[One family for all pairs]\label{lem:common}
All tested pairs pass if and only if a single admissible family acts
as majority or minority on each tested pair. The choice of operation
on a pair may depend on the pair.
\end{lemma}
\begin{proof}
The reverse implication follows immediately from \eqref{row}.
For the forward implication, start with a projection. If $t$ already
works on some pairs and $g$ witnesses one more, use
\[
           t\bigl(g(x,y,z),g(y,z,x),g(z,x,y)\bigr).
\]
On the new pair the inner values coincide by \eqref{row}, idempotence
and self-duality. On each previous pair they remain in that pair, and
the outer operation is invariant under cyclic shifts. This proves the
claim by iteration, including the case of no tested pairs.
\end{proof}

\subsection{The polynomial branch}\label{alg}
Assume all tested pairs pass and fix $t$ from Lemma~\ref{lem:common}.
We give the algorithm in full. It uses small projections and pairs of
witnesses, as in the methods of Dalmau~\cite{Dal} and Idziak et
al.~\cite{IMM}. The feature to address here is that moving along a
tree edge may involve two choices in \emph{either} direction.

\paragraph{The initial tree.}
For each atom $S_a(y,z)$ adjoin one fresh $x$ with $B_a(x,y),B_a(x,z)$
and keep the atom itself. Such a witness always exists when $S_a$ holds.
Now every binary constraint has both variables in a single connected
component of the graph of $B$-constraints. Solve these components separately.
Let $n$ be the number of variables in a component after adding these
witnesses. Within one component root a spanning tree of $B$-constraints, number the
variables with parents first, and try every state at the root. Start a trial
with the root fixed and the tree constraints imposed. Add the remaining
constraints, including unary ones, one at a time. Each solution set is closed under $t$.
An isolated variable constitutes a one-vertex tree. Loops and further
constraints between the same two variables are handled among the
remaining atoms. With no variables we accept the empty conjunction.

\paragraph{The pair graph.}
Take all pairs $(x,y)$ of states of a common sort and draw an undirected
edge to $(x',y')$ whenever $B_a(x,x')$ and $B_a(y,y')$ for some port $a$.
Here $B_{\bar a}=B_a^{-1}$. Let $\delta$ be distance to the diagonal,
possibly infinite. Let $D$ be the maximum finite distance, increased to
one if necessary, and put $L=2^D$.

Two solutions $u,v$ in the same trial satisfy both of the following properties.
\begin{enumerate}
\item Every $(u_i,v_i)$ has finite distance, by following the tree to the
common root value.
\item At the first difference their two values form a tested pair. Indeed,
they are distinct neighbours of the same parent state through the same
port. Only a double port can have distinct neighbours.
\end{enumerate}

\paragraph{Operations for changing one coordinate.}
The following operations, formed by composing $t$, preserve every relation.
\begin{align*}
 e(u,v,w,z)&=t(v,w,t(u,z,z)),&
 q(x,y,z)&=t(x,t(x,y,z),t(x,y,z)).
\end{align*}
On a majority pair they give $\operatorname{maj}(v,w,z)$ and
$\operatorname{maj}(x,y,z)$. On a minority pair they give $u\oplus v\oplus w$
and $x$. Consequently, for $\beta=x$ or a tested pair $\{\beta,x\}$,
\begin{equation}\label{repair}
          e(\beta,\beta,x,x)=q(x,\beta,x)=q(x,x,\beta)=x .
\end{equation}

Start with $h_0=t$ and $s_0(x,z)=z$. For two blocks $U,V$ of size $2^r$ set
\begin{align*}
 h_{r+1}(x,y,z)&=e(h_r(x,y,y),h_r(x,y,z),x,x),\\
 s_{r+1}(x,U,V)&=q(x,s_r(x,U),s_r(x,V)).
\end{align*}
For $\delta(x,y)\le r$ we claim
\begin{equation}\label{distance}
 h_r(x,y,y)=x,\qquad s_r(x,z_1,\dots,z_{2^r})=x
\end{equation}
when all $z_i$ equal $x$ except possibly one equal to $y$.
The base case and all diagonal pairs follow by idempotence. For the
step from $r$ to $r+1$, take a nondiagonal pair at distance at most
$r+1$ and an edge labelled $a$ towards
the diagonal from $(x,y)$ to $(x',y')$ with $\delta(x',y')\le r$.
In the case of $h$ use the triple $(x,y,y)$. For $s$ take the block
containing the exceptional entry. In either case let $\beta$ be the value
of the term at level $r$. Then the corresponding value on
the primed arguments is $x'$. Since every term preserves $B_a$,
\[
                     B_a(\beta,x')\quad\text{and}\quad B_a(x,x').
\]
Thus $\beta=x$ or $\beta,x$ are distinct neighbours at the reverse port of $x'$.
They then form a tested pair. Equation~\eqref{repair} proves the induction
for $h$ and for $s$, since at least one of the two blocks is constant.
This establishes \eqref{distance} without assuming that either
$a$ or $\bar a$ is deterministic.

Write $h=h_D$ and $s=s_D$. The formulas on the two kinds of pairs also
give $h(a,a,b)=b$ on a minority pair and $s(a,b,\ldots,b)=b$ on a
majority pair, by immediate induction.

\paragraph{Representing the solution set.}
For a current solution set $R$ keep a subset $F\subseteq R$ witnessing
every tuple on every projection to at most $L$ coordinates, including
the empty projection. Also keep a witness pair for each possible
\emph{fork} $(i,a,b)$, that is, two tuples agreeing before $i$ and
taking distinct values $a,b$ at $i$. The size is polynomial for fixed $K$.

\begin{lemma}[Generation by witnesses]\label{lem:generate}
Let $R$ be closed under $t$ and have the finite-distance and
first-difference properties above. Any witness set $F$ as just described
generates $R$ under coordinatewise application of $t$.
\end{lemma}
\begin{proof}
For empty $R$ this is immediate. Otherwise
fix $v\in R$ and suppose a generated tuple $u$ agrees with $v$ before $i$.
A witness for the empty projection starts the induction. If $u_i=v_i$
there is nothing to change. If $a=u_i\ne v_i=b$, these
values form a tested pair. In the minority case take fork witnesses
$w,w'$ from $F$ with $w_i=a,w'_i=b$. Then $h(u,w,w')$ retains the prefix by \eqref{distance}
and has value $b$ at $i$.

In the majority case keep $u$ fixed. For every subset $J$ of the preceding
coordinates we construct a generated tuple agreeing with $v$ on
$J\cup\{i\}$. If $|J|<L$ use a projection witness. Otherwise choose
$L$ distinct $j_k\in J$. By induction on $|J|$ obtain $w_k$ agreeing
on $(J\setminus\{j_k\})\cup\{i\}$. Then $s(u,w_1,\ldots,w_L)$ takes
value $b$ at $i$. At each position of $J$ at most one $w_k$ differs
from $u$, and \eqref{distance} applies. Taking the entire prefix proves
the generation claim.
\end{proof}

The induction over subsets proves generation only. The algorithm never
enumerates all those subsets or forms the full closure of $F$ on the
$n$ variables. It works with the bounded projections described next.

\paragraph{Constructing and updating the witnesses.}
For the initial tree use bottom-up dynamic programming, trying each
assignment on each small projection. To find a fork use ordered pairs
of states, requiring equality before $i$ and the specified pair at $i$.
Check each tree edge in both coordinates. Backtracking supplies full
witnesses. The root value is fixed in both copies.

Given $F$, projection to any bounded set of coordinates is now possible
in polynomial time. Project $F$ and close the resulting constant-size
table under $t$. Record a full witness for each new entry by applying
$t$ to its three witnesses. The generation claim proves completeness.

\paragraph{Adding a constraint.}
When adding a constraint on positions $U$, $|U|\le2$, query each
small projection together with $U$, filter and project back. For forks,
order two copies consecutively and consider
\[
        \mathcal P_j=\{(u,v)\in R^2:u_k=v_k\text{ for } k<j\},
                     \qquad 1\le j\le n+1.
\]
These relations are closed under $t$ and have the same finite-distance
and first-difference properties in the concatenated order. A first-copy
fork with witnesses $u,v$ in $R$ is witnessed by $(u,u),(v,v)$.
A second-copy fork is possible only at $i\ge j$, where it is witnessed
by $(u,u),(u,v)$ from a fork at $i$ in $R$. Conversely every such fork
projects to the indicated fork of $R$.

The small projections of $\mathcal P_1$ are products, witnessed by
concatenating tuples from $F$. Given witnesses for $\mathcal P_j$,
query small projections together with both copies of $j$, retain equality
there and project back to obtain those of $\mathcal P_{j+1}$. The fork witnesses
just described complete the representation. Querying $\mathcal P_j$ on both
copies of $U\cup\{j\}$ gives exactly the new forks at $j$ after requiring
the constraint on both copies and distinct values at $j$. Every query
uses at most $\max(L+2,6)$ coordinates. This is polynomial for fixed $K$,
and the empty projection detects failure of a trial. We accept if
each component has a successful trial. This is equivalent to satisfying
the original instance, since all added witnesses can be chosen
independently when their sibling atoms hold.

\paragraph{Size and running time.}
Let $q_0=\max_i|D_i|$. The representation needs at most
\[
  \sum_{j=0}^{\min(n,L)}\binom{n}{j}q_0^j+2nq_0(q_0-1)
\]
full tuples. On two copies use the same bound with $2n$. Each update
computes $O_K(n)$ such representations, each by $O_K(n^L+1)$ queries
on boundedly many coordinates. Each query scans a polynomial-size
representation, then closes a table of bounded size while retaining
full witnesses. There are at most $q_0$ root trials per component.
The exponent depends on $K$, and the construction of the representations
never needs to iterate over all solutions.

This reasoning also explains why the added terminal predicates cost no
new algorithmic step. They have one argument, require no new edge of the
initial tree, and the same projection update handles them. Closure of
solutions under $t$ is exactly where their preservation is used.

\begin{proof}[Proof of Theorem~\ref{main}]
If all pairs pass, Lemma~\ref{lem:common} supplies $t$ and the algorithm
above decides the state problem in polynomial time. Otherwise
Proposition~\ref{prop:fail} gives hardness. Lemma~\ref{eq} transfers
the conclusions to the stated source classes. Membership in $\NP$
follows by checking a cover.
\end{proof}
\section{When do semi-edges matter?}\label{sec:general}

We can now give the two tests on an uncoloured connected target. The
first steps are common to both, including the two tests for hardness
on simple graphs.
\begin{proof}[Proof of Theorem~\ref{thm:classification}]

Apply Lemma~\ref{lem:normal} of Section~\ref{sec:normal}. If the
branching kernel is unnecessary the algorithm there works for all four
classes. Otherwise, test first for a nondeterministic large port.
Theorem~\ref{thm:high} gives hardness on simple sources in this case.
If every large port is deterministic, then every unequal type has
multiplicities $(2,1)$ up to reversal. Indeed, $q>p$ with $q\ge3$
would force a star of size $q$ into a single opposite port of capacity
$p$. A large self-reverse port now acts by an involution. If some fixed
state has at least two semi-edges of this port,
Theorem~\ref{r13-typed-bouquet-transfer} gives hardness on simple sources.
The remaining kernel is residual, so apply Theorem~\ref{main}.

In the forward direction, suppression may destroy
simplicity, but a suppressed fixed dart requires an original semi-edge.
Thus the semi-edge-free algorithm covers simple inputs, and the general
algorithm covers semi-simple inputs.

In the reverse direction, expansion of a simple kernel source subdivides
ordinary edges and restores trees. For a semi-simple input each
kernel semi-edge expands to a private path with a terminal semi-edge,
possibly the original semi-edge itself. Distinct added paths have fresh
internal vertices and start at distinct roots. If expansion detects an
impossible port, use a simple complete graph of excessive degree for
rejection. The output guarantees of Lemma~\ref{eq} therefore survive
normalization. All hard branches have reductions from NP-hard problems,
and verification of a cover is polynomial.
\end{proof}

\begin{remark}
Both dichotomies are effective. Given $H$, we can carry out
both tests using the finite search of Section~\ref{sec:criterion}
in the residual case.
Appendix~\ref{app:meta} shows how to determine both outcomes
in time polynomial in the size of $H$.
\end{remark}

\paragraph{Comparing the outcomes.}
Let $\mathcal R_0$ contain the admissible families for $\A_0$ satisfying
\eqref{row} on all tested pairs simultaneously. Let
\[
  \mathcal R_1=\{t\in\mathcal R_0:
             t(T_a^3)\subseteq T_a\text{ for every self-reverse double port }a\}.
\]
The three possible outcomes in the residual case are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Simple or semi-edge-free & Arbitrary or semi-simple\\
\midrule
$\mathcal R_0=\varnothing$ & NP-complete & NP-complete\\
$\mathcal R_0\ne\varnothing,\ \mathcal R_1=\varnothing$ & polynomial & NP-complete\\
$\mathcal R_1\ne\varnothing$ & polynomial & polynomial\\
\bottomrule

\end{tabular}
\end{center}

The two tests answer a further meta-question. Given a connected
target $H$, can we decide whether allowing semi-edges in the input
changes the outcome of the classification? The outcomes differ exactly
when the preliminary reductions leave a residual kernel with
$\mathcal R_0\ne\varnothing$ and $\mathcal R_1=\varnothing$ (the middle row).
This compares branches of the tests without assuming $\mathrm P\ne\mathrm{NP}$.
By Theorem~\ref{thm:meta} we can recognize the middle row
in polynomial time given $H$.
In the middle row the offending port may depend on $t$. A single
witness for the first test that fails the second does not establish
the middle row.

\subsection{Which terminal tests can make a difference?}\label{sec:terminal}
Fix $a=\bar a$ with $d_a=2$. At any state with a self-neighbour there
is a loop or at least one semi-edge. Hence for $t\in\mathcal R_0$ and
$x,y,z\in T_a$, the only possible failure of the $T_a$ test is that
$t(x,y,z)$ lies on a loop of $K[a]$. Indeed $B_a(t(x,y,z),t(x,y,z))$
holds by preservation of $B_a$.

Let $C$ be the component of the diagonal in the graph on sorted triples
with edges given by the coordinatewise $B_a$ relations for \emph{all}
ports, ignoring orientation. The diagonal is connected by connectedness
of $K$. Every distinguished triple in \eqref{row} lies in $C$, being
adjacent to a diagonal triple of a common neighbour. No coordinatewise
$S_a$ edge crosses components. Its two endpoints have a common
coordinatewise $B_a$ witness obtained by choosing the three centres
separately. Thus we may always use the first projection outside $C$,
keeping the given operation on $C$. This preserves idempotence,
all binary relations, the unary relations already respected, and
all row equalities.

\begin{corollary}[Testing terminal representatives]\label{obstruct}
For each self-reverse double port with a loop, select one terminal
state from each path component of $K[a]$. To test whether
$\mathcal R_1$ is nonempty it suffices to find $t\in\mathcal R_0$
preserving terminal membership on the ordered triples of these
representatives in $C$ that use at least two different components.
In particular, different outcomes require a loop and at least two
distinct path components at the same port of the normalized kernel.
\end{corollary}
\begin{proof}
For any three specified path components their Cartesian product is
connected under simultaneous $B_a$ steps. From three chosen terminal
representatives one can reach any prescribed triple by ordinary paths
within the three components, padding the shorter walks at the start
by self-steps at their terminals. Thus the product lies wholly inside
or wholly outside $C$.

If a triple of terminals in the product maps to a loop under $t$, the
entire product maps to the very same loop state. This follows by
connectedness and preservation of $B_a$, since the loop exhausts both
darts there. With three equal components this contradicts idempotence
on a diagonal terminal. Otherwise a product inside $C$ is checked at
its representative triple. Outside $C$ use the first projection as above.
These arguments prove sufficiency. Necessity follows by restriction.
\end{proof}

Projecting a walk to the diagonal onto two positions shows a further
necessary condition. Some two different path components of this port
must have representatives at finite distance from the diagonal in
the pair graph of Section~\ref{alg}. All these obstructions refer to
the kernel, where suppression can create loops. They are necessary
conditions only.

\subsection{Revisiting the four states of the example}\label{sec:example}

Consider $H_0$ of Section~\ref{sec:target}. The kernel is residual.
At the double port $s$ in Figure~\ref{fig:ports} we obtain
\[
       B_s=S_s=\{(x,x):x\in X\},\qquad
       O_s=\{00\},\qquad T_s=\{01,10,11\}.
\]
Thus both binary relations treat the four states in the same way.
The two unary conditions distinguish one from the other three.
The last two rows of Figure~\ref{fig:s-components} give $O_s$
and $T_s$, respectively.

\begin{proposition}\label{prop:four-states}
For the kernel of $H_0$ there are twelve tested pairs. All twelve
pass for $\A_0$, and none passes for $\A_1$.
\end{proposition}
\begin{proof}
Each of $P,Q,R$ gives four sibling pairs on $Y$. They flip different
bits, so all twelve are distinct. At $s$ the two opposite states
coincide, and $h$ has multiplicity one.

\paragraph{A witness without terminal constraints.}
Coordinatewise ternary addition preserves all the binary relations,
since the three projections and the shear are linear and the respective
sibling maps on $Y$ flip the omitted bit. It preserves $O_s$ and acts
as minority on each tested pair. However, the three allowed terminal states have sum
\[
                         01+10+11=00.
\]
Thus this particular witness fails the terminal test.

\paragraph{Excluding all other witnesses.}
Let $t$ be admissible for $\A_0$. Write the
two output bits of $t_X$ on three pairs as $f(A,B),g(A,B)$ for columns
$A,B\in\mathbb F_2^3$. Applying $P,Q,R$ to the same triple of elements
of $Y$ with columns $A,B,C$ gives
\[
   f(A,B)=f(A,C),\qquad g(A,C)=g(B,C),\qquad g(A,B)=f(B,C).
\]
The first two equalities remove the unused arguments and the third
identifies the resulting functions. Thus a single Boolean function $u$
is applied to each column on both sorts. Commuting with the shear gives
$u(A+B)=u(A)+u(B)$. Idempotence leaves just the three projections and
ternary addition. Indeed an additive Boolean map on three bits is a
linear form and its coefficients must have odd sum. No projection satisfies \eqref{row} on a tested pair.

Consequently any family witnessing even one tested pair for
$\A_1$ would have to act by ternary addition on $X$. This would violate
$T_s$, proving the proposition.
\end{proof}

This gives a second proof of the two complexity conclusions for $H_0$
by Theorem~\ref{thm:classification} and its proof. The direct reduction
in Section~\ref{sec:target} also gives connected inputs. In both
arguments the extra condition is just the exclusion of $00$ on a
path with terminal semi-edges.
\section[Consequences and questions]{Further consequences and open problems}\label{sec:consequences}

\subsection{Replacing the last loop}\label{sec:last-loop}

The $\NP$-hardness proof for \HC{H_0} hinges on a single loop.
In the reduction from \mbox{\problem{$3$-Colouring}} in Section~\ref{sec:logic},
an $s$-path with terminal semi-edges forces $x\ne00$ because a semi-edge
cannot cover the loop at $00$.

Now replace that loop by two semi-edges, as in Figure~\ref{fig:two},
and call the resulting graph $H_0^+$. This change preserves the degree
partition and the profiles of all six classes. Yet the same $s$-path
now admits all four states. The only non-affine constraint disappears,
and \HC{H_0^+} is solvable in polynomial time even on arbitrary inputs.
\begin{proposition}\label{prop:stronger}
The two targets satisfy
\[
  H_0^+\stronger H_0,\qquad
  H_0\not\stronger H_0^+,\qquad
  H_0^+\mathbin{\nrightarrow_{\mathrm{cov}}}H_0 .
\]
Moreover, \HC{H_0^+} is in $\PP$ on arbitrary inputs.
\end{proposition}
\begin{proof}
In any simple cover of $H_0^+$ the two semi-edges at $00$ lift to
two edge-disjoint perfect matchings on the fibre. Their union consists
of even cycles. Orient each cycle to cover the loop at $00$ and
keep the other images. This proves inclusion.

To see strictness, take six copies of the part of $H_0$ consisting
of the edges between distinct vertices, keeping all vertices.
On the six copies of $00$ add two disjoint triangles. On the copies
of each other pair add a six-cycle. On the copies of each of
$Z_{00},Z_{01}$ add a perfect matching. The resulting graph is
simple and connected, since every layer is connected and a six-cycle
joins all layers. The projection covers $H_0$, using the triangles
over its loop and alternating the two semi-edges on each six-cycle.
In a cover of $H_0^+$ each triangle would consist of $s$-edges
since its vertices all have degree nine. All four $s$-states now
require alternation. This is impossible on a triangle.

A cover $H_0^+\Cover H_0$ would be bijective on vertices by
surjectivity and equal order, hence bijective on darts by the local
bijections. It would preserve the number of fixed darts, whereas
the two graphs have ten and eight, respectively.

Finally, for $H_0^+$ reject odd $s$-cycles. Every other $s$-component,
including a path with terminal semi-edges, permits all four common
states. The remaining conditions, including the test for an $h$-semi-edge,
are exactly the affine equations of Section~\ref{sec:easy}.
\end{proof}

The inclusion $\mathcal S(H_0^+)\subsetneq\mathcal S(H_0)$ concerns
only simple test graphs. The condition $x\ne00$ in the reduction is
imposed by terminal semi-edges of the source. These sources lie outside
both test classes. Moreover, $H_0^+$ itself has semi-edges. The pair
therefore lies outside the hypothesis on the first argument
in~\cite[Conjecture~2]{KN}.

\subsection{How much do simple covers determine?}\label{sec:open-stronger}

For two connected graphs without semi-edges we obtain
\[
     \mathcal S(A)=\mathcal S(B)\quad\Longleftrightarrow\quad A\cong B.
\]
Indeed, Theorem~\ref{thm:simple} supplies covers in both directions.
Their folds multiply to one. The same conclusion fails in the presence
of semi-edges. The simple connected covers of a vertex with one
semi-edge and of $K_2$ are the same, all isomorphic to $K_2$.

Filipi, Kratochv\'{\i}l and Nedela~\cite[Problems~26--28]{FKN2026}
ask which graphs are stronger than $K_4$, whether the stronger
relation is decidable for two connected graphs, and whether the
smallest separating simple cover has a computable size bound.
For semi-edge-free $A$, Theorem~\ref{thm:simple} answers all three
questions. In particular, $A\stronger K_4$ holds exactly when $A$
covers $K_4$. Such an $A$ must itself be simple, since neither a
loop nor parallel edges can occur over a simple graph. For simple $A$
this asks for four colours such that each closed neighbourhood
contains each colour exactly once, the partition into four
1-perfect codes observed in~\cite{FKN2026}.
Appendix~\ref{app:consequences} gives the complexity
and witness bounds, and extends the construction to vertex and edge
lists.

The remaining question concerns connected $A$ with semi-edges.
Is there a computable bound, in the sizes of $A$ and $B$, on the order
of a smallest $(A,B)$-snark whenever one exists? A bound would decide
the relation by finite search. Conversely, given a decision procedure,
one could list all pairs of bounded size, discard those with
$A\stronger B$, and search for a witness for each remaining pair.
This would give such a bound. Proposition~\ref{prop:stronger}
illustrates why testing $A\Cover B$ alone cannot answer the question.

\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begingroup\small
\renewcommand{\markboth}[2]{}
\renewcommand{\refname}{References}

\endgroup

\clearpage
\appendix
\section[The binary CSP on phases]{A rectangular binary CSP on phases}\label{app:phases}

In Section~\ref{sec:states} a variable records the image of a single
vertex. Here a variable can record the phase of a path or cycle.
The phase determines the images of all its vertices. For a fixed residual
kernel $K$, the resulting binary CSP is polynomially equivalent to
typed \HC{K} on arbitrary inputs (Theorem~\ref{thm:unified-reflection-equivalence}).

Each nonempty basic relation has the form $f(u)=g(v)$ and is
therefore rectangular. If the nonconstant maps used on each tagged
domain induce the same partition of that domain, we can solve the CSP
in linear time (Proposition~\ref{prop:kernels}).
Appendix~\ref{sec:odd-two-successors} shows how eliminating a phase
variable shared by two such constraints can yield a nonrectangular relation.

\subsection{The domain and relations}

We use the groups and helpers of Theorem~\ref{thm:residual-presentation}.
A binary CSP instance is a conjunction of named binary relation
atoms, allowing repeated arguments. All variables range over one
finite set, the disjoint union of the following tagged domains.
A copying domain has its sort as tag. A traversal domain has tag
$(\text{shape},a,L\bmod M)$ and consists of the phases of
Lemma~\ref{lem:readings}. Omit empty domains.
There is always a tag. Indeed, every sort reaches a copying sort
or a group, and each group admits a cycle of length $M$ starting
at any of its ports.

Use the standard expressions of Section~\ref{sec:compare}. On
a traversal with a prescribed tag we may read the vertex state at
any offset $0\le r<M$ by the map $e_r$. On a copying domain use the
identity, and for a helper compose with its map to the preceding sort.
For the three elementary tests (group equality, endpoint support
and siblings) let $R$ be the relation tested on states. Group
equality uses one primary and one secondary reading.

For every allowed choice of expressions $\eta,\theta$ include the
named binary relation
\[
 R_{\eta,\theta}=\{(u,v)\in A\times B:
                       R(\eta(u),\theta(v))\},
\]
where $A,B$ are their tagged domains. Keep the test, the tags and
the constructions of both expressions in the name, even if some
tables coincide. Add one empty binary relation for rejection.
This defines $\Gamma_{\mathrm{ref}}$.

For a helper projection the parent expression already uses one
child. The sibling test specifies the other. Omitting the endpoint
test for the helper prevents the reverse reduction from needing
another incidence of that port.

\begin{corollary}[Rectangular relations]\label{cor:rectangular-language}
Every nonempty basic relation has the form
\[
 \{(u,v)\in A\times B:f(u)=g(v)\},
 \qquad f:A\to D_i,\quad g:B\to D_i
\]
for a single state sort $D_i$ depending on the relation. In
particular all basic relations are binary and rectangular.
\end{corollary}
\begin{proof}
Each test is the graph of a map in some argument order, including
the identity for a group equality and the involution exchanging
siblings. Compose this map with the evaluation on its input side.
The resulting equality implies that any three corners of a
rectangle in the relation force its fourth corner. The empty
relation satisfies this implication vacuously.
\end{proof}

\subsection{The two reductions}

\begin{theorem}[Binary CSP equivalence]\label{thm:unified-reflection-equivalence}
For every residual kernel $K$,
\[
 \Cov_{\rm all}(K)\pmany\CSP(\Gamma_{\mathrm{ref}}).
\]
Both reductions have linear output size for fixed $K$.
\end{theorem}
\begin{proof}
\emph{From covers to constraints.}

Check the profile and test the large ports as in
Section~\ref{sec:forward}. Represent rejection by one empty atom. Split
each group off at every source vertex where it occurs. The resulting
cycles and paths of reserved types are the traversals, with the
original vertices still recorded for their evaluations.

Introduce one variable per traversal and one per copying vertex.
Reject an empty traversal domain. Equate the different group
evaluations at each vertex with its primary evaluation. Obtain the
standard expression for every remaining vertex by following its
helper, choosing either child at a projection. Impose the endpoint
test on each unreserved nonhelper edge, using repeated arguments
for loops and semi-edges. At each unreserved projection parent
impose the sibling test on its two children.

A cover satisfies all these constraints. Conversely, a satisfying
assignment respects the intended tags of all variables occurring
in atoms. Give each unused variable any value of its intended
nonempty domain. At a helper the expression itself enforces the
endpoint equation. For each unreserved projection the sibling test
ensures that both children lie over the same parent and are distinct.
The parent is fixed by the expression or by the endpoint tests.
Thus each such projection star is bijective. The group equalities
make all traversal maps agree on the physical vertex states. Their
darts belong to disjoint whole ports. Together with the dart
assignments at the remaining ports, these maps give a cover.

\emph{From arbitrary constraints to covers.}
Discard unused variables. Reject if an atom has an empty relation
or if two occurrences of a variable require different tags.

Each remaining variable and its tag can be realized exactly as in
Section~\ref{sec:tags}. The spacing in Lemma~\ref{lem:readings}
provides one fresh occurrence for every argument, including repeated
uses in the same test. Attach helper paths, identify the two
occurrences of a group equality and implement the endpoint and
sibling tests as in Section~\ref{sec:assembly}. The proof there applies
to arbitrary conjunctions of these elementary tests. In particular
the groups remain saturated. A partial cover therefore reads off a
single legal phase per traversal. Conversely every satisfying choice
of phases and copying states gives a partial cover, which extends by
Theorem~\ref{thm:typed-partial-completion}. An isolated vertex and a
fixed simple cover serve for rejection and for an empty conjunction,
respectively. The number of occurrences is linear, with constant
overhead per occurrence for this fixed target.
\end{proof}

\subsection{A direct tractability test}

The description by pairs of maps often gives a direct algorithm.
The kernel of a map $f$ is the equivalence relation defined by
$u\sim v$ if and only if $f(u)=f(v)$.

\begin{proposition}[Common kernels]\label{prop:kernels}
For each tag $A$ collect all nonconstant maps on $A$ used on either
side of the nonempty relations in Corollary~\ref{cor:rectangular-language}.
If within each tag these maps have the same kernel, then the binary
CSP is solvable in linear time for the fixed template. In particular,
if every port of a residual kernel is deterministic, the
covering problem is solvable in polynomial time.
\end{proposition}
\begin{proof}
Reject atoms with empty relations and variables with conflicting
tags. Quotient each tagged domain by the common kernel,
using the universal relation if the collection is empty. All maps
factor through the quotient and become injective or constant.
Every solution on classes lifts by choosing any representative at
each variable. A constraint with a constant side imposes at most
a unary restriction. The others are partial matchings, so fixing one
value in a component of such constraints forces every value there.
Try each initial value, propagate and check all constraints including
self-constraints. The number of trials per component is bounded by
the domain size.

If every port is deterministic, each acts by a bijection
since its reverse is deterministic too. There are no projections of degrees
$(2,1)$. On each traversal tag every evaluation is its initial state
map followed by a sequence of these bijections. Helpers and endpoint
tests compose with more bijections. Thus all nonconstant maps of
the tag have the same kernel, as do those on a copying tag.
Theorem~\ref{thm:unified-reflection-equivalence} proves the last claim.
\end{proof}

\subsection{Applying the finite CSP dichotomy}

For the general test we retain all nonempty tags. In contrast with
the language in Corollary~\ref{cor:state-siggers}, some of the data
of a phase may be invisible to all tests. We therefore first pass
to a core of the template.

For a finite
relational structure $\mathbb A$, a polymorphism is an
operation on its domain preserving every relation coordinatewise.
Take the induced substructure $\mathbb B$ on a smallest endomorphic
image of $\mathbb A$. The defining endomorphism permutes that image
by minimality, so a power retracts onto it. By the same minimality
every endomorphism of $\mathbb B$ is an automorphism. Thus
$\mathbb B$ is a core. The inclusion and retraction show that the two
structures have the same satisfiable instances.

Adding all singleton predicates to the core preserves polynomial
equivalence. A singleton predicate \emph{pins} a variable to one
value. To eliminate pins, introduce a variable $c_b$ per element
$b$ of $\mathbb B$, impose all relation tuples true on that copy of
$\mathbb B$, and identify each variable pinned to $b$ with $c_b$.
Every solution acts on the copy by an automorphism. Composing with
its inverse restores the pins. Conversely a pinned solution extends
by the identity.

We use the finite CSP dichotomy of Bulatov and
Zhuk~\cite{Bulatov2017,Zhuk2020} in its four-ary Siggers
form~\cite[Theorem~2.2]{KearnesMarkovicMcKenzie2014}.
For a nonempty finite template, its CSP is polynomial-time solvable if
its core has a polymorphism $s:B^4\to B$ satisfying
\[
        s(x,x,x,x)=x,\qquad s(x,y,x,z)=s(y,x,z,y)
        \qquad(x,y,z\in B).
\]
Otherwise it is $\NP$-complete. The first identity is precisely
preservation of the singleton predicates. The second is equivalent
to $t(x,y,z,y)=t(y,z,x,x)$ by putting $s(a,b,c,d)=t(b,c,d,a)$.

The tests are effective. Enumerate endomorphisms to find a
smallest image and then enumerate operation tables on it. Together
with Theorem~\ref{thm:unified-reflection-equivalence} this settles the
residual case for arbitrary inputs. Lemma~\ref{lem:normal} and
Theorems~\ref{thm:high} and~\ref{r13-typed-bouquet-transfer} supply
the other cases.

\subsection{Sources without semi-edges}

There is a second classification for the same targets. Restricting
the source removes one way of constraining a phase, namely the two
fixed-dart tests at the ends of a traversal.

\begin{corollary}[Sources without semi-edges]\label{cor:ordinary-sources}
For every fixed finite connected target $H$, possibly with semi-edges,
\HC{H} on sources without semi-edges is in
$\PP$ or is $\NP$-complete. The same classification applies if
loops and parallel edges are also forbidden. The test is effective. In the residual case, apply the
finite CSP test to the language obtained by deleting all path tags
and all named tests using those tags from $\Gamma_{\mathrm{ref}}$.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:normal}, a suppressed dart is fixed only if the
excursion meets a source semi-edge. Conversely, an ordinary kernel
edge expands along the entire word, even if its image is a target
semi-edge. Tree restoration adds only ordinary edges. Thus the
restriction is preserved in both directions. The branch-free
algorithms still apply, and Theorems~\ref{thm:high}
and~\ref{r13-typed-bouquet-transfer} already give hardness on
simple typed sources.

Keep all the groups, helpers, copying tags and the empty relation.
Each group still has a cycle of order $M$ with a nonempty domain.
Only cycles occur in the forward direction. Conversely, the reverse
direction in Theorem~\ref{thm:unified-reflection-equivalence} uses
no terminal semi-edge after deletion of the path tags. With the
spacing of Lemma~\ref{lem:readings} the output is simple even before
expansion. Subdivision and restoration of trees preserve simplicity.
Applying the same finite test to this smaller language proves the claim.
\end{proof}
\section[Two cycles and a projection]{Two cycles joined by a two-to-one projection}\label{sec:odd-two-successors}

This family illustrates what can happen after the large ports have
disappeared. Take $m\ge3$, $A=\mathbb Z_m$, $B=\mathbb Z_{2m}$ and
a map $p:B\to A$ with all fibres of size two. The typed target $K_p$
has a directed successor cycle on each sort and the projection edges
$bp(b)$. Write $s(b)=b+1$ and let $\tau$ exchange the two elements
of each fibre. The two successor types have distinct incoming and
outgoing ports.

\begin{theorem}\label{thm:odd-two-successors}
For odd $m$, typed \HC{K_p} is polynomial-time solvable if
$p(b+m)=p(b)$ for all $b$, and $\NP$-complete otherwise.
Hardness holds on simple inputs and also for the simple uncoloured
realization below.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[vertex/.style={circle,draw=edgeindigo,minimum size=5.1mm,
     inner sep=0pt,font=\small},succ/.style={-{Stealth[length=2mm]},draw=edgeindigo,line width=1pt}]
\foreach \kind in {0,1}{
  \begin{scope}[xshift=\kind*7.55cm,x=1.15cm]
    \foreach \i in {0,1,2} \coordinate (a\i) at ({0.5+2*\i},1.7);
    \foreach \i in {0,...,5} \coordinate (b\i) at (\i,0);
    \foreach \i in {0,...,5}{
      \pgfmathtruncatemacro{\j}{\kind==0 ? mod(\i,3) : int(\i/2)}
      \ifcase\j\def\shadeedge{edgeteal}\or\def\shadeedge{edgepurple}\or\def\shadeedge{edgeorange}\fi
      \draw[\shadeedge,line width=1.46pt,preaction={draw=white,line width=3.25pt}]
         (a\j) -- (b\i);
    }
    \foreach \i in {0,1,2} \node[vertex,fill=edgemango!17] (u\i) at (a\i) {$\i$};
    \foreach \i in {0,...,5} \node[vertex,fill=edgeindigo!6] (v\i) at (b\i) {$\i$};
    \foreach \i/\j in {0/1,1/2} \draw[succ] (u\i) -- (u\j);
    \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5} \draw[succ] (v\i) -- (v\j);
    \draw[succ] (u2) to[out=125,in=55] (u0);
    \draw[succ] (v5) to[out=-140,in=-40] (v0);
    \ifnum\kind=0
       \node at (2.5,-1.62) {$p(b)=b\bmod 3\quad(\PP)$};
    \else
       \node at (2.5,-1.62) {$p(b)=\lfloor b/2\rfloor\quad(\NP\text{-complete})$};
    \fi
  \end{scope}
}
\end{tikzpicture}
\space
\caption{Two projections for $m=3$. The arrows give the cyclic order.
The other edges show the fibres. On the left the fibres are antipodal,
on the right they consist of consecutive vertices. The two targets have
the same multiplicities at every port.}
\label{fig:cycles}
\end{figure}

\paragraph{How a nonrectangular relation appears.}
One can reserve both successor types as groups in
Theorem~\ref{thm:residual-presentation}. For the full cycle domains
use initial states as phases. Two endpoint tests sharing a $B$-phase
and using offsets $0,d$ give, after existentially quantifying that phase,
\[
          R_d=\{(p(b),p(b+d)):b\in B\}\subseteq A^2 .
\]
Each separate test is rectangular, yet their composition can contain
a cycle of length at least six as a component. Such a cycle violates
rectangularity, as three consecutive edges lack the fourth corner.

For instance take $m=3$ as in Figure~\ref{fig:cycles}. The projection $p(b)=b\bmod 3$ has
antipodal fibres. For $p(b)=\lfloor b/2\rfloor$ instead,
\[
 R_1=\{(0,0),(0,1),(1,1),(1,2),(2,2),(2,0)\}.
\]
Its bipartite graph is a six-cycle. Thus the two projections give
a tractable case and a hard one with the same port counts. Their
simple uncoloured realizations both have 36 vertices and 42 edges.

\begin{lemma}\label{lem:conjugate-matching-hardness}
For any $m\ge3$, if $\tau$ fails to commute with $s^{-d}\tau s^d$ for some
$d\in\mathbb Z_{2m}$, then typed \HC{K_p} is $\NP$-complete on simple inputs.
\end{lemma}
\begin{proof}
\emph{The cycle.} Keep one edge per witness $b$ in the bipartite
graph of $R_d$ with two copies of $A$. This is a two-regular
multigraph. Its two edge involutions at left and right vertices are
$\tau$ and $s^{-d}\tau s^d$. On a component with $2k$ edges, including
a digon, their product steps by two along the cycle and has order $k$.
Two involutions commute exactly when their product squares to the
identity. Hence there is a component $C=C_{2k}$ with $k\ge3$.
On this component the support is precisely cycle adjacency.

\emph{Constraints with pins.} \problem{List $3$-Colouring} is NP-complete
even on planar cubic bipartite graphs~\cite{CC}. We include a short
reduction from \problem{$3$-Colouring}~\cite{GJS} to keep track of the two
sides of the bipartite graph. Place all original vertices on the left, with all
three colours available. For each edge $uv$ and each colour $a$,
write $b,c$ for the other colours and insert a private path
\[
 u\;-\;X_{\{a,b\}}\;-\;Y_{\{b,c\}}\;-\;Z_{\{a,c\}}\;-\;v
\]
with the indicated lists. Do not keep $uv$. The path forbids exactly
$u=v=a$. In that case $X,Z$ are forced to $b,c$ and block $Y$.
Otherwise choose $a$ at each of $X,Z$ whose original neighbour
permits it, leaving at least one choice at $Y$.

We use the walk of length $k-2$ from the even-cycle construction
of Feder, Hell and Huang~\cite{FHH}. Number the positions of $C$
modulo $2k$ with even positions on its
left. Encode the three colours on the left of the list instance by
three distinct even positions. On the right use their antipodes.
A walk of length $k-2$ from any position reaches exactly the
positions of the required parity except its antipode. Indeed all
other distances of that parity are at most $k-2$, and backtracking
supplies arbitrary even padding. Use such a walk for each edge to
enforce different colours. To impose a list, for every
position of the required parity omitted from the list add
a walk of the same length to the pinned antipode of that position.
Every component has a pin after dropping isolated original vertices,
since the inserted two-element lists exclude at least one position.
Thus it stays in $C$. Each walk step is an $R_d$ constraint ordered
by its actual sides in $C$, also when $k$ is even and both colour
codes lie on the same side. This proves hardness for $R_d$ with pins.

\emph{Implementation without pins.} Represent a variable by a directed
$A$-cycle of sufficiently large length divisible by $m$. Use a fresh
position congruent to zero modulo $m$ for each occurrence. Its image
is the common phase. Realize an $R_d$ constraint by a fresh directed
$B$-cycle of length $2m$ whose positions $0,d$ have projection edges
to the two arguments. These positions are distinct by noncommutation.
Each argument uses just one projection incidence, so any witnessing
phase gives a partial cover.

Use one extra long $A$-cycle for all pins, with every occurrence of
the pin $a$ placed at a distinct position congruent to $a$ modulo $m$.
On this same cycle realize every pair of $R_d$ once more using fresh
pin positions. Any partial cover maps the pins by a common rotation
$\gamma$ of $A$ preserving $R_d$. This permutation preserves the
relation in both directions by finiteness. Apply $\gamma^{-1}$ to the
read-off assignment to restore the prescribed pins. Conversely a
pinned assignment uses the identity rotation and the witnessing
$B$-phases. The graph is simple and has linear size for fixed $K_p$.
Theorem~\ref{thm:typed-partial-completion} completes the reduction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-two-successors}]
Suppose $\tau$ commutes with every conjugate by a power of $s$.
Then all these conjugates commute pairwise. They generate an elementary
abelian $2$-group $E$ normalized by $s$. Its orbits have equal size
since $s$ is transitive. This size is a power of two dividing $2m$
and is greater than one since $\tau$ is fixed-point-free. For odd
$m$ it is two. If the orbit of $0$ is $\{0,r\}$, its translate by
$r$ is $\{r,2r\}$ and must be the same orbit. Hence $r=m$. Thus
$\tau=s^m$, proving the hard direction by
Lemma~\ref{lem:conjugate-matching-hardness}.

Conversely, for antipodal fibres write $p(b)=\pi(b\bmod m)$ with
$\pi$ a permutation of $A$. Check the profile. In each connected
component try all $m$ states of one $A$-vertex and propagate singleton
states on $A$ and antipodal pairs on $B$. Each step uniquely determines
the singleton or pair at the next vertex. Reject inconsistent trials. In a consistent trial each
$B$-vertex has one bit left. Each successor edge on $B$ imposes a
fixed parity between its bits, and each projection star on $A$ requires
opposite bits at its two children. These equations are sufficient
since each successor is then correct and each projection star is
bijective. Solve by parity propagation in linear time for fixed $m$.
This algorithm and the preceding hardness lemma also apply to even
$m$. The argument that the orbits have size two uses oddness.
\end{proof}

\paragraph{Uncoloured realization.}
Replace each successor arc $u\to v$ by a private path $u-a-b-v$
with a leaf at $a$. Retain the projection edges. The simple graph
$H_p$ has $12m$ vertices and $14m$ edges. Degree four identifies $A$.
The degree-three roles $B,a_A,a_B$ have neighbour-degree multisets
$\{2,3,4\},\{1,2,4\},\{1,2,3\}$, respectively. Their neighbours
distinguish the two roles of degree two and the two leaf roles.
These eight classes are equitable. Thus Lemma~\ref{lem:normal}
recovers $K_p$, and the reverse expansion preserves simplicity.
\section[Simple representatives]{Simple representatives and consequences}\label{app:consequences}

All graphs and their edge multiplicities are represented explicitly. Unless stated otherwise, source and target graphs are nonempty and connected, and the source $A$ has no semi-edges. Write $n=|V(A)|$, $M_A=|E(A)|$, $d=\defect(A)$ and $\Delta=\Delta(A)$.

\subsection{Certificates and complexity of the stronger relation}\label{app:certificates}

Recall the class $\mathcal S(A)$ of simple covers from
Section~\ref{sec:simple}. Theorem~\ref{thm:simple} gives
\begin{equation}\label{eq:language-inclusion}
 \mathcal S(A)\subseteq\mathcal S(B)
 \quad\Longleftrightarrow\quad A\Cover B.
\end{equation}
Thus, on semi-edge-free first arguments, a universal statement about simple covers is equivalent to the existence of a single covering projection between the original graphs.

\begin{corollary}\label{cor:stronger-np}
Deciding $A\stronger B$, with connected semi-edge-free $A$ and arbitrary connected $B$ as input, is NP-complete. The restriction to a fixed target $B$ has exactly the complexity of \HC{B} on connected semi-edge-free sources. Deciding the complementary relation $A\not\stronger B$ on this input class is coNP-complete.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:simple}, a certificate for $A\stronger B$ is a
covering projection $A\Cover B$. The vertex and dart maps have
polynomial size, and the star and reversal conditions can be checked
in polynomial time.

For hardness fix $B=F(3,0)$ and restrict $A$ to simple cubic graphs.
A cover is exactly a proper $3$-edge-colouring. On this class,
\problem{$3$-Edge-Colouring} is NP-complete~\cite{Holyer1981}. See also \cite[Proposition~24]{FKN2026}.
To enforce connectedness, choose a nonbridge edge in each of two
components and replace the edges by two cross edges matching their
endpoints. This joins the two components and preserves simplicity
and cubic degree. Colourings extend after permuting the colours in
one component to agree on the deleted edges. Conversely, each
original component has even order, and each colour class is a perfect
matching. Hence the two cut edges must receive the same colour, so
the original edges can be restored. Repeating this operation gives
hardness for connected inputs. The complementary statement follows
by taking complements.

\end{proof}

Hardness holds for a fixed one-vertex target and cubic sources, so
parameters such as target order or maximum degree alone cannot yield
fixed-parameter tractability unless $\mathrm P=\mathrm{NP}$.

If $A\ncovers B$, the construction deterministically produces a connected simple separating graph of order at most
\[
 n\bigl(1+2d(\Delta+2|V(B)|)\bigr).
\]
The construction runs without a decision oracle on both yes- and no-instances. However, a small separating graph is not automatically a polynomially verifiable certificate of non-strongness. The assertion that it does \emph{not} cover $B$ remains a nonexistence condition. Thus the witness bound alone does not put the complementary problem in NP.

Within the class of pairs with semi-edge-free $A$, these conclusions answer the decidability and witness-bound questions in \cite[Problems~27 and~28]{FKN2026}. They also give $A\stronger K_4\iff A\Cover K_4$ on that class, addressing the corresponding restriction of Problem~26. Graphs $A$ containing semi-edges remain outside these conclusions.

\subsection{A target-independent simple representative with a size filter}

The target order in the main construction is used only to ensure $2|V(B)|\mid|V(P)|$. This yields a stronger uniform statement when one also retains the necessary divisibility test for the original source.

\begin{proposition}\label{prop:universal}
For every connected semi-edge-free graph $A$, one can construct a connected simple graph $U_A\Cover A$, depending only on $A$, such that for every connected graph $B$,
\begin{equation}\label{eq:universal}
 A\Cover B
 \quad\Longleftrightarrow\quad
 \bigl(|V(B)|\mid |V(A)|\ \text{ and }\ U_A\Cover B\bigr).
\end{equation}
If $A$ is not simple, set $r_0=2\lceil\Delta/2\rceil$. Then
\[
 |V(U_A)|\le n(1+2r_0d)
 \le n\bigl(1+2d(\Delta+1)\bigr).
\]
For simple $A$, take $U_A=A$.
\end{proposition}
\begin{proof}
Use the same bipartite double, shift construction and switches as in the main proof, replacing $r$ by $r_0$. We still have $r_0\ge\Delta$, so the buffer is simple and connected. Its covering degree is $p=\epsilon r_0$, and
\[
 |V(P)|=\epsilon r_0n
 \quad\text{is divisible by }2n.
\]
Whenever $m=|V(B)|$ divides $n$, it follows that $2m\mid|V(P)|$. Lemma~\ref{lem:cut} therefore decodes every cover $U_A\Cover B$ into a cover $A\Cover B$. Conversely, every cover $A\Cover B$ has constant fibre size, so $m\mid n$, and composition gives $U_A\Cover B$. The size estimate is the one in the main proof with $r_0\le\Delta+1$.
\end{proof}

One polynomial-size simple graph consequently tests every target whose order divides $n$, independently of its loops, parallel edges and semi-edges. To see why the divisibility test in \eqref{eq:universal} is essential,
take $B=U_A$ with $A$ nonsimple. Then $U_A$ covers itself but has
too many vertices to be covered by $A$.

\subsection{Fixed-target decision and search reductions}

In this subsection and the next two, sources may be disconnected.

\begin{proposition}\label{prop:reductions}
For every fixed connected $H$,
\begin{equation}\label{eq:decision-equivalence}
 \Cov_{\sfm}(H)
 \pmany
 \Cov_{\simp}(H).
\end{equation}
The equivalence also holds when both source classes are restricted to connected graphs. After a degree check, the nontrivial reduction produces $O_H(n^2)$ vertices and edges and uses $O_H(n^2)$ operations on explicit records.
\end{proposition}
\begin{proof}
For a connected source, use Theorem~\ref{thm:simple}. The reverse reduction is inclusion. Reject any source with maximum degree greater than $\Delta(H)$ by outputting the fixed simple no-instance $K_{\Delta(H)+2}$. For remaining semi-edge-free sources,
\[
 M_A\le\tfrac12\Delta(H)n,\qquad
 d\le M_A=O_H(n),\qquad r=O_H(1).
\]
The vertex, edge and construction-time bounds in the main proof are therefore quadratic in $n$. A disconnected source covers connected $H$ if and only if each of its components does. Transform every component and take their disjoint union. Connectedness of each replacement and the estimate $\sum_i n_i^2\le(\sum_i n_i)^2$ give both the equivalence and the stated bound.
\end{proof}

The transformation also allows us to recover solutions. For instances
passing the degree check, let $c$ denote the projection from $G$ to
$A$ constructed on each component separately.
Write $\operatorname{Proj}(X,H)$ for the set of covering projections
with vertex and dart maps. There are polynomial-time maps
\[
 \begin{aligned}
 \mathsf L:\operatorname{Proj}(A,H)&\longrightarrow\operatorname{Proj}(G,H),
 &\mathsf L(f)&=f\circ c,\\
 \mathsf D:\operatorname{Proj}(G,H)&\longrightarrow\operatorname{Proj}(A,H),
 &\mathsf D(\mathsf L(f))&=f.
 \end{aligned}
\]
The map $\mathsf D$ restricts the solution to the original vertices
and darts, with their original reversal. Since $c$ fixes these vertices
and darts, $\mathsf D\circ\mathsf L$ is the identity. If solutions record
only vertex and edge maps, decode a removed edge by the common image
of its two cut edges. This gives the same identity in that convention.
On rejected instances both solution sets are empty. These maps establish
a decision and search reduction. An individual solution may have
more than one extension, so the argument gives no counting reduction.

\subsection{Vertex lists, edge lists and colour constraints}

In \LHC{H}~\cite{BokList}, the target $H$ is fixed and connected.
The input is an undirected graph $A$ with a list $L_V(a)\subseteq V(H)$
for each vertex $a$ and a list $L_E(e)\subseteq E(H)$ for each edge $e$.
We ask whether there is a covering projection $f:A\Cover H$ such that
$f_V(a)\in L_V(a)$ for every vertex $a$ and $f_E(e)\in L_E(e)$ for every edge $e$.

\begin{proposition}\label{prop:lists}
The equivalence in \eqref{eq:decision-equivalence}, including its connected version and the solution-lifting and decoding maps, holds for \LHC{H} with both vertex lists and edge lists.
\end{proposition}
\begin{proof}
Pull the lists back along the projection $c:G\Cover A$ by setting
\[
 L'_V(x)=L_V(c_V(x)),\qquad
 L'_E(z)=L_E(c_E(z)).
\]
A list-respecting cover $f:A\Cover H$ lifts to $f\circ c$ and respects these lists. Conversely, decoding a list-respecting cover of $G$ keeps the images of core vertices and retained core edges. A restored edge $e$ receives the common image of its two cross edges. Both cross edges have list $L_E(e)$, so the restored edge also respects its list. These operations satisfy $\mathsf D\circ\mathsf L=\mathrm{id}$ as before. For fixed $H$, copying the lists costs only a constant factor per new vertex or edge. Whenever preprocessing rejects an instance, give the fixed simple no-instance the full vertex and edge lists. Its excessive degree still prevents a cover.
\end{proof}

Ordinary undirected vertex and edge colours are included by taking
lists of targets with the same colour. Preassigned images are singleton
lists. The proposition concerns lists on vertices and whole edges. It
does not require constraints on individual dart images. In particular,
hardness of a list problem alone gives no hardness conclusion here for
the corresponding problem without lists.

\subsection{Targets without semi-edges}

\begin{corollary}\label{cor:semifree-target}
If the fixed connected target $H$ has no semi-edges, then
\[
 \Cov_{\rm all}(H)
 \pmany
 \Cov_{\simp}(H).
\]
The analogous statement holds for \LHC{H}.
\end{corollary}
\begin{proof}
A source semi-edge must map to a target semi-edge. Hence any source containing a semi-edge is a no-instance for this $H$ and can be sent to $K_{\Delta(H)+2}$. Apply Propositions~\ref{prop:reductions} and~\ref{prop:lists} to all other sources.
\end{proof}

\subsection{Disconnected targets and constructive hardness transfers}\label{app:disconnected}

For disconnected targets, locally bijective maps, surjective covers and equitable covers are distinct notions \cite{BFJKS2024}. The first has no global surjectivity requirement, the second requires every target component to be reached, and the third requires one common positive fibre size over all target vertices. These distinctions matter when using our construction.

\paragraph{Preserving component compatibility.}
Let $H=H_1\sqcup\cdots\sqcup H_t$ be fixed, with connected components $H_j$, and put
\[
 \lambda=\operatorname{lcm}\bigl(|V(H_1)|,\ldots,|V(H_t)|\bigr).
\]
For every nonsimple connected semi-edge-free input component $A_i$, use the main construction with
\[
 r_i=2\lambda\left\lceil\frac{\Delta(A_i)}{2\lambda}\right\rceil.
\]
Leave a simple component unchanged. The buffer order is divisible by every $2|V(H_j)|$. The result is a connected simple $G_i$ satisfying, simultaneously for all $j$,
\begin{equation}\label{eq:component-compatibility}
 G_i\Cover H_j\quad\Longleftrightarrow\quad A_i\Cover H_j.
\end{equation}
A locally bijective map assigns each source component to one compatible target component. For a surjective cover every target-component index must occur in that assignment. Since both connected components and their compatibility matrix are preserved, replacing $\bigsqcup_i A_i$ by $\bigsqcup_i G_i$ preserves both decision problems. For fixed $H$ this is polynomial, and quadratic after the degree check. This gives semi-edge-free/simple input equivalence for these two disconnected conventions. When $H$ has no semi-edges, arbitrary-source equivalence follows by rejection as above. The pullback argument also preserves lists.

An equitable cover has an additional condition. The projection onto $A_i$ has degree $1$ for a simple component and
$1+\defect(A_i)p_i$ otherwise, where $p_i$ is the buffer cover degree.
These numbers may differ across components. The compatibility matrix alone therefore does not prove that the above disjoint union preserves equitable-cover existence. Also, the least common multiple $\lambda$ need not be polynomially bounded when $H$ itself is input. The preceding polynomial statement is for fixed $H$.

\paragraph{Constructing the auxiliary graphs for hardness transfers.}
Suppose that \HC{H_1} is NP-hard on \emph{connected simple}
inputs and that $H_2,\ldots,H_t$ have no semi-edges. We allow
$H_1$ to have semi-edges. The hardness transfers for surjective and
equitable covers in~\cite[Theorems~21 and~25]{BFJKS2024}, also discussed
in~\cite[Section~6]{FKN2026}, use connected simple graphs $G_j$
for $2\le j\le t$ with
\[
 G_j\Cover H_j,\qquad
 G_j\Cover H_1\quad\Longleftrightarrow\quad H_j\stronger H_1.
\]
Theorem~\ref{thm:simple} constructs each $G_j$ from $H_j$ and
$|V(H_1)|$, since $H_j\Cover H_1$ is equivalent to
$H_j\stronger H_1$. This requires no test of either relation.

For clarity, let $G_1$ be the connected simple input. For surjective
covers take the disjoint union of $G_1,\ldots,G_t$. If $G_1\Cover H_1$,
map each component to its indexed target. Conversely, surjectivity
forces the component assignment to be a permutation $\sigma$ of
$\{1,\ldots,t\}$. In the cycle of $\sigma$ containing $1$, the
predecessor $j$ of $1$ satisfies $G_j\Cover H_1$. If $j\ne1$, then
$H_j\stronger H_1$, so every simple component mapping onto $H_j$ also
covers $H_1$. Proceeding backwards round the cycle proves
$G_1\Cover H_1$.

For equitable covers, if $k_1=|V(G_1)|/|V(H_1)|$ is not integral,
output a fixed no-instance such as $K_{\Delta(H)+2}$.
Otherwise put $k_j=|V(G_j)|/|V(H_j)|$ for all $j$ and
$K=\operatorname{lcm}(k_1,\ldots,k_t)$. Take $K/k_j$ copies of
$G_j$ for each $j$. Mapping each copy to its indexed target works
whenever $G_1\Cover H_1$. Conversely, an equitable cover must have
degree $K$ by the total vertex count. Let
\[
 I=\{1\}\cup\{j\ge2:H_j\stronger H_1\}.
\]
Every source component mapping to a target indexed by $I$ covers
$H_1$ by simplicity. Among copies with indices $j\ge2$, only those
with $j\in I$ can do this. Together they have
$K\sum_{j\in I\setminus\{1\}}|V(H_j)|$ vertices. This is strictly
less than the $K\sum_{j\in I}|V(H_j)|$ vertices required. Thus at
least one copy of $G_1$ covers $H_1$. The construction is polynomial
for fixed $H$, since $k_2,\ldots,k_t$ are constants and $K$ is at
most their product times $k_1$. Under the stated hypotheses the
surjective and equitable covering problems are therefore NP-complete on simple
inputs. Membership in NP follows by checking the component assignments,
the local maps and the required fibre counts.

\subsection{Matching and factor structure preserved by the same graph}\label{app:factors}

The even order of every buffer also gives consequences independent of the target $B$. A $k$-factor means a spanning $k$-regular subgraph, with each loop contributing two to its vertex degree.

\begin{proposition}\label{prop:factors}
Let $G$ be either the graph in Theorem~\ref{thm:simple} or the graph $U_A$ in Proposition~\ref{prop:universal}. For every finite list of positive integers $k_1,\ldots,k_s$, the graph $G$ has pairwise edge-disjoint $k_i$-factors if and only if $A$ does. In particular, $G$ and $A$ have the same maximum number of pairwise edge-disjoint perfect matchings.
\end{proposition}
\begin{proof}
Factors of $A$ lift along $G\Cover A$, preserving their degrees and disjointness. For the converse let $Q$ be a $k$-factor of $G$. For each buffer shore $S_e$, degree counting gives
\[
 k|S_e|=2|E(Q[S_e])|+|E(Q)\cap\delta_G(S_e)|.
\]
The left side is even. As the cut has size two, $Q$ uses either both cut edges or neither. Restore $e$ in the core factor exactly when both are used. Keep every retained core edge selected by $Q$. At each core vertex the selected incidences are preserved, including the two incidences of a restored loop, so the result is a $k$-factor of $A$. For $k=1$, the two cut edges of a replaced loop share a core vertex and cannot both be selected, as required for a matching. Apply this procedure to each factor separately. No two edge-disjoint factors can use the same cut pair, so the restored factors remain edge-disjoint.
\end{proof}

This recovers the semi-edge-free-source part of the perfect-matching preservation result of \cite[Theorem~2]{FKN2026} and preserves arbitrary prescribed regular-factor packings as well. If $A$ is $r$-regular and $\sum_i k_i=r$, the packings are complete edge decompositions, so the same equivalence holds for factorizations.

The construction also preserves the degree set and regularity, because $G\Cover A$, and it preserves bipartiteness in both directions. Indeed the cover degree $q$ is odd, being $1$ for simple $A$ and $1+dp$ otherwise. A bipartition of $A$ pulls back to one of $G$. Conversely, if $G=X\sqcup Z$ is bipartite, put $a_v=|X\cap c_V^{-1}(v)|$. A normal edge $uv$ of $A$ gives $a_u=q-a_v$, while a loop at $v$ gives $a_v=q-a_v$. An odd cycle in $A$ would therefore imply $2a_v=q$, impossible for odd $q$.

These preservation properties do not imply that the projection is a regular (Galois) cover. Nor do they give planarity or prescribed girth. Every inserted buffer is separated from the rest by a two-edge cut, so the construction supplies no three-edge-connectivity guarantee.

\subsection{An explicit auxiliary graph for the direct reduction}\label{app:smallblock}

We record the numerical bound used in Lemma~\ref{lem:completion}.
The general proof of Theorem~\ref{thm:typed-partial-completion}
requires a graph allowing every compatible root-star bijection.
For the partial graph of Section~\ref{sec:logic} the requests are
more restricted. In this subsection $K$ again denotes the two-sort
target obtained from $H_0$.

Let $(u,v,w)$ run through all $7\cdot6\cdot4=168$ ordered bases
of $\F^3$. For each basis introduce four vertices $X(u,v,w\mid a,b)$
and eight vertices $Y(u,v,w\mid a,b,c)$, with $a,b,c\in\F$.
This gives $672+1344=2016$ vertices. Connect each
$Y(u,v,w\mid a,b,c)$ to the following three vertices.
\[
\begin{array}{c@{\qquad}l}
 P & X(u,v,w\mid a,b)\\
 Q & X(v,w,u\mid b,c)\\
 R & X(u,w,v\mid a,c)
\end{array}
\]
Every $X$ has two neighbours of each projection type, obtained by
varying the bit omitted by that projection.

At $X(u,v,w\mid a,b)$ the three remaining neighbours are
\[
\begin{array}{c@{\qquad}l}
 h & X(u,u+v,w\mid a,a+b)\\
 s & X(u,v,w+u\mid a,b)\\
 s & X(u,v,w+v\mid a,b).
\end{array}
\]
These prescriptions are fixed-point-free involutions preserving the
basis condition. Insert one edge per pair for each involution.
The two $s$ involutions give a four-cycle on the choices
$w,w+u,w+v,w+u+v$. The $h$ involution changes the second basis vector.
Thus the three neighbours are distinct. At a $Y$ the three ordered
bases are distinct as well. Denote the resulting simple graph by $L$.

For each $t\in\F^3$ define vertex images by evaluation, using the
standard dot product over $\F$,
\begin{align*}
 X(u,v,w\mid a,b)&\longmapsto (a+u\cdot t,\ b+v\cdot t),\\
 Y(u,v,w\mid a,b,c)&\longmapsto
 (a+u\cdot t,\ b+v\cdot t,\ c+w\cdot t).
\end{align*}
For each projection the two neighbours at $X$ differ in exactly
the omitted bit after evaluation. The $h$ rule preserves the first
bit and adds it to the second. Each $s$ four-cycle has constant image
and admits either of the two local orders of the $s$-darts at any
one of its vertices. For image $00$ choose a cyclic orientation.
For any other image choose one of the two alternations.
Thus each evaluation extends to a typed cover of $K$.

\begin{lemma}[One prescribed star]\label{lem:star}
Choose any vertex of $L$ as root and any target state of the same sort.
Prescribe images of any subset of the root darts, respecting types
and local injectivity. At an $X$-root allow at most one prescribed
projection dart in total. Every such prescription extends to a cover
$L\Cover K$.
\end{lemma}
\begin{proof}
At a $Y$-root the map from $t$ to its image is a bijection because
the three rows form a basis. Once its state is chosen, its darts
are determined by their types.

At an $X$-root, if a projection dart has been prescribed, its target
dart specifies the image of its particular $Y$-neighbour in $L$.
Choose $t$ using that neighbour. The projection then gives the
required root state. If there is no such prescription, the first two
rows are independent, so choose $t$ to give the required pair.
The unique $h$-dart is automatically correct whenever requested.
Finally choose the order on the whole $s$ four-cycle through the root.
There is just one root to satisfy in this copy.
\end{proof}
\section{Classifying the target in polynomial time}\label{app:meta}

In Section~\ref{alg} we use a ternary operation to solve a system
of constraints. What if the solution we seek is the table of the
operation itself? This is the problem we face when the target $H$
is the input.

\begin{theorem}[The meta-question]\label{thm:meta}
Given a connected graph $H$, we can determine both outcomes of
Theorem~\ref{thm:classification} in deterministic time polynomial in
$|V(H)|+|D(H)|$. If the kernel is residual, we can also find a member
of each nonempty $\mathcal R_b$, $b\in\{0,1\}$, within the same
polynomial time bound.
\end{theorem}

Recall from Section~\ref{sec:general} that $\mathcal R_b$ consists
of the admissible families for $\A_b$ satisfying \eqref{row} on
all tested pairs simultaneously. Allowing semi-edges in the source
changes the outcome precisely when the kernel is residual,
$\mathcal R_0\ne\varnothing$ and $\mathcal R_1=\varnothing$.
We can therefore recognize this case in polynomial time. We are
comparing the branches of the tests, which makes sense even if
$\PP=\NP$.

The finite CSP dichotomy of Bulatov and
Zhuk~\cite{Bulatov2017,Zhuk2020} concerns the complexity of solving
instances over a fixed template. Here the template varies with $H$,
and we need to bound the time it takes to identify the branch.
Our algorithm for doing so is independent of that dichotomy.

\paragraph{The idea of the proof.}
By Lemma~\ref{lem:common} we can look for a single operation that
works for all tested pairs. Give each triple of states of the same
sort a variable for its image. Preserving the relations and satisfying
\eqref{row} now amount to unary and binary constraints on these
variables. There are only polynomially many entries in the table,
but there may be exponentially many ways to fill them.

We start with the diagonal, where idempotence gives us every answer.
Suppose we have found a table $f$ on a set $A$ of positions. We use
$f$ to combine solutions of a larger system. To see how this is
possible, consider a new position $\xi$ and three solutions
$F_1,F_2,F_3$ of that system. At $\xi$ their combination has value
\[
                  f\bigl(F_1(\xi),F_2(\xi),F_3(\xi)\bigr).
\]
The position $\xi$ lies outside $A$. The triple of \emph{values}
at which we consult $f$ can nevertheless lie in $A$. It suffices
to give $\xi$ a list $L$ of possible values with $L^3\subseteq A$.

Where do such lists come from? Choose a missing triple nearest
the diagonal. Follow a shortest walk to it, taking the same port
in all three coordinates at each step. The first step offers
exactly two states.
On this pair the operation we seek must be majority or minority.
Try each choice once for the whole set of new positions reached
by this sequence of ports. Once we choose the output of the first
step, the possible endpoints of the remaining walk give us the list.
This walk is one step shorter, so every triple from the list is
already in $A$.

The old table $f$ preserves these lists and the constraints restricted
to them. It thus gives us the operation needed to solve each trial.
We solve for the \emph{whole} larger table, leaving even the old
entries free to change. In particular, we never have to guess which
partial solution will extend to a full one. We can keep any solution
we find, discard the temporary restrictions and move on without
backtracking. Lemma~\ref{lem:meta-step} makes this argument precise.

There is one more issue. The algorithm of Section~\ref{alg} stores
projections on up to $2^D$ coordinates, where $D$ depends on the
target. We first show that two coordinates suffice if we also keep
the fork witnesses. To see why, order the variables along a rooted
forest, with the roots fixed and parents before children. At the
first difference between two solutions the parent values agree.
The two values at the child therefore form a tested pair. How we
repair the difference depends on whether the operation acts as
majority or minority on this pair.

\subsection{Two coordinates suffice}\label{app:meta-two}

Consider a relation $R$ on $m$ ordered coordinates and an idempotent
ternary operation $t$ acting coordinatewise. We allow different sorts
and use the operation of the appropriate sort at each coordinate.
Suppose $R$ is closed under $t$. We use the following property of
the order. Whenever two tuples of $R$ first differ at $i$, the
restriction of $t$ to their two values at $i$ is majority or minority.
We make no assumption about later differences. Recall that a fork
$(i,\alpha,\beta)$ is witnessed by two tuples agreeing before $i$
and taking distinct values $\alpha,\beta$ at $i$, in this order.

\begin{lemma}\label{lem:meta-two}
Under these assumptions let $F\subseteq R$ contain a witness for
every tuple in every projection of $R$ onto at most two coordinates,
including the empty projection, and a pair of witnesses for every
fork of $R$. Then $F$ generates $R$ under $t$.
\end{lemma}
\begin{proof}
Recall the operations of Section~\ref{alg},
\[
 e(u,v,w,z)=t(v,w,t(u,z,z)),\qquad
 q(x,y,z)=t(x,t(x,y,z),t(x,y,z)).
\]
At a first difference, and also at an agreement, we have
\[
 e(\beta,\beta,\alpha,\alpha)
   =q(\alpha,\beta,\alpha)=q(\alpha,\alpha,\beta)=\alpha
\]
by the calculation in \eqref{repair}. We apply this observation to
whole tuples of $R$. Every intermediate tuple is again in $R$.

For a minority pair we use $h_0=t$ and
\[
 h_{k+1}(x,y,z)=e(h_k(x,y,y),h_k(x,y,z),x,x).
\]
In passing from $h_k(x,y,y)$ to $h_{k+1}(x,y,y)$ we correct the first
difference from $x$, if any, and keep every agreement by idempotence.
Thus $h_m(x,y,y)=x$. On a minority pair $\{\alpha,\beta\}$ we also
have $h_k(\alpha,\alpha,\beta)=\beta$ for all $k$, since on this
pair $e$ takes the minority of its first three arguments.

For a majority pair we need a way to combine agreements with a
fixed tuple $x$. Define
\begin{align*}
 u_0(x,y,z)&=z, & u_{j+1}(x,y,z)&=q(x,u_j(x,y,z),y),\\
 w_0(x,y,z)&=y, & w_{k+1}(x,y,z)&=u_m(x,w_k(x,y,z),z).
\end{align*}
We claim that for $x,y,z\in R$,
\begin{equation}\label{eq:meta-merge}
                  w_m(x,x,z)=w_m(x,y,x)=x .
\end{equation}
Indeed, each step from $u_j(x,x,z)$ towards $u_m(x,x,z)$ corrects
the first difference from $x$ and retains the agreements. Hence
$u_m(x,x,z)=x$, giving the first identity. For the second, suppose
$v\in R$ agrees with $x$ before $i$. Then every $u_j(x,v,x)$ agrees
with $x$ \emph{through} $i$. This holds initially, and at $i$ the
next step gives $q(x_i,x_i,v_i)=x_i$ since any difference there is
the first one. Thus each iteration of $w_k(x,y,x)$ extends the
guaranteed prefix by one coordinate.

Since the operations act coordinatewise, \eqref{eq:meta-merge}
makes $w_m(x,y,z)$ agree with $x$ wherever \emph{either} $y$ or $z$
agrees with $x$. For instance, if $y_i=x_i$, we may replace $y$ by
$x$ when computing this coordinate. On a majority pair we also have
$w_m(\alpha,\beta,\beta)=\beta$, since
$q(\alpha,\beta,\beta)=\beta$.

Fix a desired tuple $v\in R$ and start with a witness $x$ for the
empty projection. At the first difference $i$ put $\alpha=x_i$ and
$\beta=v_i$. In the minority case take witnesses $y,z$ for the fork
$(i,\alpha,\beta)$. Before $i$ the tuple $h_m(x,y,z)$ agrees with
$h_m(x,y,y)=x$ since $y,z$ agree there. At $i$ its value is
$h_m(\alpha,\alpha,\beta)=\beta$.

In the majority case start with a witness for $v_i$. For each $j<i$
take a witness for $v$ on $\{j,i\}$. Combine these tuples successively
by $(y,z)\mapsto w_m(x,y,z)$, keeping the \emph{same} $x$ throughout.
The value at $i$ stays $\beta$ and we accumulate all agreements on
the prefix. Either way we have generated a tuple agreeing with $v$
through $i$. Iteration gives $v$.
\end{proof}

\paragraph{The algorithm with a given operation.}
We record the version we need for a residual kernel $K$.
Each variable has a list of states of its sort. The initial
constraints form a rooted forest
with the roots fixed and with one $B_a$-constraint from each parent
to its child. Order parents before children. Further constraints
may be unary or binary, including equalities.

\begin{lemma}\label{lem:meta-forest}
Let $t$ be an idempotent ternary operation preserving the lists and
every constraint restricted to its lists. Suppose $t$ acts as majority
or minority on every tested pair contained in a common list.
Then we can find a solution or decide that
none exists in time polynomial in the size of the explicit instance
and the tables of $t$.
\end{lemma}
\begin{proof}
At the first difference the parent values agree, so the two values
at the child form a tested pair in its list. Thus
Lemma~\ref{lem:meta-two} applies to the solutions of the forest and
continues to apply as we add constraints. For $m$ variables and lists
of size at most $N$, we keep at most
\[
       1+mN+\binom{m}{2}N^2+2mN(N-1)
\]
full tuples. Obtain the initial witnesses by solving the forest
from the leaves up with the desired projection fixed, then choosing
values from the roots down. For a fork use ordered pairs of values
at each vertex, requiring equality before the specified position
and the prescribed pair there. Check each edge in both copies.

To query a projection on $k\le6$ coordinates, project the stored
tuples and close the resulting table under $t$, retaining one full
witness per entry. There are at most $N^k$ entries. Each round can
try all triples of entries. We stop when no entry is added. Each
new witness is obtained by one coordinatewise application of $t$.
Lemma~\ref{lem:meta-two} proves
completeness. We never have to evaluate the terms $h_m$ and $w_m$.

Consider adding a constraint on $U$, $|U|\le2$.
To update a small projection, query its coordinates together with
$U$ and filter. For forks use the relations of Section~\ref{alg},
\[
 \mathcal P_j=\{(x,y)\in R^2:x_i=y_i\text{ for }i<j\},
 \qquad 1\le j\le m+1,
\]
where $R$ is the old solution set. With the two copies ordered
consecutively, closure and the first-difference property are inherited
from $R$. The small projections of $\mathcal P_1$ are products. To
pass to $\mathcal P_{j+1}$, query each small projection together
with both copies of $j$ and require equality there. A fork of $R$
at $i$ with witnesses $x,y$ gives $(x,x),(y,y)$ in the first copy
of $\mathcal P_j$ and, for $i\ge j$, $(x,x),(x,y)$ in the second.
These exhaust the forks by projection onto the relevant copy.

Finally query $\mathcal P_j$ on both copies of $U\cup\{j\}$. Keep
the entries satisfying the new constraint in both copies and
differing at $j$. Their witnesses give exactly the new forks at $j$.
For each of $m$ prefix lengths there are $O((m+1)^2)$ small
projections to update and one query for forks. Thus each constraint
requires $O((m+1)^3)$ queries on at most six coordinates.
A witness for the empty projection gives a solution whenever one
exists.
\end{proof}

\subsection{Which entries of the table do we need?}\label{app:meta-partial}

Fix a residual kernel $K$ and $b\in\{0,1\}$. By
Lemma~\ref{lem:common} we seek one table in $\mathcal R_b$. Its
positions are the sorted triples $\bigcup_i D_i^3$. Write $\Delta$
for the diagonal. For a set $A$ of positions containing $\Delta$ we
ask for a sort-preserving map $f$ on $A$ satisfying the following
conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(x,x,x)=x$ for every state $x$.
\item The map $f$ preserves all atoms of the third power of $\A_b$
whose arguments belong to $A$. For example, $B_a(f(\xi),f(\eta))$
must hold if $B_a(\xi_i,\eta_i)$ holds for $i=1,2,3$.
A unary relation $U$ requires $f(\xi)\in U$ for $\xi\in A\cap U^3$.
\item For each tested pair $\{p,q\}$ with $\{p,q\}^3\subseteq A$,
the equality $f(q,p,p)=f(p,q,p)=f(p,p,q)$ holds in both orders
of the pair.
\end{enumerate}
Call such a map a \emph{solution on $A$}. It need not extend to a
solution on the whole power.

\paragraph{A pair whose cube is present.}
If $\{p,q\}$ is as in (iii), then $f$ acts as majority or minority
on this pair. Indeed, take a centre $x$ with $\nn_a(x)=\bag{p,q}$.
By (i) and (ii), $f(p,p,q)$ and $f(q,q,p)$ are both $B_a$-neighbours
of $x$ and together satisfy $S_a$. Lemma~\ref{star} says they are
$p,q$ in some order. Now (iii) determines the other four nonconstant
entries. This argument uses only the cube and the diagonal.

\paragraph{Walks from the diagonal.}
Use the graph of sorted triples from Section~\ref{sec:terminal}.
A step at port $a$ takes a $B_a$-step in all three coordinates,
with independent choices of darts. Every step can be reversed.
For a state $r$ and a word $w$ of successive ports, write $W(r,w)$
for the set of possible endpoints of walks from $r$ following $w$.
In particular $W(r,\varepsilon)=\{r\}$. Starting at $(r,r,r)$, the
triples reached by $w$ are exactly $W(r,w)^3$.

It suffices to find a solution on the component $C$ of $\Delta$.
Indeed, every tested pair has its cube in $C$ by one step from
a diagonal centre. No $B_a$-edge crosses from $C$ to its complement.
Nor does an $S_a$-edge, since its endpoints have a common triple of
centres. Thus the first projection completes the table outside $C$,
preserving the unary relations there as well.

Suppose that $A$ contains $W(r,v)^3$ for every prefix $v$ of $w$,
including $w$ itself. Then every solution $f$ on $A$ satisfies
\begin{equation}\label{eq:meta-walk}
                      f(W(r,w)^3)\subseteq W(r,w).
\end{equation}
To see this, choose three walks to the desired endpoints. Applying
$f$ after each step gives a walk from $r$ along the same word by
(i) and (ii). We will use the same argument starting at a nondiagonal
triple. In that case the output walk starts at the value of $f$ on
this triple, provided all the triples along the walks belong to $A$.

\subsection{Finding the operation}\label{app:meta-find}

We start with $A=\Delta$ and its unique solution $f$. We grow $A$
inside $C$ in order of distance from $\Delta$. Whenever we include
a triple, all triples at smaller distances must already belong to $A$.
For each $\xi\in A$ we keep a list $L_\xi=W(r,w)$ such that $\xi\in L_\xi^3$
and $W(r,v)^3\subseteq A$ for every prefix $v$ of $w$. Initially
the lists are singletons. By \eqref{eq:meta-walk}, every solution on
$A$ takes its value at $\xi$ in $L_\xi$ and preserves $L_\xi$.

What lists should we give the new positions? To apply
Lemma~\ref{lem:meta-forest} with the old $f$, we want each new list
to be preserved by $f$ and its whole cube to lie in $A$.
Carbonnel~\cite[Section~3, Proposition~2 and Theorem~3]{Carbonnel2016}
also uses a solution on a smaller set of variables to obtain operations
for a larger set in his algorithm for conservative constraint languages.
Here the output of the operation may lie outside its three arguments.
We obtain the lists we need by removing the first step of a walk.

\begin{lemma}\label{lem:meta-step}
Given the above data with $A\ne C$, we can choose $A'$ with
$A\subsetneq A'\subseteq C$ and in polynomial time either obtain
the same data for $A'$ or certify that there is no solution on $A'$.
\end{lemma}
\begin{proof}
Choose a triple in $C\setminus A$ at minimum distance $d$ from
$\Delta$. Read a shortest walk to it from $(r,r,r)$, with word $aw$
where $|w|=d-1$. Put
\[
                    A'=A\cup W(r,aw)^3.
\]
Every triple at distance less than $d$ is in $A$. Thus every proper
prefix of $aw$ has its whole cube in $A$, and every new position has
distance exactly $d$.

\paragraph{Two trials.}
The first step must leave the diagonal, for otherwise we could
omit it. Hence $W(r,a)$ has at least two elements. Only a double
port offers a choice, so these are exactly two states forming a
tested pair. Their cube is in $A$ for $d>1$ and in $A'$ for $d=1$.
Try both majority and minority, even when the old $f$ is already
defined on this pair. Denote the chosen operation by $g$ and use
the \emph{same} choice for all new positions.

For each $\xi\in A'\setminus A$ choose three walks from $r$ along
$aw$ ending at its three entries. Let $p_1,p_2,p_3$ be their states
after the first step. In this trial give $\xi$ the list
\begin{equation}\label{eq:meta-trial}
                   W\bigl(g(p_1,p_2,p_3),w\bigr).
\end{equation}
Keep the lists $L_\xi$ for old positions. We now ask for a solution
on \emph{all} of $A'$ with these lists. The choice of $g$ enters
only through \eqref{eq:meta-trial}. We do not require the new table
to agree with $f$ on $A$.

Every solution on $A'$ occurs in at least one trial. Choose its
restriction to $W(r,a)$ for $g$. Following the three chosen walks
after their first step forces the output into \eqref{eq:meta-trial}.
All intermediate triples are in $A$ and the final one is in $A'$.
The old lists are forced by \eqref{eq:meta-walk}. Conversely, a
solution found in either trial satisfies (i)--(iii) on $A'$.

\paragraph{Solving a trial.}
Each new list has its entire cube in $A$. Indeed, starting on the
diagonal at $g(p_1,p_2,p_3)$, we follow only $d-1$ ports. This also
holds for each prefix of $w$, so the old $f$ preserves the new lists
by \eqref{eq:meta-walk}. For $d=1$ the new lists are singletons.

Complete $f$ temporarily by the first projection off $A$. It preserves
each constraint restricted to the lists. For instance, take three
allowed pairs in a binary relation. The triple of left entries and
the triple of right entries both lie in $A$, by the cube condition
on the two lists. Hence (ii) for $f$ gives an allowed output pair.
The same reasoning applies to unary relations. Equalities are
preserved because we use the same operation at both positions.

Order $A'$ by distance from $\Delta$, breaking ties by the input order.
Since $A'$ contains all layers below each of its positions, every
nondiagonal position has a predecessor in $A'$ one step closer to
$\Delta$. Choose one such predecessor as parent. If the step uses
port $c$, take its $B_c$-constraint as the forest edge. The roots
are the fixed diagonals. Every tested pair contained in one of the
lists has its cube in $A$, so the old $f$ acts as majority or
minority on it.
Lemma~\ref{lem:meta-forest} applies.

If both trials fail there is no solution on $A'$. Otherwise keep
any solution found. For each new position $\xi$ record the full set
$L_\xi=W(r,aw)$, discarding the trial restriction \eqref{eq:meta-trial}.
This restores $\xi\in L_\xi^3$, and the prefix condition holds by
construction. The next step can therefore use any solution on $A'$.
The shortest walk is found by breadth-first search. For a fixed
word, propagating sets of states one port at a time and recording
predecessors gives both the lists and the required walks in polynomial
time.
\end{proof}

\paragraph{Example.}
Return to the kernel of $H_0$ in Section~\ref{sec:kernel}. Write
$P^{-1}$ for the port from a pair to its two preimages under $P$.
Starting at $10$ we obtain
\[
 \{10\}\xrightarrow{P^{-1}}\{100,101\}
 \xrightarrow{Q}\{00,01\}
 \xrightarrow{P^{-1}}\{000,001,010,011\}.
\]
Consider $\xi=(000,010,011)$. This triple has distance three from
the diagonal. Every port leading into $X$ is deterministic, so in
at most two steps from the diagonal we can reach at most two
distinct entries in $Y$ along the same word. The first states for
$\xi$ are $100,101,101$. Thus majority gives the list $\{010,011\}$
and minority gives $\{000,001\}$. Both cubes were already reached
in one step. The ternary sum of Section~\ref{sec:example} gives
$000+010+011=001$, a value in the second list but absent from $\xi$.

\begin{proof}[Proof of Theorem~\ref{thm:meta}]
Make all choices in input order. First carry out the target
reductions of Lemma~\ref{lem:normal}.
Each strict refinement increases the number of classes. Naming the
new classes by integers after each round keeps the profiles of
polynomial size. Pruning deletes whole classes, and suppression
follows walks through degree-two vertices from the surviving darts.
The two preliminary tests of Section~\ref{sec:general} inspect
the ports and their darts. All these steps take polynomial time.
For a residual kernel, the tables $B_a,S_a,O_a,T_a$ are obtained by
reading the stars and traversing the components of the self-reverse
double ports as in Section~\ref{sec:lifting}.

For each $b$ separately, start on $\Delta$ and repeat
Lemma~\ref{lem:meta-step} until we reach $C$ or fail. Failure rules
out every full table, since each would restrict to a solution on
the set just considered. On reaching $C$ we complete the solution
by the first projection. This gives a member of $\mathcal R_b$.

For $n=|V(K)|$ the graph of triples has at most $n^3$ vertices.
This bounds both the number of strict enlargements and the length
of every shortest walk used. We never enumerate words. For a relation
$R$ of $\A_b$ at most $|R|^3$ triples of tuples supply the atoms of
its power. The lists, pins and row equalities also have polynomial
total size. Each enlargement takes at most two applications of
Lemma~\ref{lem:meta-forest}, with at most $n^3$ variables and at most
$n$ states per list. All indices have polynomial bit length and the
exponent is independent of $H$.
\end{proof}
\enlargethispage{\baselineskip}
\begingroup\small
\renewcommand{\markboth}[2]{}
\renewcommand{\refname}{References for the appendices}

\endgroup
\end{document}